\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{An inverse stability obstruction for finite-temperature Lifshitz pressure}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{Revised public manuscript, Revision 28}
\begin{document}
\maketitle
\begin{abstract}
We study recovery of a positive, compactly supported oscillator spectrum
from exact finite-temperature Lifshitz pressure laws with deterministic
measurement errors on a fixed positive distance window. With a known
nontransparent dielectric reference, a single complete distance curve
determines the spectrum without noise, but its optimal spectral error
is of order \(\log L/L\), where \(L=\log(1/\delta)\) in fixed pressure
units. The same order holds for any fixed finite family of temperatures
and allows a common unknown separation zero. A continuous positive
temperature interval improves the optimal spectral error to \(1/L\).
A Chebyshev temperature design attains that continuum rate using order
\(L\) complete distance curves. Conversely, for any predetermined \(m\)
temperatures, even with noise-dependent placements or arbitrarily close
tags, the spectral error is at least \(c\log(2+L/m)/L\). The lower
bounds use physically positive equal-mass spectra rather than free
errors in individual thermal modes.

The unknown separation zero has a different stability law: at one
temperature, and for any fixed finite family, its optimal error is
\(\delta\exp[\Theta(L/\log L)]\) in fixed units. The spectral improvement
under a continuous temperature sweep does not settle linear recovery
of that offset. A temperature sweep at only one nominal distance
still gives joint exact identification and uniform non-sharp noise
bounds, but cannot give locally linear offset recovery. For \(m\) scalar temperature tags at the same unknown distance we bound the spectrum error by \(C/\sqrt{\min(m,L)}\) and the distance error by \(C\exp[-c\sqrt{\min(m,L)}]\); the spectral lower bound is \(c\max(1/m,1/L)\). The paper also gives separation-sampling bounds,
including moving noisy grids, and distinguishes the sharper noise
laws for separated finite-line spectra with known or unknown weights.
For \(K\) positive lines with a fixed weight floor and freely varying
weights, almost every fixed set of \(4K-1\) known-distance tags at
one temperature retains the sharp collision condition number
\(\Delta^{-(2K-1)}\) as the spacing \(\Delta\) shrinks. The tag
set does not depend on the spacing or noise.
With any fixed finite budget of exact scalar readings, even measurable
adaptive tag choices with private randomization leave strictly positive
minimax distance risk. This fixed-budget obstruction does not give a rate
in the number of readings. In contrast, under a prior of \(K\) separated
positive lines with known total mass, almost every fixed design of
\(4K+1\) scalar temperature tags permits joint recovery of the line
parameters and separation with a linear pressure-noise bound.
For at most \(K\) positive spectral lines, the same generic \(4K+1\)
temperature design still works with no spacing or weight floor.
The gap is recovered linearly in noise, and the sharp spectral
Wasserstein error scales as the noise to the power \(1/(2K-1)\).
To certify one extra line, the relevant noise scale is the
least monic-polynomial energy on the true spectrum, not its
Wasserstein error. In the worst case this scale is minimum
line weight times minimum squared-frequency spacing to the
power \(2K-2\). A positive quadrature spectrum gives the
matching lower-count obstruction over the full thermal sweep.
For uniformly broadened lines of unknown common width,
there is a sharp calibration boundary: below width ratio
\(K/(K-1)\), the joint identification and weak-line detection
bounds persist with extra temperature tags; at the boundary
two positive spectra with different center counts can give
identical pressure curves.
The broadened physical spectrum remains stable in smooth
functionals across this ambiguity. With fixed center floors
and an admissible equality tiling, the pressure difference
for count detection vanishes linearly in the clearance to
the linewidth threshold.

When uniform linewidths vary independently within a narrow center
cluster, a three-versus-two exact ambiguity occurs precisely below
or at one third of the halfwidth spread in center spacing.
With a positive weight floor and support slack, the actual pressure
gap opens quadratically above this boundary, even for a fixed generic
finite design.
\end{abstract}
Finite-temperature dispersion forces are described by the thermal Lifshitz formula \cite{Lifshitz,GKM}. The problem here is inverse: determine how accurately a noisily observed pressure curve can constrain the oscillator spectrum of one plate when the other is fixed. We first take the pressure on every point of a nonzero separation window without truncating its thermal sum, then treat a finite budget of point measurements in the same window. The lower bound follows from exact cancellation at finitely many imaginary frequencies followed by a factorial estimate, not from approximate cancellation of a linearized pressure.

\section{Model and observation}\label{model-and-observation}

Fix \(T>0\), \(0<d_0\le d\le d_1<\infty\), \(0<a<b\), and mass \(M>0\).
The gap is vacuum. Take homogeneous isotropic nonmagnetic half-spaces in
the usual local equilibrium Lifshitz model. The fixed plate enters only
through its fixed TE and TM reflection coefficients \(R_{jp}\) of
modulus at most one, including their prescribed static limits. This is
the passive scalar setting. Nonmagnetism alone would not justify
assuming contractive reflection for arbitrary active media.

Write \[
\nu=2\pi k_BT/\hbar,\quad \xi_j=\nu j,\quad t_j=\xi_j^2,\quad
s_j=\xi_j/c,\quad E_\mu(t)=1+\int_a^b\frac{d\mu(x)}{t+x}.
\] The unknown plate has \(\varepsilon_\mu(i\xi)=E_\mu(\xi^2)\), with
\(\mu\ge0\) and \(\mu([a,b])=M\). The target is
\(\eta_\mu=(\sqrt{\cdot})_\#\mu\), with oscillator weights unchanged.
All frequency distances use one fixed frequency unit. We use total
transport cost for equal masses and \[
d_{\rm BL}(\eta,\eta')=\sup_{\|f\|_\infty+\operatorname{Lip}(f)\le1}
\left|\int f\,d(\eta-\eta')\right|.
\] The separate unit caps convention only increases this distance.
Dividing the measures by \(M\) divides both distances by \(M\).

For either distance \(D\), define \[
\mathcal R_D(\delta)=\inf_A\sup_{\mu}\sup_{\|e\|_\infty\le\delta P_*}
 D(A(P_\mu+e),\eta_\mu),
\] where \(P_*>0\) is any fixed pressure scale, the norm is over the
entire window, and \(A\) ranges over reconstructions in the target
metric space. Noise is deterministic and additive. All logs are natural.

\section{Exact cancellation and size of the unmatched
samples}\label{exact-cancellation-and-size-of-the-unmatched-samples}

Let \(N\ge1\), \(n=N+1\), \(h=(b-a)/n\), \(x_i=a+ih\) for
\(0\le i\le n\). Define \[
F_N(t)=\frac{\prod_{j=0}^{N-1}(t-t_j)}{\prod_{i=0}^{n}(t+x_i)},
\qquad p_N(x)=\prod_{j=0}^{N-1}(x+t_j).
\] The denominator derivative at \(-x_i\) equals
\((-1)^i h^n i!(n-i)!\). Thus \[
F_N(t)=\sum_{i=0}^n\frac{w_i}{t+x_i},\qquad
w_i=(-1)^{N+i}\frac{\binom ni p_N(x_i)}{h^n n!}.
\] There is no polynomial part. All factors of \(p_N\) are positive at
every node, including the factor \(x_i\) from \(j=0\). Since
\(F_N(t)=t^{-2}+O(t^{-3})\), comparison at infinity gives
\(\sum_i w_i=0\) and \(-\sum_i x_iw_i=1\). Put \[
S_N=\tfrac12\sum_i|w_i|,\qquad
\mu_\pm=\frac{M}{S_N}\sum_i(\pm w_i)_+\,\delta_{x_i}.
\] Both masses equal \(M\), and the exact difference of permittivities
is \(MF_N(t)/S_N\). Hence the first \(N\) values agree, including
\(\sum_i w_i/x_i=0\). At every remaining sample \(t_j\), \(j\ge N\), all
numerator factors are positive and at most \(t_j\), so
\(0<F_N(t_j)\le t_j^{-2}\).

The normalization supplies the decisive suppression. With \(B=(b-a)/2\),
\[
S_N\ge\frac{2^{n-1}a\nu^{2(N-1)}((N-1)!)^2}{h^n n!},
\qquad
\frac1{S_N}\le\frac{2 B^{N+1}}{a\nu^{2(N-1)}((N-1)!)^2}.
\] Indeed \(p_N(x_i)\ge a\prod_{j=1}^{N-1}\nu^2j^2\) and \(n!\le n^n\).
Consequently \[
\sup_{j\ge N}|\Delta E(t_j)|
\le \frac{2MB}{a\nu^2}\frac{(B/\nu^2)^N}{N^2(N!)^2}.
\tag{1}
\] The factor \(N^{-4}\) from \(t_N^{-2}\) has been combined with the
factorials. The right side is dimensionless.

\section{Uniform estimate for the full
pressure}\label{uniform-estimate-for-the-full-pressure}

For transverse vector \(\mathbf k\in\mathbb R^2\), set
\(k=|\mathbf k|\), \(q=\sqrt{k^2+s_j^2}\), \(u=\sqrt{k^2+E s_j^2}\) with
\(E=E_\mu(t_j)\). Use \[
r_{\rm TE}=\frac{q-u}{q+u},\qquad
r_{\rm TM}=\frac{Eq-u}{Eq+u},\qquad
z_p=R_{jp}r_p e^{-2qd}.
\] The signed pressure is \[
P_\mu(d)=-2k_BT\sum_{j=0}^\infty{}'
\int_{\mathbb R^2}\frac{d^2\mathbf k}{(2\pi)^2}\,
q\sum_{p=\rm TE,TM}\frac{z_p}{1-z_p}.
\tag{2}
\] The prime halves the static term. The factor \(2q\) comes from
differentiating the free-energy logarithm with respect to gap. Angular
integration gives \(-k_BT/\pi\) multiplying \(\int_0^\infty k\,dk\,q\)
and the polarization sum. This convention agrees with
\cite[Eq.~(34)]{GKM} after the change \(y=2dq\).

At \(j=0\), \(k>0\), the variable plate has \(r_{\rm TE}=0\) and
\(r_{\rm TM}=(E-1)/(E+1)\). As \(E\le1+M/a\), the latter is bounded by
\(M/(2a+M)<1\). The static integral converges and cancels exactly,
independently of the fixed plate\textquotesingle s TE prescription. The
point \(k=0\) is null for the integral.

For \(j\ge1\) set \(v=u/q=\sqrt{1+(E-1)\theta}\) with
\(\theta=s_j^2/q^2\in[0,1]\). We have \(1\le v\le\sqrt E\),
\(v'=\theta/(2v)\) and \(0\le Ev'/v\le1/2\). Differentiating with
respect to \(E\) gives \[
|r'_{\rm TE}|=\frac{2v'}{(1+v)^2}\le\tfrac14,\qquad
0\le r'_{\rm TM}=\frac{2(v-Ev')}{(E+v)^2}
\le\frac{1}{2E}\le\tfrac12.
\] These bounds hold throughout the interval between any two admissible
values. Both reflections have modulus at most one. Put \(\lambda=2d_0\),
\(\gamma=\lambda\nu/c>0\). For either polarization, \[
\left|\frac{z}{1-z}-\frac{\tilde z}{1-\tilde z}\right|
=\frac{|z-\tilde z|}{|1-z||1-\tilde z|}
\le\frac{e^{-\lambda q}}{(1-e^{-\gamma})^2}|r-\tilde r|.
\] In particular the entire multiple-reflection denominator is
controlled. The two-dimensional radial measure gives \(k\,dk=q\,dq\),
hence \[
I_j=\int_{s_j}^\infty q^2e^{-\lambda q}\,dq
=e^{-\gamma j}\left(\frac{s_j^2}{\lambda}
+\frac{2s_j}{\lambda^2}+\frac{2}{\lambda^3}\right).
\] The series \(\sum_{j\ge1}I_j\) converges and also bounds absolute
pressure convergence up to fixed constants by
\(|z/(1-z)|\le e^{-\lambda q}/(1-e^{-\gamma})\). For any two plates
agreeing below \(N\), \[
\|\Delta P\|_\infty
\le \frac{3k_BT}{4\pi(1-e^{-\gamma})^2}
 \sum_{j=N}^\infty I_j|\Delta E(t_j)|
\le C_T(1+N^2)e^{-\gamma N}\sup_{j\ge N}|\Delta E(t_j)|.
\tag{3}
\] Here \(C_T\) may depend on \(d_0\) and physical constants. The last
bound follows by writing \(j=N+\ell\) and summing
\((1+\ell^2)e^{-\gamma\ell}\). It is uniform in both measures, the
window and the fixed contractive reflections. In particular (1) and (3)
yield \[
\frac{\|\Delta P\|_\infty}{P_*}
\le C\frac{(e^{-\gamma}B/\nu^2)^N}{(N!)^2}
\le C\exp[-2N\log N+C_1N].
\tag{4}
\] We used \(N!\ge(N/e)^N\). No transverse cutoff, polarization
reduction or expansion in susceptibility enters this estimate.

\section{Separation in physical
frequency}\label{separation-in-physical-frequency}

Write \(\omega_i=\sqrt{x_i}\) and \(g=h/(2\sqrt b)\). Every adjacent gap
is \(h/(\omega_{i+1}+\omega_i)\ge g\). The supports alternate, so each
unit of mass must travel at least \(g\). For BL take values
\((g/2)\operatorname{sgn}w_i\) at the nodes, interpolate linearly in
\(\omega\), and extend constantly outside. The slope has modulus at most
one. After division by \(1+g/2\) the test is admissible, giving \[
W_1(\eta_+,\eta_-)\ge Mg,\qquad
d_{\rm BL}(\eta_+,\eta_-)\ge\frac{Mg}{1+g/2}.
\tag{5}
\]

\textbf{Asymptotic transport cost for the constructed pair.} There is an
exact adjacent transport formula. Write \(b_i=\binom ni p_N(x_i)\) and
form \[
\sum_i b_i z^i=p_N(a+h z\partial_z)(1+z)^n=(1+z)\sum_{i=0}^{n-1}c_i z^i.
\] All \(c_i\ge0\). Indeed each factor \(a+t_j+h z\partial_z\) takes
\((1+z)^m Q\) to \[
(1+z)^{m-1}\big[(a+t_j)(1+z)Q+hmzQ+hz(1+z)Q'\big],
\] preserving nonnegative coefficients inside the brackets. There are
\(n-1\) factors. With missing coefficients set to zero,
\(b_i=c_{i-1}+c_i\). Send \(Mc_i/\sum_l c_l\) across edge \(i\) from its
positive to its negative endpoint. This realizes exactly the prescribed
masses since \(\sum b_i=2\sum c_i\). Each cut between successive nodes
requires at least the absolute cumulative signed mass to cross, and the
plan crosses it in only one direction. Summing cut costs proves \[
W_1=\frac{M\sum_{i=0}^{n-1}c_i(\omega_{i+1}-\omega_i)}{\sum_{i=0}^{n-1}c_i}
\le\frac{Mh}{2\sqrt a}.
\] In fact \(p_N(b)/p_N(a)\le (b/a)\exp((b-a)\sum_{j\ge1}1/(\nu j)^2)\)
uniformly. Thus the normalized \(b_i\) distribution is dominated by a
fixed multiple of the fair binomial law, so \(i/n\to1/2\) in probability
by its variance \(1/(4n)\). The same holds under normalized \(c_i\)
since \(c_i\le b_i\) and the total is half. Averaging the bounded
reciprocal gap denominator now gives \[
W_1=\frac{M(b-a)}{2\sqrt{(a+b)/2}}\frac{1+o(1)}{N+1}.
\] This sharpens the pairwise check only. Equation (5) suffices for both
noise bounds.

\section{Every sufficiently small noise
radius}\label{every-sufficiently-small-noise-radius}

Let \(L=\log(1/\delta)\) and, for sufficiently large \(L\), choose \[
N=\left\lceil\frac{L}{2(\log L-2\log\log L)}\right\rceil.
\] Then \(N\sim L/(2\log L)\). Since
\(\log N\ge\log L-\log\log L-\log2\), the difference \(2N\log N-C_1N-L\)
tends to positive infinity (the excess is at least
\(N(2\log\log L-2\log2-C_1)\)). Thus (4) gives
\(\|\Delta P\|_\infty\le 2\delta P_*\) for all sufficiently small
\(\delta\), without a subsequence.

The midpoint pressure curve is an admissible observation under both
hypotheses. By the triangle inequality at least one error is at least
half their target distance. Consequently for either metric \[
\boxed{\displaystyle
\liminf_{\delta\downarrow0}
\frac{\log(1/\delta)}{\log\log(1/\delta)}\mathcal R_D(\delta)
\ \ge\ \frac{M(b-a)}{2\sqrt b}>0 .}
\] For \(W_1\) the transport calculation allows \(\sqrt b\) here to be
replaced by \(\sqrt{(a+b)/2}\). These constants are certified lower
bounds. The mechanism is the factorial growth of the residue
normalization combined with exact cancellation of the low thermal modes.
The ordinary exponential gap attenuation alone would give a weaker
obstruction.

\textbf{Scope.} The number of atoms grows with \(N\). This result
establishes neither a fixed-atom instability nor a matching inverse
upper bound. It makes no priority claim. A transparent fixed plate would
even give zero pressure for every unknown plate, so an inverse upper
estimate cannot be inferred from the reflection bound alone. The
degenerate cases \(M=0\) or \(a=b\) have a singleton target and are
excluded.

\section{Exact recovery with a nontransparent known
dielectric}\label{exact-recovery-with-a-nontransparent-known-dielectric}

Equation numbers in this section are local. The known plate now obeys a
stronger hypothesis than the contractive reflection assumption used in
the pressure-noise lower bound.

\subsection{Forward model and
statement}\label{forward-model-and-statement}

Take two parallel homogeneous isotropic half-spaces in thermal
equilibrium. Write \[
 \nu=2\pi k_BT/\hbar,\qquad \xi_n=n\nu,\qquad
 t_n=\xi_n^2,\qquad \gamma=\nu/c,\qquad s_n=n\gamma .
\] The unknown and reference permittivities at imaginary frequency are
\[
 E(t)=1+\int_{[a,b]}\frac{d\mu(x)}{t+x},\qquad
 F(t)=1+\int_{[a_f,b_f]}\frac{d\rho(x)}{t+x},\qquad t=\xi^2 .
\] Both bands are compact subsets of the positive axis, with \(0<a<b\)
and \(0<a_f\le b_f\). The positive measures have masses
\(M,M_f\in(0,\infty)\). The entire response \(F\) is fixed and known.
Its mass and band alone need not specify it. Set
\(E_n=E(t_n), F_n=F(t_n)\). In particular \[
 1+\frac{M_f}{t_n+b_f}\le F_n\le1+\frac{M_f}{t_n+a_f},
\] and likewise for \(E_n\). These inequalities ensure finite static
responses and strict contrast at every finite sample.

For transverse wavenumber \(k\), let \(q=\sqrt{k^2+s_n^2}\) and
\(Q_n(X,q)=\sqrt{q^2+(X-1)s_n^2}\). With \(Q=Q_n(X,q)\), define \[
 r_{n,\mathrm{TE}}(X,q)=\frac{q-Q}{q+Q},\qquad
 r_{n,\mathrm{TM}}(X,q)=\frac{Xq-Q}{Xq+Q},\qquad
 u_{n,p}(q)=r_{n,p}(E_n,q)r_{n,p}(F_n,q).
\] The signed Lifshitz pressure, written as a positive rescaled
attraction \(A=-\pi P/(k_BT)\), is \[
 A(d)=\sum_{n=0}^\infty{}'\sum_{p\in\{\mathrm{TE},\mathrm{TM}\}}
 \int_{s_n}^\infty q^2
 \frac{u_{n,p}(q)e^{-2qd}}{1-u_{n,p}(q)e^{-2qd}}\,dq .
 \tag{1}
\] Here \(kq\,dk=q^2dq\), and the prime halves the static term. The
reference and unknown reflections enter as a product. All statements
below use (1) exactly.

\textbf{Theorem.} For any two allowed measures \(\mu_1,\mu_2\), if
\(P_1=P_2\) on \((d_0,d_1)\), \(0<d_0<d_1<\infty\), then
\(\mu_1=\mu_2\). Consequently their physical-frequency pushforwards
under \(x\mapsto\sqrt{x}\) are equal as well.

\subsection{Exact continuation and a bound for groups of reflection
orders}\label{exact-continuation-and-a-bound-for-groups-of-reflection-orders}

Write \(A_n\) for the full contribution of index \(n\), including its
prime weight. Expand the fraction in (1) as \[
 \sum_{m\ge1}u_{n,p}(q)^m e^{-2mqd}.
\] For \(q>0\), each reflection has modulus at most one. On
\(\Re d\ge h>0\) the sum of absolute integrals is bounded by \[
 C_h=2\int_0^\infty \frac{q^2(1+q/\gamma)}{e^{2hq}-1}\,dq<\infty .
 \tag{2}
\] Indeed, at most \(1+q/\gamma\) Matsubara indices contribute at \(q\),
and the sum over \(m\) is geometric. The integrand is \(O(q)\) at zero
and decays exponentially at infinity. Dominated holomorphic integration
and locally uniform convergence give holomorphy on the right half-plane.
The identity theorem now extends equality on the real window to all real
\(d>0\).

For later use, any collection of terms with \(mn\ge J\ge1\) has absolute
sum for real \(d\ge h\) bounded by \[
 C_h e^{-2J\gamma(d-h)} . \tag{3}
\] This follows by retaining the weight at \(h\) in (2) and using
\(mq\ge mn\gamma\) in the remaining exponential. For a difference of
curves use \(2C_h\). This estimate controls infinitely many terms
simultaneously, even when their integration ranges overlap.

\subsection{Static recovery}\label{static-recovery}

For \(n=0\) and \(q>0\), \(Q=q\) on both sides. The TE factor vanishes
and the TM product is \[
 U=B(E_0)B(F_0),\qquad B(X)=\frac{X-1}{X+1}.
\] The isolated endpoint \(q=0\) has zero integration measure. Since
\(0<U<1\), the half-weighted static pressure term is exactly \[
 A_0(d)=\tfrac12\sum_{m\ge1}U^m\int_0^\infty q^2e^{-2mqd}\,dq
 =\frac{\operatorname{Li}_3(U)}{8d^3},\qquad
 \operatorname{Li}_3(U)=\sum_{m\ge1}\frac{U^m}{m^3}.
\] By (3) with \(J=1\),
\(\lim_{d\to\infty}8d^3 A(d)=\operatorname{Li}_3(U)\). The series is
strictly increasing for \(0<U<1\), \(B(F_0)>0\), and \(B\) is strictly
increasing. Thus equal pressures imply equal \(E_0\). This removes the
entire static function at every separation.

\subsection{Positive modes and coincident
thresholds}\label{positive-modes-and-coincident-thresholds}

Fix \(N\ge1\) and assume the two spectra give equal \(E_n\) for \(n<N\).
Then for each such index the products agree pointwise for every
transverse wavenumber and both polarizations. Every power of each
product agrees. Subtract the common complete lower contributions and
define \[
 D_N(d)=A(d)-\sum_{n=0}^{N-1}A_n(d).
\] For either spectrum the only remaining pair with \(mn=N\) is
\((n,m)=(N,1)\). In particular every divisor contribution with \(m>1\)
at the same threshold was already subtracted. For \(n=N,m\ge2\) one has
\(mn\ge2N\ge N+1\), and for \(n>N\) the same lower bound \(N+1\) holds.
Therefore (3) gives, for fixed \(N,h\), \[
 D_N(d)=\int_{s_N}^\infty e^{-2qd}f_N(q)\,dq
 +O_{N,h}(e^{-2(N+1)\gamma d}),\qquad
 f_N(q)=q^2\sum_p u_{N,p}(q).
 \tag{4}
\] This argument does not presume disjoint Laplace supports.

The endpoint \(q=s_N>0\) means normal incidence. The function \(f_N\) is
continuous there and bounded in magnitude by \(2q^2\). Substituting
\(y=2d(q-s_N)\) into (4) yields \[
 \lim_{d\to\infty}2d e^{2s_Nd}D_N(d)
 =\lim_{d\to\infty}\int_0^\infty e^{-y}f_N(s_N+y/(2d))\,dy=f_N(s_N).
\] For \(d\ge h\), the integrable majorant is \(2e^{-y}(s_N+y/(2h))^2\),
and the scaled remainder tends to zero. At this endpoint
\(Q=s_N\sqrt X\). Writing \(H(X)=(\sqrt X-1)/(\sqrt X+1)\), the TE and
TM amplitudes are respectively \(-H(X)\) and \(+H(X)\). Their two plate
products add, giving \[
 \boxed{\lim_{d\to\infty}\frac{d\,e^{2s_Nd}}{s_N^2}D_N(d)
 =H(F_N)H(E_N).} \tag{5}
\] Since \(H(F_N)>0\) and \(H\) is strictly increasing, identical
residual curves force identical \(E_N\). Induction proves equality of
every Matsubara value. Equivalently, at a first differing positive
index, the difference of the limits in (5) would be nonzero. No bound
uniform in \(N\) on the reference contrast is required.

\subsection{Why the discrete samples
suffice}\label{why-the-discrete-samples-suffice}

Let \(\sigma=\mu_1-\mu_2\). For \(|z|<1/b\) define \[
 G(z)=\int_a^b\frac{d\sigma(x)}{1+xz}
 =\sum_{\ell=0}^\infty(-z)^\ell\int_a^b x^\ell\,d\sigma(x).
\] The geometric expansion converges uniformly in \(x\) on every smaller
closed disk. For sufficiently large \(n\), \(z_n=1/t_n\) is in this disk
and \[
 0=E_1(t_n)-E_2(t_n)=z_nG(z_n),
\] where the subscripts here label the two candidate functions. The
distinct nonzero \(z_n\) accumulate at the interior point zero, so
\(G\equiv0\). Every polynomial integrates to zero against \(\sigma\).
Uniform polynomial approximation on \([a,b]\) and finite total variation
extend this to every continuous function, proving \(\sigma=0\). This use
of compact support avoids treating infinity as an interior point of the
original frequency domain.

\subsection{Scope, checks and closure}\label{scope-checks-and-closure}

\begin{itemize}
\tightlist
\item
  The static half weight gives \(1/8\) in the rescaled pressure. At
  positive indices the two normal-incidence products supply a factor of
  two, canceling the endpoint integral\textquotesingle s factor of one
  half in (5).
\item
  A vacuum reference would have \(F_n=1\) for all \(n\) and zero
  pressure for every unknown. The stipulated positive reference mass
  excludes this failure. The proof does not address jointly unknown
  plates.
\item
  The proof never requires a lower bound on individual atom weights, a
  finite number of oscillators, or even prior knowledge of the unknown
  total mass. It applies in particular to the requested fixed-mass
  class.
\item
  Exact analytic continuation can amplify perturbations, and (5)
  multiplies the residual by an exponentially growing factor. No
  stability rate follows here. The construction above gives very close
  pressure curves, which this theorem shows are distinct under the
  present reference assumption.
\end{itemize}

\section{Sharp conditioning when the atom count is
fixed}\label{sharp-conditioning-when-the-atom-count-is-fixed}

Equation numbers in this section are local. The fixed-cardinality
problem is different from the lower bound for unrestricted positive
measures. In bandlimited Fourier recovery, near-collision parameter
sensitivity also exhibits a separation-dependent exponent \cite{BGY}.
Here the observation is the nonlinear thermal pressure and the
comparison is proved for that observation directly.

\subsection{Model, norms and
quantifiers}\label{model-norms-and-quantifiers}

Let \(I=(d_0,d_1)\), \(0<d_0<d_1<\infty\). Use fixed units throughout.
Write \[
 \begin{gathered}
 \theta=(x_i,w_i)_{i=0}^{K-1},\quad
 a\le x_0<\cdots<x_{K-1}\le b,\quad x_{i+1}-x_i\ge\Delta,\\
 0<w_-\le w_i\le w_+<\infty,\qquad \sum_i w_i=M .
 \end{gathered}
\] with \(0<a<b\) and \(w_-<M/K<w_+\). Denote this class by
\(\Theta_\Delta\). The same estimates apply to strict weight bounds
since the upper proof uses the closure and the lower examples have
slack. Use the maximum absolute error over all paired coordinates and
the sup norm on \(I\). Define \[
 \kappa_{\rm loc}(\Delta)=
 \sup_{\theta\in\Theta_\Delta}
 \limsup_{\theta'\to\theta,\ \theta'\ne\theta,\ \theta'\in\Theta_\Delta}
 \frac{\|\theta'-\theta\|_\infty}{\|P_{\theta'}-P_\theta\|_I}.
\] Local limits are taken at fixed gap before sending the gap to zero.
In fact the global supremum over distinct pairs has the same order. For
deterministic additive pressure error of norm at most \(\delta\), the
minimax parameter error satisfies \[
 \mathcal R_\Delta(\delta)\asymp
 \min\{1,\delta\Delta^{-(2K-1)}\}
 \tag{1}
\] for all sufficiently small positive gaps. The constant scale in (1)
is expressed in the chosen units.

The plates are local, homogeneous, isotropic, nonmagnetic half-spaces
across vacuum. At fixed \(T>0\) put \(\nu=2\pi k_BT/\hbar\),
\(t_n=(n\nu)^2\), \(s_n=n\gamma\), \(\gamma=\nu/c\). The two
permittivities at imaginary frequency \(i\sqrt t\) are \[
 E_\theta(t)=1+\sum_i\frac{w_i}{t+x_i},\qquad
 F(t)=1+\int_{[a_f,b_f]}\frac{d\rho(x)}{t+x},
\] where the reference is fixed and known, \(0<a_f\le b_f<\infty\), and
\(0<\rho([a_f,b_f])<\infty\) with \(\rho\ge0\). Thus
\(1<F_n=F(t_n)<\infty\) for every finite index.

For \(q=\sqrt{k_\perp^2+s_n^2}\), let \(Q=\sqrt{q^2+(X-1)s_n^2}\) and
define \[
 r_{\rm TE}(X)=\frac{q-Q}{q+Q},\qquad
 r_{\rm TM}(X)=\frac{Xq-Q}{Xq+Q},\qquad
 u_p(X)=r_p(X)r_p(F_n).
\] Dependence on \(n,q\) is implicit. The rescaled signed pressure is \[
 A_\theta(d)=-\frac{\pi P_\theta(d)}{k_BT}
 =\sum_{n\ge0}{}' L_n(E_\theta(t_n),d),\qquad
 L_n(X,d)=\sum_p\int_{s_n}^\infty q^2
 \sum_{m\ge1}u_p(X)^m e^{-2mqd}\,dq .
 \tag{2}
\] The prime halves the zero mode. Summation over both polarizations and
all reflection orders is exact.

\subsection{Uniform comparison with a polynomial
numerator}\label{uniform-comparison-with-a-polynomial-numerator}

Set \(D_x(t)=\prod_i(t+x_i)\). For another spectrum
\(\eta=(y_i,v_i)_i\), write \[
 E_\theta-E_\eta=\frac{B(t)}{D_x(t)D_y(t)},\qquad
 \deg B\le2K-2.
\] The leading coefficient cancels by the common total mass. Keep the
displayed denominator even for shared nodes. Let \(|B|_c\) be the
largest absolute monomial coefficient in fixed units. We prove \[
 c_{\rm win}|B|_c\le\|P_\theta-P_\eta\|_I\le C_0|B|_c .
 \tag{3}
\] Both constants work on the full compact closure allowing coincidence
of any nodes, within or across spectra.

\subsubsection{2.1 A family containing every normalized
secant}\label{a-family-containing-every-normalized-secant}

Allow arbitrary pairs in that closure and independently any real
polynomial \(U\) of degree at most \(2K-2\) with \(|U|_c=1\). Set \[
 g_n=\frac{U(t_n)}{D_x(t_n)D_y(t_n)},\qquad
 X_{n,r}=(1-r)E_\eta(t_n)+r E_\theta(t_n),\quad 0\le r\le1,
\] \[
 S(d)=\sum_{n\ge0}{}' g_n\int_0^1\partial_X L_n(X_{n,r},d)\,dr .
 \tag{4}
\] For \(U=B/|B|_c\), this is exactly \((A_\theta-A_\eta)/|B|_c\) by the
fundamental theorem of calculus, even at samples where the
permittivities agree. Formula (4) includes pressure derivatives at
coincident endpoints, with rational directions independent of the
physical pair.

Here are the continuity and convergence details. We have
\(|g_n|\le C(1+t_n)^{-2}\) since every denominator factor is at least
\(t_n+a\). For \(q>0\), setting \(v=s_n^2/q^2\in[0,1]\) gives
\(Q/q=\sqrt{1+(X-1)v}\). The Fresnel amplitudes and their first
derivatives in \(X\) are uniformly bounded by compactness on
\(1\le X\le1+M/a\), \(0\le v\le1\). In particular \(|u_p|\le1\) and
\(|\partial_X u_p^m|\le Cm\). On \(\Re d\ge h>0\) an absolute majorant
for the integrated sum in (4) is \[
 C_h=C\int_0^\infty q^2(1+q/\gamma)
 \frac{e^{-2hq}}{(1-e^{-2hq})^2}\,dq<\infty .
 \tag{5}
\] The integrand stays bounded at zero. The count of indices with
\(s_n\le q\) is at most \(1+q/\gamma\). Dominated convergence justifies
differentiation, holomorphy in the right half-plane and continuous
dependence in \(C([d_0,d_1])\), with the same norm as on the open
window. For any group with \(mn\ge J\ge1\), retaining the majorant at
\(h\) bounds its contribution by \(C_h e^{-2J\gamma(d-h)}\) for real
\(d\ge h\).

\subsubsection{2.2 Every member of the enlarged family is
nonzero}\label{every-member-of-the-enlarged-family-is-nonzero}

Take the first index \(N\) with \(g_N\ne0\). It exists among
\(0,\ldots,2K-2\), since the samples are distinct and \(U\ne0\). If
\(S\) vanished on the window it would vanish for all positive
separations by holomorphy.

For \(N=0\), put \(B_s(X)=(X-1)/(X+1)\). The static TE amplitude
vanishes. Including the prime, the static contribution to (2) is \[
 \frac{\operatorname{Li}_3(B_s(X)B_s(F_0))}{8d^3},
 \qquad \operatorname{Li}_3(z)=\sum_{m\ge1}z^m/m^3 .
\] Its derivative times \(d^3\) is strictly positive because \(F_0>1\),
\(B_s'>0\), and the series derivative is positive on \([0,1)\). Thus
\(d^3 S(d)\) tends to a nonzero limit by (5).

For \(N>0\), all lower indices vanish in (4) with every reflection
order. Among the remaining terms only \((n,m)=(N,1)\) has \(mn=N\). Thus
coincident thresholds introduce no additional term. The rest have
\(mn\ge N+1\) and the stated exponential tail applies. At \(q=s_N\) the
TE and TM amplitudes are \(-H(X),+H(X)\), respectively, with
\(H(X)=(\sqrt X-1)/(\sqrt X+1)\). Both products have derivative
\(H(F_N)H'(X)\). Consequently \[
 \lim_{d\to\infty}\frac{d e^{2s_Nd}}{s_N^2} S(d)
 =g_N H(F_N)\int_0^1 H'(X_{N,r})\,dr\ne0.
 \tag{6}
\] Indeed the substitution \(z=2d(q-s_N)\) leaves a continuous endpoint
integrand dominated for \(d\ge h\) by \(C e^{-z}(s_N+z/(2h))^2\). The
two polarizations cancel the factor one half from the substitution.
Strict positivity uses the reference assumption at this particular
index.

Thus the continuous function \(\|S\|_I\) on the compact product of the
two closed parameter sets and the polynomial unit sphere has a positive
minimum and finite maximum. Rescaling proves (3), with the zero
polynomial case immediate. The essential step is nonvanishing for the
entire enlarged family, including limits of normalized differences.
Exact injectivity of the original nonlinear map alone would not supply
(3). The constants here are existential for the given window.

\subsection{From coefficients to paired
coordinates}\label{from-coefficients-to-paired-coordinates}

Let \(\epsilon=|B|_c\). Evaluating at a pole gives \[
 |B(-x_i)|=w_i\prod_{j\ne i}|x_j-x_i|\prod_j|y_j-x_i|\le C\epsilon.
 \tag{7}
\] This polynomial identity holds also at shared nodes. If some \(x_i\)
has no \(y_j\) within \(\Delta/4\), (7) gives
\(\epsilon\ge c\Delta^{2K-1}\). The bounded parameter diameter then
gives the desired joint estimate.

Otherwise each \(x_i\) has exactly one such partner. Their neighborhoods
are disjoint and ordered, so these partners are \(y_i\). Every other
\(y_j\) is at distance at least \(3\Delta/4\) from \(x_i\). Equation (7)
yields \[
 |x_i-y_i|\le C\epsilon\Delta^{-(2K-2)} .
 \tag{8}
\] On the complex circle \(|t+x_i|=\Delta/2\), every denominator factor
of \(D_xD_y\) has modulus at least \(\Delta/4\), and
\(|B(t)|\le C\epsilon\) for small gaps. The circle encloses exactly the
paired poles, with combined residue \(w_i-v_i\), including the case of a
shared pole. Hence \[
 |w_i-v_i|=\left|\frac{1}{2\pi i}\oint\frac{B(t)}{D_x(t)D_y(t)}\,dt\right|
 \le C\epsilon\Delta^{-(2K-1)} .
\] Together with (3), both cases give \[
 \|\theta-\eta\|_\infty\le C\Delta^{-(2K-1)}\|P_\theta-P_\eta\|_I .
 \tag{9}
\] The sharper location estimate (8) was used only in the matched
regime. This proof covers separated subclusters, widely differing
internal scales and endpoint nodes.

\subsection{Sharp positive pair with freely small
perturbations}\label{sharp-positive-pair-with-freely-small-perturbations}

Choose \(x_*\in(a,b)\), \(h=2\Delta\), and indices \(0\le i<K\). Put \[
 c_i=\left(\prod_{j\ne i}(j-i)^2\right)^{-1},\qquad
 x_i=x_*+hi,\qquad y_i=x_*+h(i+\tau c_i).
\] For small \(\Delta\) and \(0<\tau\le\tau_0<1/4\) the nodes interlace,
stay inside the band, and both within-spectrum gaps exceed \(\Delta\),
since \(0<c_i\le1\).

Let \(R_i\) and \(-S_i\) be the residues of \(1/(D_xD_y)\) at \(-x_i\)
and \(-y_i\), respectively. Both \(R_i,S_i\) are positive by
interlacing. The sum of all residues is zero by decay at infinity, so
\(Z=\sum_iR_i=\sum_iS_i\). Set \(w_i=MR_i/Z\), \(v_i=MS_i/Z\). Then
exactly \[
 E_\theta(t)-E_\eta(t)=\frac{M/Z}{D_x(t)D_y(t)} .
 \tag{10}
\] To see why the weight constraints hold, compute \[
 \begin{aligned}
 \tau h^{2K-1}R_i&=
 \frac{1}{c_i\prod_{j\ne i} (|j-i|\,|j-i+\tau c_j|)},\\
 \tau h^{2K-1}S_i&=
 \frac{1}{c_i\prod_{j\ne i} (|j-i-\tau c_i|\,|j-i+\tau(c_j-c_i)|)}.
 \end{aligned}
\] In each expression the product applies to both absolute-value
factors. Both scaled residues tend to one as \(\tau\downarrow0\) by the
chosen \(c_i\), independently of the gap. Thus all weights approach
\(M/K\) uniformly in \(\Delta\). Shrink \(\tau_0\) once to ensure strict
admissibility. We have \(M/Z\asymp\tau h^{2K-1}\), so by (3) \[
 \|P_\theta-P_\eta\|_I\asymp \tau\Delta^{2K-1}.
 \tag{11}
\] The first pair of weights differs at first order. In fact \[
 \frac{v_0}{w_0}=\frac{S_0}{R_0}
 =\prod_{j=1}^{K-1}
 \frac{j}{j-\tau c_0}
 \frac{j+\tau c_j}{j+\tau(c_j-c_0)}
 \ge 1+\tau c_0 .
\] Every factor exceeds one and the first fraction for \(j=1\) suffices.
Hence \(\|\theta-\eta\|_\infty\ge w_-c_0\tau\). Here \(c_0\) denotes the
node constant in this section. This constructs a finite physical pair
for each small positive perturbation.

\textbf{Local quantifier check.} Both endpoints move with \(\tau\). To
obtain a single-base local result, extend the scaled residues smoothly
to zero using the displayed formulas. The two parameter paths meet at
\(\theta_*=(x_i,M/K)_i\), a strict interior point relative to the mass
hyperplane. Their velocity difference \(V=\theta'(0)-\eta'(0)\)
satisfies \(\sum_i V_{w_i}=0\) and \(\|V\|_\infty\ge w_-c_0\). The map
into \(C([d_0,d_1])\) is continuously differentiable there by (5) and
the uniformly bounded derivatives of the rational samples. Dividing (11)
by \(\tau\) and passing to the limit gives \[
 \|DP_{\theta_*}V\|_I\asymp\Delta^{2K-1}.
\] The straight path \(\theta_*+sV\) is admissible for all sufficiently
small \(|s|\) at this fixed gap. Its limiting ratio supplies the
required local lower bound. Together with (9) this proves the theorem.

\subsection{Uniform noise and the role of weight
freedom}\label{uniform-noise-and-the-role-of-weight-freedom}

For any observation within \(\delta\) of a true curve, choose any
feasible parameter vector whose curve lies within the same radius. The
two curves differ by at most \(2\delta\). Equation (9) and the parameter
diameter give the upper half of (1). For the reverse bound choose
\(\tau=\min(\tau_0,2\delta/(C\Delta^{2K-1}))\) using the upper constant
in (11). The midpoint curve is admissible under either spectrum, so
every estimator incurs at least half their parameter distance on one of
them. This proves (1) without probabilistic assumptions.

If a closed common weight interval has \(M/K\) at an endpoint, the mass
constraint forces \textbf{all weights equal and fixed}. In that
different, degenerate case the local exponent is \(K-1\). Indeed for
location velocity \(v\) the dielectric derivative is
\(-(M/K)\sum_i v_i/(t+x_i)^2\). Its numerator over \(D_x^2\) is
controlled by the pressure derivative via (4)--(6) at equal endpoints.
The first \(K\) Laurent coefficients starting at \(t^{-2}\) therefore
bound \(\sum_i v_i x_i^j\), \(0\le j<K\), by \(C\|DPv\|_I\). This
follows by expanding \(\prod_i(1+x_i/t)^{-2}\) to fixed order with
uniformly bounded coefficients and using the nonzero multipliers
\((-1)^j(j+1)\). Lagrange interpolation at the nodes recovers each
\(v_i\) with coefficient cost at most \(C\Delta^{-(K-1)}\). Conversely,
at the equally spaced interior nodes above, take
\(v_i=(-1)^i\binom{K-1}{i}\). The finite difference of order \(K-1\)
applied to \((t+x)^{-2}\) is uniformly \(O(h^{K-1})\) for \(t\ge0\) by
repeated integration of its bounded derivative. Equation (5) transfers
this bound to pressure. Differentiability gives the claimed local order.
If the mean is outside the interval the class is empty.

\subsection{A finite known-distance design that stays fixed as the spacing shrinks}
The comparison (3) and the rates of this section are preserved by a
finite set of actual pressure readings, rather than a complete curve.
Fix any closed subwindow \(J=[l,r]\subset I\), \(l<r\).
There exists a predetermined distance design in \(J\), independent
of both \(\Delta\) and \(\delta\), with worst local and global
inverse constants of order \(\Delta^{-(2K-1)}\). Its joint ordered
coordinate minimax risk is of order
\(\min\{1,\delta\Delta^{-(2K-1)}\}\).
In fact almost every tuple of \(4K-1\) tags in \(J\) works.
Neither the least possible tag count nor the design constants
are claimed here. The model is one fixed known temperature and
known distance tags, not the variable-temperature experiment
at an unknown separation.

\paragraph{A finite mesh.}
Retain the normalized physical comparison family in the proof
of (3), using independent unit-coefficient polynomials \(Q\)
and coincident arrays in the larger comparison. For each member
\(S\), nonvanishing on \(J\) follows from the static coefficient
and first nonzero Matsubara endpoint in that proof; if \(S\) vanished
on \(J\) analyticity would make it vanish at every positive distance.
The compactness argument thus gives \(c_J=\min\|S\|_{C(J)}>0\).
Also \(S\) has a uniform first derivative bound \(L_J\): in the
reflection expansion the extra factor is \(2mq\); a joint integrable
majorant is a constant times
\[
 q^3(1+q/\gamma)\sum_{m\ge1}m^2e^{-2mlq}.
\]
The apparent \(q^{-3}\) singularity of the sum at zero is canceled.
A sufficiently fine fixed grid (mesh at most \(c_J/(2L_J)\) when
\(L_J>0\)) therefore norms every member below by \(c_J/2\).
Consequently there are positive design constants \(c_D,C_D\)
with
\[
 c_D|B|_c\le \max_{d\in D}|P_\theta(d)-P_\eta(d)|
                \le C_D|B|_c . \tag{12}
\]
These compare actual pressure, not a finite set of direct dielectric
samples. Endpoint coincidences require no lower bound on the
spacing in the comparison family.

\paragraph{A generic design of \(4K-1\) readings.}
A smaller parameter family suffices to prove the stated count.
Let \(\mathcal S\) be the closure of the graph
\((\theta,\eta)\mapsto(\theta,\eta,B/|B|_c)\) over distinct
positive-weight spectra with fixed mass and the stated compact
weight band, and with no specified positive spacing floor.
This graph is semialgebraic: the coefficients of \(B\) are
polynomials in the coordinates, and the maximum coefficient norm
and its normalization are described by finitely many algebraic
equalities and inequalities with a positive divisor. Its dimension
is at most \(4K-2\), since each input spectrum has \(2K-1\)
parameters, the graph is single-valued, and semialgebraic
closure does not increase dimension. Thus \(\mathcal S\) is compact
and has a finite decomposition into smooth semialgebraic strata
of dimensions at most \(4K-2\). It is a subset of the earlier
larger comparison family, so \(S_u\) is a nonzero analytic
function of \(d\) for every \(u\in\mathcal S\).

Here is a zero-set argument that also deals with zeros of
higher multiplicity. On each smooth stratum and near each
\((u,d)\) with a zero of exact order \(k\ge1\), the equation
\(\partial_d^{k-1}S_u(d)=0\) locally gives one smooth function
of the stratum parameter, since its \(d\)-derivative is nonzero.
The required joint differentiability follows from the same
uniform positive-distance radial majorants after differentiating
any fixed number of times in \(d\) and once in the model
parameters; one may use the strict common Fresnel-product bound
below one from the fixed nontransparent finite-contrast reference,
and positive denominators in a neighborhood of the compact
parameter arrays. There is no division by a vanishing secant
coefficient inside this comparison formula.
For a tuple of \(m\) simultaneous zeros, apply the argument for
each of its \(m\) orders, obtaining locally a graph into
\(\mathbb R^m\) from a manifold of dimension at most \(4K-2\).
For a fixed tuple of orders the corresponding subset is covered
by countably many such coordinate neighborhoods (second
countability), and there are countably many choices of the
orders. If \(m>4K-2\), every graph image has \(m\)-dimensional
measure zero by local Lipschitz parametrization; their union
is null. Endpoint tags and repeated tags also form a null set.
Thus almost every \(4K-1\) tuple gives no common zero anywhere
on \(\mathcal S\). Compactness then yields a uniform positive
minimum of \(\max_{d\in D}|S_u(d)|\), proving (12) for this design.
This count does not assert that every set of \(4K-1\) distances works.

\paragraph{Transfer and necessity of the weight floor.}
In both designs, insert (12) into the coordinate estimate (9);
this proves the global inverse upper bound, and the existing
same-model tangent lower bound holds for every design because its
whole-window pressure derivative is already small. For finite
noise, the interlacing pairs of (11) also have small whole-window
residual, so the same midpoint argument lower-bounds every
sampled experiment. Conversely the compact finite-data residual
fit and (12) give the matching finite-data upper bound including
saturation. The order-one ambiguity in the lower witness is in
ordered weights; it is not a Wasserstein claim.

If the prior merely says every weight is positive but imposes no
uniform floor, the worst local inverse constant is infinite even
at fixed sufficiently small positive spacing bounds. Vary the
position of an interior line of weight \(\epsilon>0\) with all
other lines held fixed and separated. The exact dielectric
material difference and its pressure image are \(O(\epsilon |h|)\)
for a change \(h\) of that position, by the uniform positive-distance
derivative bounds above. A fixed legal nonzero \(h\), with
\(\epsilon\) arbitrarily small, also gives a positive worst-case
ordered-parameter risk at every positive deterministic noise level.
This does not prevent stable recovery of weak lines in a different
metric that discounts their weight.

\section{Global finite-noise behavior with known equal
weights}\label{global-finite-noise-behavior-with-known-equal-weights}

In this section the weight of each line is known and equals \(M/K\). The
ordered coordinate error therefore concerns only the locations. Let
\(p=\|P_x-P_y\|_I\), and let \(B\) denote the difference numerator
defined in the preceding section. The positive-temperature model, known
nontransparent reference, separate within-spectrum spacing constraints,
and deterministic pressure noise on \(I\) are unchanged.

For equal known weights one can prove both a global worst Lipschitz
ratio of order \(\Delta^{-(K-1)}\) and the more informative noise law \[
 \boxed{\mathcal R^{\rm eq}_\Delta(\delta)\asymp
 \min\{1,\delta^{1/K},\delta/\Delta^{K-1}\}.} \tag{3}
\] The following argument is separate from the local derivative
calculation.

For the upper bound, expanding \(B/(D_xD_y)\) at infinity through
\(t^{-K-1}\) and applying the uniform pressure comparison in the
preceding section gives \[
 \left|\sum_i(x_i^j-y_i^j)\right|\le C p,\quad 1\le j\le K .
\] Indeed the coefficients of \(\prod_i(1+x_i/t)^{-1}(1+y_i/t)^{-1}\)
through fixed order are uniformly bounded, and \(w>0\) is fixed.

Discard pairs with zero displacement. Associate to each remaining pair
its closed interval between \(x_i,y_i\), with sign
\(\operatorname{sgn}(y_i-x_i)\). Both its lower and upper endpoints
increase with index. Consecutive intervals of opposite signs are
separated by at least \(\Delta\), since their facing endpoints are
either two x nodes or two y nodes. For each change of sign put a root at
the midpoint of the intervening gap. Let \(Q\) be the product of these
linear factors with overall sign chosen to agree with every
interval\textquotesingle s sign. Its degree \(r\le K-1\), and all
coefficients are uniformly bounded. Each root is outside every interval,
at distance at least \(\Delta/2\). For a primitive \(G\) of \(Q\) with
zero constant term, the moment estimate gives \[
 Cp\ge\left|\sum_i[G(y_i)-G(x_i)]\right|
 =\sum_i\int_{\min(x_i,y_i)}^{\max(x_i,y_i)}|Q(u)|\,du .
\] On the middle half of the longest interval of length
\(l=\max_i|x_i-y_i|>0\), each root is also at least \(l/4\) away. Thus
\(p\ge c l\max(\Delta,l)^{K-1}\), using boundedness of the band to
replace \(r\) by \(K-1\) at constant cost. This proves the upper bound
in (3) by consistency. The zero-displacement case is immediate.

For the lower bound put \(f(z)=\prod_{i=0}^{K-1}(z-i)\). For
\(0<u\le u_0\) sufficiently small the roots \(z_i(u)\) of \(f(z)=u\) are
real, simple and within \(1/8\) of their respective integers, with
\(|z_i(u)-i|\asymp u\). This follows from the inverse function theorem
at each simple root, and these K roots exhaust the degree. Choose a
fixed \(h_0>0\) small enough that \(x_i=x_*+hi\), \(y_i=x_*+hz_i(u)\)
stay in the band for \(0<h\le h_0\), with \(x_*=(a+b)/2\). Take
\(h\ge2\Delta\) so the gaps exceed \(\Delta\). Then
\(D_y-D_x=(-1)^{K+1}u h^K\), by substitution of \(-(t+x_*)/h\) into
\(f\). As \(E_x-1=wD_x'/D_x\) and the derivatives of both denominators
agree, \[
 B=wD_x'(D_y-D_x),\qquad p\asymp uh^K,\qquad l\asymp uh .
\] The leading coefficient of \(D_x'\) is K and the rest are bounded. To
cover all positive noise radii take \[
 h=\min\{h_0,\max(2\Delta,\delta^{1/K})\},\qquad
 u=\min\{u_0,2\delta/(C_2 h^K)\},
\] where \(p\le C_2uh^K\) and \(2\Delta\le h_0\). The midpoint argument
yields error at least a constant times \(\min(h,\delta/h^{K-1})\). For
\(\delta^{1/K}\le2\Delta\), this is comparable to
\(\delta/\Delta^{K-1}\) up to fixed factors. Between the cutoffs it
equals \(\delta^{1/K}\), and above \(h_0\) it is constant. This proves
(3). Taking \(h=2\Delta\) and \(u\downarrow0\) at a fixed base also
witnesses the local and global Lipschitz exponents. In particular the
equal-weight linear law alone cannot describe saturation.

\section{Pressure errors and a growing Matsubara
block}\label{pressure-errors-and-a-growing-matsubara-block}

Equation numbers within this section are local.

For the full positive-temperature pressure, two admissible spectra whose
pressure curves differ by at most \(\delta_P\) on the measured window
satisfy \[
 \boxed{\displaystyle
 \left(\sum_{n=0}^\infty e^{-2Rn}
 |\varepsilon_1(i\xi_n)-\varepsilon_2(i\xi_n)|^2\right)^{1/2}
 \le C(\delta_P/P_*)^\alpha .}
 \tag{1}
\] Here \(R<\infty\), \(P_*>0\) and \(\alpha>0\) are fixed independently
of the spectra, noise and block length. In particular, for
\textbf{every} integer \(N\ge1\), \[
 \boxed{\displaystyle
 \max_{0\le n<N}|\Delta\varepsilon(i\xi_n)|
 \le C e^{R(N-1)}(\delta_P/P_*)^\alpha .}
 \tag{2}
\] The proof uses one fixed vertical segment in a dimensionless complex
separation variable. The leading single-reflection endpoint terms on
this segment are orthogonal Fourier modes. All errors are bounded
relative to their weighted coefficient norm, including when the
high-index tail is unknown.

\subsection{Normalization and data}\label{normalization-and-data}

Consider local isotropic nonmagnetic half-spaces in vacuum. Put \[
 \nu=2\pi k_BT/\hbar,\quad \gamma=\nu/c,\quad
 \xi_n=n\nu,\quad z=2\gamma d,\quad
 u=\sqrt{k_\perp^2+(n\gamma)^2}/\gamma .
\] For \(j=1,2\) write \[
 X_{jn}=1+\int_{[a,b]}\frac{d\mu_j(x)}{\nu^2n^2+x},\qquad
 F_n=1+\int_{[a_f,b_f]}\frac{d\rho(x)}{\nu^2n^2+x}.
\] The measures are positive with masses \(M,M,M_f>0\), respectively.
Both bands are compact in \((0,\infty)\), with \(a<b\). The reference
\(\rho\) is fixed and known. Write \(D_n=X_{1n}-X_{2n}\), \(X_*=1+M/a\),
\(F_*=1+M_f/a_f\). The measured interval is \(I=(d_0,d_1)\),
\(0<d_0<d_1<\infty\), and \(\delta_P\) bounds \(\|P_1-P_2\|_I\).

For \(v=(n/u)^2\) and \(w=\sqrt{1+(X-1)v}\), use \[
 r_{\rm TE}(X,v)=\frac{1-w}{1+w},\qquad
 r_{\rm TM}(X,v)=\frac{X-w}{X+w},\qquad
 U_{jp}=r_p(F_n,v)r_p(X_{jn},v).
\] The point \(u=n=0\) is irrelevant to integration.
Define
\[
A_j(z)=-\pi P_j\bigl(z/(2\gamma)\bigr)/(k_BT\gamma^3).
\]
Then the exact pressure difference is \[
 A(z)=A_1(z)-A_2(z)
 =\sum_{n\ge0}{}'\int_n^\infty u^2
 \sum_{p=\rm TE,TM}\sum_{m\ge1}(U_{1p}^m-U_{2p}^m)e^{-muz}\,du .
 \tag{3}
\] Here \(m\) counts reflection orders, the prime halves index zero, and
\(k_\perp q\,dk_\perp=\gamma^3u^2du\) with \(q=\gamma u\). For every
\(h>0\), on \(\Re z\ge h\), \[
 |A(z)|\le B_h:=4\int_0^\infty\frac{u^2(1+u)}{e^{hu}-1}\,du<\infty .
 \tag{4}
\] This follows by counting the indices \(0\le n\le u\) and using
\(|U_{jp}|\le1\). Absolute domination on every such half-plane gives
holomorphy for \(\Re z>0\). Only the physical curves are continued in
the proof.

\subsection{Endpoint coefficients and uniform Fresnel
control}\label{endpoint-coefficients-and-uniform-fresnel-control}

Let \(J(X)=(X-1)/(X+1)\), \(H(X)=(\sqrt X-1)/(\sqrt X+1)\). The zero
mode of (3) is exactly \(b_0/z^3\), where \[
 b_0=\operatorname{Li}_3(J(F_0)J(X_{10}))
     -\operatorname{Li}_3(J(F_0)J(X_{20})).
\] Indeed TE vanishes and \(\int_0^\infty u^2 e^{-mzu}du=2/(mz)^3\),
with the two canceled by the prime. The derivative of
\(\operatorname{Li}_3(t)=\sum_{m\ge1}t^m/m^3\) is at least one on
\([0,1)\), and bounded there by \(\sum m^{-2}\). Thus
\(|b_0|\asymp|D_0|\), with the lower constant positive since \(F_0>1\).

For \(n\ge1\) put \[
 f_n(u)=u^2\sum_p(U_{1p}-U_{2p}),\qquad
 b_n=f_n(n)=2n^2 H(F_n)[H(X_{1n})-H(X_{2n})].
 \tag{5}
\] At normal incidence the TE amplitudes are \(-H\) and the TM
amplitudes \(+H\). The two products add. In particular \[
 |b_n|\ge \ell n^2(F_n-1)|D_n|,\qquad
 \ell=\frac{2\min_{[1,X_*]}H'}{(\sqrt{F_*}+1)^2}>0.
 \tag{6}
\] Since \(M_f/(\nu^2+b_f)\le n^2(F_n-1)\le M_f/\nu^2\), this gives
\(|b_n|\asymp|D_n|\) uniformly. This compensation by the endpoint factor
\(n^2\) is where the stated reference class enters quantitatively.

For a reproducible choice of constants define \[
 K_p(F,X,v)=\frac{r_p(F,v)}{F-1}\,\partial_X r_p(X,v),\qquad
 L=\max_{F,X,v}\sum_p\bigl(|K_p|+|\partial_v K_p|\bigr),
 \qquad C_f=L/\ell ,
\] on \([1,F_*]\times[1,X_*]\times[0,1]\). At \(F=1\) the quotient is
defined by continuity, since it equals
\(\int_0^1\partial_X r_p(1+t(F-1),v)dt\). The formulas are smooth on
this compact box. By integrating in the unknown permittivity, and using
\(u\partial_u v=-2v\), we obtain \[
 \sum_p|U_{1p}-U_{2p}|\le C_f|b_n|/n^2,\qquad
 |f_n'(u)|\le 2 C_f |b_n|u/n^2 . \tag{7}
\] These are secant bounds with no small-contrast approximation. They
remain valid for \(D_n=0\) since then the entire mode difference
vanishes.

\subsection{A single complex segment controls the infinite
sequence}\label{a-single-complex-segment-controls-the-infinite-sequence}

Choose real \(R\ge\max(1,\pi)\), to be increased by a fixed amount
below. On \(z=R+iy\), \(-\pi\le y\le\pi\), let \(\|\cdot\|_2\) use
\(dy/(2\pi)\). Put \[
 a_0=b_0/R^2,\qquad a_n=e^{-nR}b_n\ (n\ge1),\qquad
 V(y)=a_0+\sum_{n\ge1}a_n e^{-iny}.
\] The series is absolutely convergent. Orthogonality gives
\(\|V\|_2=\|a\|_{\ell^2}\). We show that \(zA(z)-V(y)\) has norm at most
half this size. Each estimate is uniform in every sample difference.

\textbf{Static discrepancy.} Its magnitude is
\(|a_0|\,|(1+iy/R)^{-2}-1|\le (2\pi/R)|a_0|\), by integrating the
derivative along the imaginary segment.

\textbf{First reflection, positive indices.} Integration by parts gives
\[
 z\int_n^\infty f_n(u)e^{-zu}du
 =b_n e^{-nz}+\int_n^\infty f_n'(u)e^{-zu}du .
\] By (7) the last integral has magnitude at most \[
 2 C_f |a_n|\left(\frac1{nR}+\frac1{n^2R^2}\right)
 \le \frac{4 C_f}{nR}|a_n| .
\] Summing costs at most \(4 C_f\pi/(\sqrt6 R)\) times
\(\|a\|_{\ell^2}\) by Cauchy--Schwarz. The square summability of \(1/n\)
removes any block-length loss.

\textbf{All higher reflections at positive indices.} For \(m\ge2\), the
difference of powers is bounded by \(m|U_{1p}-U_{2p}|\). Since
\(|z|\le2R\) and \[
 \int_n^\infty u^2 e^{-mRu}du
 =e^{-mnR}\left(\frac{n^2}{mR}+\frac{2n}{(mR)^2}+\frac{2}{(mR)^3}\right),
\] the absolute contribution to \(zA\) for this \((n,m)\) is at most
\(10C_f|a_n|e^{-(m-1)nR}\). Summing over both indices costs at most \[
 10 C_f\frac{e^{-R}}{(1-e^{-R})^2}\|a\|_{\ell^2},
\] using \(|a_n|\le\|a\|_{\ell^2}\). This bound includes every
coincidence of the threshold \(mn\) with another reflection order or
another single-reflection frequency. It requires no separation of those
contributions by Fourier projection.

Fix any \(R\) so large that \[
 \eta_R=\frac{2\pi}{R}+\frac{4 C_f\pi}{\sqrt6 R}
 +10 C_f\frac{e^{-R}}{(1-e^{-R})^2}\le\frac12 . \tag{8}
\] The preceding pointwise bounds give \[
 \|a\|_{\ell^2}\le 2\|z A(z)\|_2
 \le 4R\sup_{|y|\le\pi}|A(R+iy)|. \tag{9}
\] The static coefficient costs an additional fixed factor \(R^2\) when
converting back to \(b_0\). There is no truncation, no sequential
subtraction and no assumed access to complex pressure data.

\subsection{Quantitative continuation from the measured window
only}\label{quantitative-continuation-from-the-measured-window-only}

Choose a closed interval \([l,r]\subset(2\gamma d_0,2\gamma d_1)\) of
positive length \(s=r-l\), set \(h=l/2\), and increase \(R\) if
necessary so that \(R\ge r+1\) and (8) holds. Put \[
 P_*=B_h k_BT\gamma^3/\pi,\qquad
 \epsilon=\delta_P/P_*,\qquad G(z)=A(z)/B_h.
\] Then \(|G|\le1\) on \(\Re z\ge h\) and \(|G|\le\epsilon\) on the slit
\([l,r]\). Suppose first \(0<\epsilon<1\).

For an explicit propagation exponent use the potential \[
 W(z)=\frac1s\int_l^r\log\left|\frac{z+t-2h}{z-t}\right|dt,
 \qquad D=1+\log\frac{4(r-h)}s .
\] It is positive and harmonic off the slit in \(\Re z>h\), zero on the
vertical boundary, and tends uniformly to zero at infinity. Indeed the
squared ratio is \[
 1+\frac{4(\Re z-h)(t-h)}{|z-t|^2}.
\] The logarithmic singularity is integrable and the potential extends
continuously to both sides and endpoints of the slit. For example the
local integral of the singular part on a neighborhood of radius \(\rho\)
is uniformly \(O(\rho(1+|\log\rho|))\) there. On the slit the numerator
is at most \(2(r-h)\). The average of \(-\log|x-t|\) is maximized at the
midpoint, where it equals \(1+\log(2/s)\), by direct integration. Thus
\(W\le D\) there.

Apply the subharmonic maximum principle to \[
 \log|G(z)|-(W(z)/D)\log\epsilon .
\] The boundary upper limits are nonpositive on both faces of the slit
and on \(\Re z=h\). At infinity the upper limit is at most zero by (4)
and decay of \(W\). Equivalently one may exhaust by half-disks and let
their radii increase. Consequently \(|G(z)|\le\epsilon^{W(z)/D}\).
Throughout the segment in Section 3, \[
 \frac{W(R+iy)}D\ge
 \boxed{\displaystyle \alpha=
 \frac1{2D}\log\left(1+
 \frac{4(R-h)(l-h)}{(R-l)^2+\pi^2}\right)>0.} \tag{10}
\] In particular \(\alpha\) is independent of \(N\). This establishes a
real-window to complex-segment bound with no assumption that the
observed noise is analytic. For \(\epsilon\ge1\) the same estimate with
exponent \(\alpha\) follows directly from (4), and for zero error by
letting the positive bound tend to zero.

For explicit assembly, take \[
 c_s=J(F_0)\min_{[1,X_*]}J',\qquad
 c_+=\ell M_f/(\nu^2+b_f).
\] Then \(|b_0|\ge c_s|D_0|\) and \(|b_n|\ge c_+|D_n|\) for \(n\ge1\).
Equations (9) and (10) prove (1) with \[
 C=4RB_h\max\{R^2/c_s,1/c_+\}.
\] Taking individual coordinates gives (2). For example, if
\(L=\log(P_*/\delta_P)>0\) and \(N-1\le \alpha L/(2R)\), the block error
is at most \(C e^{-\alpha L/2}\). The constants can be very unfavorable
for short windows, small reference contrast or small temperature. The
assertion is asymptotic at fixed inputs.

\subsection{Adversarial data and the consequence for spectral
risk}\label{adversarial-data-and-the-consequence-for-spectral-risk}

For an observation \(Y=P_\mu+e\) with \(\|e\|_I\le\delta\), choose any
admissible measure \(\widehat\mu\) satisfying
\(\|P_{\widehat\mu}-Y\|_I\le\delta\). The true measure makes the
feasible set nonempty. The two physical curves then differ by at most
\(2\delta\), so (2) with \(\delta_P=2\delta\) controls the block
produced from this choice. This is an existence guarantee for
reconstruction under worst-case noise. It does not supply an efficient
numerical solver.

By the direct-data estimate proved in the next section, with fixed
constants \(C_J,C_D>0\), \[
 W_1\le C_J/N+\delta_M\exp(C_D N\log(N+1)).
\] Here \(\delta_M\) is the maximum block discrepancy. An additional
fixed prefactor is immaterial. Passing from squared to physical
frequency costs at most \(1/(2\sqrt a)\) by the Lipschitz map
\(x\mapsto\sqrt x\). With \(L=\log(P_*/(2\delta))\), substitution gives
\[
 W_1\le C'/N+C''\exp\{-\alpha L+R(N-1)+C_D N\log(N+1)\}.
\] Choose \(N=\lfloor c L/\log L\rfloor\) with fixed
\(0<c<\alpha/[2(C_D+1)]\). Then \(RN=o(L)\) and
\(N\log(N+1)=(c+o(1))L\), so the second term is exponentially small in
\(L\). Thus this approximation bound and (1) give an upper risk of order
\(\log L/L\). The alternating-residue lower bound proved above uses
precisely the present equal-mass class and allows this reference.
Combining the two bounds yields \[
 \boxed{\displaystyle
 \mathcal R_{W_1}(\delta)\asymp
 \frac{\log\log(P_*/\delta)}{\log(P_*/\delta)}
 \quad(\delta\downarrow0).}
\] The same implication holds for bounded-Lipschitz loss since it is
bounded above by equal-mass transport and the alternating-residue
construction also gives the lower bound for that loss as well. The next
section proves the required approximation inequality.

\section{Weighted rational approximation for direct sample errors}
Work on \(x\in[a,b]\subset(0,\infty)\) in fixed squared-frequency units and let \(t_j=\nu^2 j^2\) with \(t_0=0\). For two equal-mass measures \(\mu_1,\mu_2\), set \(\sigma=\mu_1-\mu_2\) and
\[
 \delta_M=\max_{0\le j<N}\left|\int_a^b (x+t_j)^{-1}\,d\sigma(x)\right|,
 \qquad
 D_N(x)=x\prod_{j=1}^{N-1}\left(1+\frac{x}{t_j}\right).
\]
On \([a,b]\), \(D_N\ge a\) and its supremum and derivative are bounded uniformly in \(N\): use the summability of \(t_j^{-1}\) for the product and its logarithmic derivative. Take any real Lipschitz test \(f\) of seminorm at most one, and subtract its value at \(a\) because \(\sigma\) has mass zero. Hence \(fD_N\) is bounded and Lipschitz with constants independent of \(f,N\). The classical Jackson inequality for algebraic polynomial approximation gives a polynomial \(q\) of degree at most \(N\) with
\[
 \|fD_N-q\|_{[a,b]}\le C/N,\qquad \|q\|_{[a,b]}\le C.
\]
One may obtain this Lipschitz form of the inequality by putting \(x=(a+b)/2+(b-a)\cos\theta/2\), convolving the resulting even periodic function with the normalized nonnegative kernel \((\sin(m\theta/2)/\sin(\theta/2))^4\), and taking \(m=\lfloor N/2\rfloor+1\). The kernel has degree \(2(m-1)\), total unnormalized mass \(\asymp m^3\), and normalized first absolute angular moment \(O(m^{-1})\): split at \(|\theta|=1/m\), where the unnormalized kernel is bounded by \(C\min(m^4,|\theta|^{-4})\), and use the lower mass bound on \(|\theta|\le 1/(2m)\). The resulting even trigonometric polynomial gives the required algebraic polynomial.

Since the roots of \(D_N\) are simple,
\[
 q(x)/D_N(x)=c_\infty+\sum_{j=0}^{N-1}\frac{c_j}{x+t_j},
 \qquad c_j=\frac{q(-t_j)}{D_N'(-t_j)}.
\]
The normalized Chebyshev expansion of \(q\) on \([a,b]\) has uniformly bounded coefficients (by ordinary cosine orthogonality). On \(|x|\le C_0N^2\) its value is bounded by \(\exp(CN\log(N+1))\), using the elementary three-term recurrence for the Chebyshev polynomials after an affine rescaling. Also
\[
 |D_N'(-t_j)|^{-1}
 =\frac{\prod_{i=1}^{N-1}t_i}{\prod_{0\le i<N,\,i\ne j}|t_i-t_j|}.
\]
The numerator is at most \((C N^2)^{N-1}\) and the denominator is at least \((\nu^2)^{N-1}\). Increasing \(C\) yields \(\sum_j |c_j|\le\exp(CN\log(N+1))\). The constant \(c_\infty\) integrates to zero. The error in replacing \(f\) by \(q/D_N\) is at most \(C/N\), multiplied by the total variation bound \(2M\). Taking the supremum over the Lipschitz tests proves
\[
 W_1(\mu_1,\mu_2)
 \le C/N+\delta_M\exp(CN\log(N+1)).
\]
The physical-frequency transport cost is bounded by this quantity times the Lipschitz constant of \(x\mapsto\sqrt{x}\). Bounded Lipschitz distance is at most the physical-frequency transport cost. This estimate alone requires direct sample errors; its use for actual pressure data depends on the separate transfer inequality just proved.

\section{Optimal finite-sampling
risk}\label{optimal-finite-sampling-risk}

Retain the equal-mass compact positive oscillator spectra and positive
compact-band reference of Section 9. We replace the entire curve by at
most \(m\) real separation readings with worst-case absolute error
\(\delta\) per value. The errors may be correlated or deterministic. For
fixed physical inputs and \(L=\log(P_*/\delta)\) large, the optimal
worst-case loss is
\[\mathcal R(m,\delta)\asymp\max\{1/(m+1),\log L/L\}.\] This holds for
either physical-frequency transport or bounded Lipschitz loss, even if
locations are continuous functions of prior readings for deterministic
strategies. We prove the upper bound with a fixed real grid. At zero
noise omit the second term. No distance miscalibration or efficient
inversion is assumed.

\subsection{Two comparison norms}\label{two-comparison-norms}

Write \(M\) for the fixed oscillator mass and \(m\) for the number of
measurements. Let
\(T>0,\ \nu=2\pi k_BT/\hbar,\ \gamma=\nu/c,\ t_n=\nu^2 n^2,\ z=2\gamma d\).
The two candidate measures \(\mu_i\) are positive of mass \(M>0\) on
\([a,b]\), \(0<a<b<\infty\). Put \[
 \sigma=\mu_1-\mu_2,\qquad
 X_{in}=1+\int\frac{d\mu_i(x)}{t_n+x},\quad
 D_n=X_{1n}-X_{2n},\quad
 F_n=1+\int\frac{d\rho(x)}{t_n+x}.
\] The known \(\rho\) has mass \(M_f>0\) on
\([a_f,b_f]\subset(0,\infty)\). Loss is total equal-mass \(W_1\) between
\((\sqrt{\cdot})_\#\mu_i\). Fix \(0<d_0<d_1<\infty\) and \[
 2\gamma d_0<l<r<2\gamma d_1,\qquad h=l/2.
\] Define \(A(z)=-\pi(P_1-P_2)(z/(2\gamma))/(k_BT\gamma^3)\). With
\(u=\sqrt{k_\perp^2+(n\gamma)^2}/\gamma,\ v=(n/u)^2,\ w=\sqrt{1+(X-1)v}\),
use \[
 r_{\rm TE}=(1-w)/(1+w),\qquad r_{\rm TM}=(X-w)/(X+w),
 \quad U_{ip}=r_p(F_n,v)r_p(X_{in},v).
\] The exact difference is \[
 A(z)=\sum_{n\ge0}'\int_n^\infty u^2
 \sum_{p}\sum_{k\ge1}(U_{1p}^k-U_{2p}^k)e^{-kuz}\,du. \tag{11.1}
\] Here \(k_\perp q\,dk_\perp=\gamma^3u^2du\) with \(q=\gamma u\), the
prime halves zero, and \(u=n=0\) needs no value. Contractivity and
counting \(n\le u\) give the integrable majorant
\(4u^2(1+u)/(e^{hu}-1)\) on \(\Re z\ge h\). Thus \(A\) is holomorphic on
the open right half-plane.

Use \(J(X)=(X-1)/(X+1)\) and \(H(X)=(\sqrt X-1)/(\sqrt X+1)\). The
static term is \(b_0/z^3\), where \[
 b_0=\operatorname{Li}_3(J(F_0)J(X_{10}))
      -\operatorname{Li}_3(J(F_0)J(X_{20})).
\] Static TE vanishes and the prime cancels the factor two from the
integral. Since \(F_0>1\) and the trilogarithm derivative lies between 1
and \(\sum k^{-2}\) on \([0,1)\), \(|b_0|\asymp |D_0|\). For \(n\ge1\)
define \[
 f_n(u)=u^2\sum_p(U_{1p}-U_{2p}),\quad
 b_n=f_n(n)=2n^2H(F_n)[H(X_{1n})-H(X_{2n})].
\] Both polarizations add at threshold. Uniformly \(|b_n|\asymp |D_n|\)
because \(M_f/(\nu^2+b_f)\le n^2(F_n-1)\le M_f/\nu^2\) and \(H'\) is
strictly positive on the compact parameter ranges. There is a fixed
\(C_f\) with \[
 \sum_p|U_{1p}-U_{2p}|\le C_f|b_n|/n^2,\qquad
 |f_n'(u)|\le 2C_f u |b_n|/n^2 .
\] Indeed integrate the unknown Fresnel derivative along the full
permittivity segment. The functions \(r_p(F,v)/(F-1)\) extend smoothly
by integrating the derivative from 1, and their products with
\(\partial_Xr_p(X,v)\) and first \(v\)-derivatives are bounded on the
compact box. Use \(u\partial_uv=-2v\), enlarging \(C_f\) as needed. Zero
discrepancies give zero columns. The exact power secant is the first
difference times \(\sum_{j=0}^{k-1}U_{1p}^{k-1-j}U_{2p}^j\), bounded in
multiplier by \(k\).

Consequently, with \(\mathcal H=\sup_{\Re z\ge h}|A(z)|\), \[
 \mathcal H\le C_h\left(|D_0|+\sum_{n\ge1} e^{-hn}|D_n|\right). \tag{11.2}
\] Indeed the integral of \(ku^2 e^{-khu}/n^2\) from \(n\) equals
\(e^{-khn}(1/h+2/(nkh^2)+2/(n^2k^2h^3))\), and the geometric sum costs
at most \(1/(1-e^{-h})\) after extracting \(e^{-hn}\).

For the converse norm use the weighted segment comparison of Section 9.3. Fix \(R\ge\max(1,\pi,r+1)\) so
large that \[
 2\pi/R+4C_f\pi/(\sqrt6 R)+10C_f e^{-R}/(1-e^{-R})^2\le1/2 .
\] On \(S=\{R+iy:|y|\le\pi\}\), put \(a_0=b_0/R^2,\ a_n=e^{-Rn}b_n\) for
\(n\ge1\). In normalized \(L^2(dy/(2\pi))\), \(zA\) differs from
\(\sum_{n\ge0}a_ne^{-iny}\) by at most half the coefficient norm. To
check the weights, the static change costs \(2\pi|a_0|/R\), integration
by parts at the first threshold leaves at most \(4C_f|a_n|/(nR)\), and
each \(k\ge2\) costs at most \(10C_f|a_n|e^{-(k-1)nR}\) by the preceding
integral and \(|z|\le2R\). Cauchy--Schwarz and geometric summation give
the displayed choice, including coincident thresholds. Parseval yields
\[
 B_K:=\max_{0\le n\le K}|D_n|
 \le C_R e^{RK}\sup_S |A|. \tag{11.3}
\] Here \(C_R\) absorbs the fixed \(R^2\) at zero. The segment is used
only in the proof.

\subsection{Oscillator extrapolation}\label{oscillator-extrapolation}

For \(y_j=1/(\nu^2j^2)\), \(j\ge1\), equal mass gives \[
 D_j=y_j^2 G(y_j),\qquad G(y)=-\int\frac{x}{1+xy}\,d\sigma(x).
\] This removes the known leading moment exactly. Interpolate \(G\) at
\(y_1,\ldots,y_K\) by the degree at most \(K-1\) polynomial \(I_KG\).
For \(0\le y\le y_K\), the cardinal functions satisfy \[
 |\ell_j(y)|\le\prod_{i\ne j}\frac{y_i}{|y_j-y_i|}
 =\frac{2j^{2K}}{(K-j)!(K+j)!}\le 2e^{2K}.
\] The identity factors \(|i^2-j^2|\) into two integer products. The
factorial product is at least \((K!)^2\). For \(n>K\) the weight
\(y_n^2/y_j^2=(j/n)^4\le1\), so the interpolated contribution to \(D_n\)
is bounded by \(2Ke^{2K}B_K\).

For the kernel \(1/(1+xy)\) the interpolation error is exactly \[
 \frac{(-x)^K\prod_{i=1}^K(y-y_i)}
 {(1+xy)\prod_{i=1}^K(1+xy_i)} .
\] Multiplication by \(1+xy\) and evaluation at \(-1/x\) verify the
identity. Thus positivity, \(\|\sigma\|_{\rm TV}\le2M\), and
\(\prod y_i=\nu^{-2K}/(K!)^2\) give \[
 |D_n|\le 2Ke^{2K} B_K+
 2Mb\, y_n^2 \frac{(b/\nu^2)^K}{(K!)^2},\qquad n>K. \tag{11.4}
\] All denominators are positive up to both band endpoints. No
additional moment equalities are assumed. The absolute term is uniform
even for a vanishing block. Inserting (11.4) into (11.2) gives, for
\(K\ge1\), \[
 \mathcal H\le C\big(e^{3K}B_K+E_K\big),\qquad
 E_K=(b/\nu^2)^K/(K!)^2 . \tag{11.5}
\] The static discrepancy is kept separately in \(B_K\). The bound uses
the whole infinite sum. Dropping the first term of (11.4) for arbitrary
pairs would be unjustified.

\subsection{A real separation grid}\label{a-real-separation-grid}

Take \(m\ge2\) and measure at \[
 x_i=l+(r-l)i/(m-1),\quad d_i=x_i/(2\gamma),\quad 0\le i<m .
\] Here \(x_i\) denotes a dimensionless separation only. Both grid
endpoints are measured. Set \[
 \phi_i(z)=\frac{z-x_i}{z+x_i-2h},\quad
 Q=\prod_i\phi_i,\quad Q_i=\prod_{j\ne i}\phi_j,\qquad
 \theta=\max_{z\in S,\ t\in[l,r]}
 \left|\frac{z-t}{z+t-2h}\right|,\quad \lambda=-\log\theta .
\] The squared denominator exceeds the squared numerator by
\(4(\Re z-h)(t-h)\), so \(0<\theta<1\) and \(\lambda>0\) is fixed. Each
factor has modulus one on the boundary line and at most one inside.

Let \(\epsilon=\max_i|A(x_i)|\). The analytic function \[
 U(z)=\sum_i A(x_i)\frac{Q_i(z)}{Q_i(x_i)}
\] interpolates the sample differences. Writing \(p=m-1\), the sum of
inverse cardinal denominators satisfies \[
 \sum_i |Q_i(x_i)|^{-1}
 \le \left(\frac{2(r-h)p}{r-l}\right)^p
 \sum_{i=0}^p\frac1{i!(p-i)!}
 \le \left(\frac{4e(r-h)}{r-l}\right)^p=:C_0^p .
\] Thus \(\|U\|_{\Re z\ge h}\le C_0^p\epsilon\). The quotient
\((A-U)/Q\) has removable zeros in the denominator and boundary modulus
at most \(\mathcal H+C_0^p\epsilon\). On expanding half-circles centered
at \(h\), \(Q\to1\) uniformly for each fixed grid, so the same bound
holds inside by the maximum principle. This argument takes the radius
limit before varying \(m\). It follows that \[
 \sup_S|A|\le e^{-\lambda m}\mathcal H+2 C_0^{m-1}\epsilon . \tag{11.6}
\] Only differences of physical curves are interpolated; measurement errors are not analytically continued.

Choose once and for all \[
 \kappa=(R+5)/\lambda,\qquad m=\max(2,\lceil\kappa K\rceil).
\] Combining (11.3), (11.5), (11.6) yields \[
 B_K\le C e^{-2K}B_K+C e^{-5K} E_K
       +C e^{(R+\kappa\log C_0)K}\epsilon .
\] For all sufficiently large \(K\) the first coefficient is at most
\(1/2\), uniformly in the two measures. In particular \[
 \boxed{B_K\le C\left(e^{C_1K}\epsilon+
               \exp[-2K\log K+C_2 K]\right).} \tag{11.7}
\] This is the finite real-pressure transfer. The absorption depends on
the relative term in (11.5) costing only \(e^{O(K)}\). A fixed a priori
half-plane bound by itself would leave an \(e^{-O(K)}\) error after
sampling, insufficient for the next step.

\subsection{Reconstruction and risk}\label{reconstruction-and-risk}

For a transcript choose any admissible measure whose pressures are
within \(\delta\) of every observation. The true measure is feasible. A
deterministic choice can be made by successively minimizing the moments
of orders \(1,2,\ldots\) on the nested compact feasible sets. Weak
compactness follows from the fixed compact band and mass, pressure
continuity from (11.1) and domination, and uniqueness in the
intersection from polynomial density. Use an arbitrary fixed admissible
output for infeasible data. For the true and chosen measures, \[
 \epsilon\le 2\pi\delta/(k_BT\gamma^3)=C_*e^{-L},
 \quad C_*=2\pi P_* /(k_BT\gamma^3).
\] For sufficiently large \(L\) take \(K=\lfloor L/\log L\rfloor\). Then
\(K=o(L)\), \(K\log K=(1+o(1))L\), and (11.7) gives
\(B_K\le \exp[-L+o(L)]\).

For clarity, the weighted approximation of Section 10 can be used with a
smaller block \(0,\ldots,J\), \(J=\lfloor K/4\rfloor\) (here \(J\) is an
integer). Define \[
 W_J(x)=x\prod_{i=1}^J(1+x/t_i).
\] It is at least \(a\) on the band and uniformly bounded there with its
first derivative since \(\sum_{i\ge1}t_i^{-1}<\infty\). For a
physical-frequency 1-Lipschitz test subtract its value at \(\sqrt a\)
and compose with \(\sqrt x\) to obtain \(g\), of Lipschitz constant at
most \(1/(2\sqrt a)\). Jackson approximation of \(g W_J\) gives a
polynomial \(q\) of degree at most \(J+1\), uniformly bounded on the
band with error \(C/(J+1)\). In the partial fractions of \(q/W_J\) the
constant integrates to zero. The residues are \(q(-t_j)/W_J'(-t_j)\),
including zero. Direct multiplication gives \[
 W_J'(0)=1,\qquad
 |W_J'(-t_j)|=\frac{(J-j)!(J+j)!}{2(J!)^2}\ge\tfrac12
 \quad(1\le j\le J).
\] The Chebyshev expansion on the band has bounded coefficients and the
rescaled evaluation arguments have magnitude at most \(C(J+1)^2\). The
three-term recurrence therefore bounds the sum of absolute residues by
\(\exp[2(J+1)\log(J+1)+O(J+1)]\). Integrating the uniform approximation
error against total variation at most \(2M\) and using equal-mass
transport duality gives \[
 W_1((\sqrt{\cdot})_\#\mu_1,(\sqrt{\cdot})_\#\mu_2)
 \le \frac{C}{J+1}+
 B_K\exp[2(J+1)\log(J+1)+O(J+1)]
 \le \frac{C}{K}+\exp[-L/2+o(L)] .
\] Using fewer indices here leaves slack for both the deterministic
noise and the absolute extrapolation error. No extra separations are
used.

\subsection{A necessary count at exact
data}\label{a-necessary-count-at-exact-data}

For \(m\) samples, place \(m+2\) equally spaced nodes in the allowed
physical-frequency interval. On the zero-mass coefficient hyperplane
take the sphere \(\|x\|_1=2M\), an odd radial parametrization of
\(S^m\). The positive and negative parts are two positive measures of
mass \(M\) on the squared nodes. Their supports in physical frequency
are disjoint, separated by at least one spacing, so their Wasserstein
distance is at least \(M(\sqrt b-\sqrt a)/(m+1)\). Bounded-Lipschitz
loss on that fixed interval is equivalent up to constants by subtracting
a constant from a unit Lipschitz test and rescaling. The exact
transcript is a continuous map into \(\mathbb R^m\) also for
deterministic adaptive designs whose choices are continuous in prior
readings, by induction and joint pressure continuity. Borsuk-\/-Ulam
gives an antipodal pair with identical readings, hence also identical
locations. One reconstruction loss is at least half the
pair\textquotesingle s distance. The continuum-noise hard pair
additionally gives identical midpoint data at every location in the
window.

For a general finite budget \(m\), use a grid with \(K\) of order
\(\min(m/\kappa,L/\log L)\) and ignore extra samples. The same
shorter-block estimate works: its noise term is at most
\(\exp[-L+2(J+1)\log(J+1)+O(K)]\), and the factorial term at most
\(\exp[-2K\log K+2(J+1)\log(J+1)+O(K)]\), with \(J=\lfloor K/4\rfloor\).
Thus the joint risk is comparable to \(\max\{1/(m+1),\log L/L\}\) at
small positive noise; at zero noise omit the second term. When \(K\) is
bounded the fixed diameter gives the upper estimate. No randomized or
discontinuous adaptive lower bound is asserted.

\section{An unknown common distance
zero}\label{an-unknown-common-distance-zero}

Fix \(T>0,\ \nu=2\pi k_BT/\hbar,\ \gamma=\nu/c,\ t_n=\nu^2n^2\). Unknown
positive measures have mass \(M>0\) on \([a,b]\), \(0<a<b<\infty\). The
known reference \(\rho\) has positive mass \(M_f\) on a compact positive
band \([a_f,b_f]\), as in Section 9.1. Each candidate has one
\(s\in[-s_0,s_0]\), \(0\le s_0<d_0/4\). The nominal window has endpoints
\(0<d_0<d_1<\infty\). At each of \(m\) nominal distances the absolute
error in \(P_\mu(d_i+s)\) is at most \(\delta\).

Let \(\mathcal R_{\rm na},\mathcal R_{\rm ca}\) be minimax risks in
total \(W_1\) for \(\eta_\mu=(\sqrt{\cdot})_\#\mu\), taking the worst
case over spectra, offsets and admissible transcripts, with arbitrary
deterministic decoders. Designs are respectively nonadaptive or
deterministic with each distance continuous in prior readings. For fixed
\(P_*>0\), set \(L=\log(P_*/\delta)\), \(\psi(\delta)=\log L/L\) for
sufficiently large \(L\), and \(\psi(0)=0\). Uniformly in integers
\(m\ge0\), \[
 c\max\{(m+1)^{-1},\psi(\delta)\}
 \le\mathcal R_{\rm ca}\le\mathcal R_{\rm na}
 \le C\max\{(m+1)^{-1},\psi(\delta)\}. \tag{12.1}
\] All constants are fixed independently of \(m,\delta\) and the two
candidates. For a fixed \(\kappa\ge2\) specified below take \[
 K=\left\lfloor\min\{m/\kappa,L/\log L\}\right\rfloor ,
\] omitting the noise cap at zero. For \(K\ge K_0\) the same decoder
satisfies \[
 2\gamma|\widehat s-s|\le X\le
 C\big[e^{C_1K}\delta/P_*+\exp(-2K\log K+C_2K)\big], \tag{12.2}
\] where \(X\) below compares any two feasible candidates. Bounded \(K\)
admits the trivial offset bound \(2s_0\) in physical distance. For
\(m\ge\kappa L/\log L\) the upper bound in (12.2) is
\(C\exp[-L+O(L/\log L)]\). No matching offset lower bound is claimed.

\subsection{Physical pressure and tail
control}\label{physical-pressure-and-tail-control}

Write \(z=2\gamma d,\ \tau_i=2\gamma s_i,\ \tau_*=2\gamma s_0\) and \[
 X_{in}=1+\int\frac{d\mu_i(x)}{t_n+x},\qquad
 F_n=1+\int\frac{d\rho(x)}{t_n+x},\qquad D_n=X_{1n}-X_{2n}.
\] Normalize \(A_i(w)=-\pi P_{\mu_i}(w/(2\gamma))/(k_BT\gamma^3)\) and
put \(G(z)=A_1(z+\tau_1)-A_2(z+\tau_2)\). Fix \[
 2\gamma d_0<l<r<2\gamma d_1,\qquad \tau_*<h<l,\qquad h'=h-\tau_*>0 .
\] Both arguments stay in \(\Re w\ge h'\) throughout \(\Re z\ge h\).

With
\(u=q/\gamma,\ q=\sqrt{k_\perp^2+(n\gamma)^2},\ v=(n/u)^2,\ p_X=\sqrt{1+(X-1)v}\),
use \[
 r_{\rm TE}=(1-p_X)/(1+p_X),\quad r_{\rm TM}=(X-p_X)/(X+p_X),
 \quad U_{ip}=r_p(F_n,v)r_p(X_{in},v).
\] The transverse weight is \(k_\perp q\,dk_\perp=\gamma^3u^2du\). The
exact formula is \[
 A_i(w)=\sum_{n\ge0}'\int_n^\infty u^2\sum_{p={\rm TE,TM}}
 \sum_{k\ge1}U_{ip}^k e^{-kuw}\,du=B_i/w^3+T_i(w).
\] Here \(T_i\) comprises all positive indices and reflection orders.
The static TE coefficient vanishes, and the prime cancels the two in
\(2/(kw)^3\). Thus with \(J_s(x)=(x-1)/(x+1)\), \[
 B_i=\operatorname{Li}_3(J_s(F_0)J_s(X_{i0})),\qquad
 0<B_-\le B_i\le B_+,\qquad |\Delta B|\asymp|D_0|,
\] where \(\Delta\) denotes first minus second. This follows from
\(X_{i0}\in[1+M/b,1+M/a]\), \(F_0>1\) and
\(1\le\operatorname{Li}_3'(t)\le\sum k^{-2}\) on \([0,1)\). Neither
\(B_i\) is given to the decoder.

Contractivity gives the integrable bound \(2u^2(1+u)/(e^{h'u}-1)\)
counting \(n\le u\). This proves holomorphy on the open right half-plane
and joint real continuity in distance and weak measure. Using \(h'/2\)
in the bound and Cauchy\textquotesingle s estimate gives uniform first
derivatives for \(\Re w\ge h'\). For \(x=\Re w\ge2\), \[
 |T_i(w)|+|T_i'(w)|\le Ce^{-x}.
\] Indeed \(ku\ge1\) on this tail, so after extracting \(e^{-(x-1)}\)
the majorant uses \(u^2(1+ku)e^{-ku}\) on \(u\ge1\), summable and
integrable with the same count.

For \(n\ge1\) let \(H_0(X)=(\sqrt X-1)/(\sqrt X+1)\), \[
 f_n(u)=u^2\sum_p(U_{1p}-U_{2p}),\quad
 b_n=f_n(n)=2n^2H_0(F_n)[H_0(X_{1n})-H_0(X_{2n})].
\] Both polarization products add at threshold. Since \(n^2(F_n-1)\)
lies between \(M_f/(\nu^2+b_f)\) and \(M_f/\nu^2\), \(|b_n|\asymp|D_n|\)
by compactness and \(H_0'>0\). Integrating the Fresnel derivatives along
the reference and unknown permittivity segments factors
\(U_{1p}-U_{2p}\) as \((F_n-1)D_n\) times a function bounded with its
first \(v\)-derivative. Using \(u\partial_uv=-2v\) gives \[
 \sum_p|U_{1p}-U_{2p}|\le C_f|b_n|/n^2,\quad
 |f_n'|\le 2C_fu|b_n|/n^2.
\] The power difference multiplier is at most \(k\). Integrating
\(ku^2e^{-kxu}/n^2\) from \(n\) gives
\(e^{-kxn}(1/x+2/(nkx^2)+2/(n^2k^2x^3))\). Therefore \[
 |T_1(w)-T_2(w)|\le C_{h'}\sum_{n\ge1}e^{-xn}|D_n|\qquad(x\ge h'). \tag{12.3}
\]

\subsection{Joint comparison on a fixed compact
set}\label{joint-comparison-on-a-fixed-compact-set}

Choose \(A>\max(\pi,r+\tau_*+1,2\tau_*+2)\). On \(w=A+iy,\ |y|\le\pi\),
compare \(w(A_1-A_2)(w)\) to \(\sum_{n\ge0}a_ne^{-iny}\), where
\(a_0=\Delta B/A^2,\ a_n=e^{-An}b_n\) for \(n\ge1\). In normalized
\(dy/(2\pi)\) the error in \(L^2\) is at most \[
 \left(\frac{2\pi}A+\frac{4C_f\pi}{\sqrt6 A}
       +\frac{10C_fe^{-A}}{(1-e^{-A})^2}\right)\|a\|_{\ell^2}.
\] The static error compares \((1+iy/A)^{-2}\) with 1. Integration by
parts in the first reflection leaves \(\int_n^\infty f_n'(u)e^{-wu}du\),
bounded by \(4C_f|a_n|/(nA)\), summed by Cauchy--Schwarz. The upper
endpoint vanishes. For \(k\ge2\) the integral preceding (12.3) and
\(|w|\le2A\) cost at most \(10C_f|a_n|e^{-(k-1)nA}\) per term. Sum using
\((k-1)n\ge k-1+n-1\), including all coincident thresholds.

Fix \(A\) with parenthesis at most \(1/2\). Parseval on the full period,
followed by undoing the static weight, yields \[
 Y:=|\Delta B|+\left(\sum_{n\ge1}e^{-2An}|D_n|^2\right)^{1/2}
 \le C_A\sup_{|y|\le\pi}|(A_1-A_2)(A+iy)|,\qquad
 X=Y+|\Delta\tau|.
\] Set \(\mathcal S=[A-\tau_*,A+\tau_*]+i[-\pi,\pi]\). The identity \[
 (A_1-A_2)(w)=G(w-\tau_1)+A_2(w+\tau_2-\tau_1)-A_2(w)
\] implies \(Y\le C_A(\sup_{\mathcal S}|G|+|\Delta\tau|)\). The
translation segment has real part at least \(A-2\tau_*>2\). This step
alone does not allow absorption.

For \(x\ge A+\tau_*+2\) first compare tails at \(x+\tau_1\), then
translate the second. Equation (12.3), Cauchy--Schwarz and the
individual tail derivative give \[
 |T_1(x+\tau_1)-T_2(x+\tau_2)|
 \le C Y\left(\sum_{n\ge1}e^{-2(x-\tau_*-A)n}\right)^{1/2}
      +Ce^{-x+\tau_*}|\Delta\tau|
 \le C_A e^{-x}X. \tag{12.4}
\] The constants may grow with the already fixed \(A\).

For real \(x=R,2R\) let \(S_i(x)=B_i/(x+\tau_i)^3\). Uniformly for large
\(R\), \(S_i(x)\asymp R^{-3}\), so taking inverse cube roots costs at
most \(CR^4\). The resulting functions are \(p_i x+q_i\),
\(p_i=B_i^{-1/3},\ q_i=p_i\tau_i\). If
\(D=\max_{x=R,2R}|S_1(x)-S_2(x)|\), subtraction divided by \(R\) bounds
\(|\Delta p|\le CR^3D\), while twice the first value minus the second
gives \(|\Delta q|\le CR^4D\). Since \(p_i\) stay uniformly positive and
\(q_i\) bounded, recovering \(p_i^{-3}\) and \(q_i/p_i\) gives \[
 |\Delta B|+|\Delta\tau|\le CR^4D .
\] Only the static functions enter the inverse cube root. Using (12.4)
to bound \(D\) and then the rectangle estimate yields \[
 X\le C_A\sup_{\mathcal S}|G|+C_A R^4\max_{R,2R}|G|
       +C_A R^4e^{-R}X .
\] Fix \(R\ge A+\tau_*+2\) large enough that the last coefficient is at
most \(1/2\). This proves \[
 \boxed{X\le C_{\mathcal K}\sup_{\mathcal K}|G|,\qquad
 \mathcal K=\mathcal S\cup\{R,2R\}.} \tag{12.5}
\] The order of choices matters. Both \(A,R\) are fixed before the block
size, sample count or noise is chosen. Every point of \(\mathcal K\) has
real part greater than \(r>h\).

\subsection{Relative control on the whole
half-plane}\label{relative-control-on-the-whole-half-plane}

Put \(\mathcal H=\sup_{\Re z\ge h}|G(z)|\) and
\(B_K^{\rm blk}=\max_{0\le n\le K}|D_n|\le C e^{AK}X\). Decompose \(G\)
at \(z+\tau_1\) and translate the second \emph{full} curve along a
segment in \(\Re w\ge h'\). The derivative bound, static formula and
(12.3) give \[
 \mathcal H\le C\left(|\Delta\tau|+|\Delta B|+
                \sum_{n\ge1}e^{-h'n}|D_n|\right). \tag{12.6}
\] The positive margin \(h'\) applies even at the adverse extreme shift.

For \(y_j=(\nu j)^{-2}\), \(j\ge1\), mass equality implies
\(D_j=y_j^2g(y_j)\), where \(g(y)=-\int x(1+xy)^{-1}d(\mu_1-\mu_2)(x)\).
Interpolate \(g\) at \(y_1,\ldots,y_K\). On \([0,y_K]\), the \(j\)th
cardinal polynomial is bounded by \[
 \prod_{i\ne j}\frac{j^2}{|i^2-j^2|}
 =\frac{2j^{2K}}{(K-j)!(K+j)!}\le2e^{2K}.
\] This uses \((K-j)!(K+j)!\ge(K!)^2\). The interpolation error for
\((1+xy)^{-1}\) equals \[
 \frac{(-x)^K\prod_{i=1}^K(y-y_i)}
 {(1+xy)\prod_{i=1}^K(1+xy_i)}
\] by clearing the denominator and evaluating at \(-1/x\). For \(n>K\),
\(y_n^2/y_j^2=(j/n)^4\le1\). Using total variation at most \(2M\) and
the product of the nodes gives \[
 |D_n|\le2Ke^{2K} B_K^{\rm blk}+2Mb\,y_n^2 E_K,\qquad
 E_K=(b/\nu^2)^K/(K!)^2.
\] Static index zero is retained separately. Substitution into (12.6),
using summability at \(h'\), proves \[
 \boxed{\mathcal H\le C(e^{(A+3)K}X+E_K).} \tag{12.7}
\] The remainder is absolute even when the dielectric block vanishes.
Neither the shift nor any low-frequency error has been included in that
remainder.

\subsection{One real grid controls the entire compact
set}\label{one-real-grid-controls-the-entire-compact-set}

For \(m\ge2\) take the nominal dimensionless grid \(l+i(r-l)/(m-1)\),
\(0\le i<m\), divided by \(2\gamma\) for physical readings. If only
\(q\) readings are used, \(2\le q\le m\), put \(p=q-1\),
\(j_*=\lfloor(m-1)/p\rfloor\), and retain indices \(ij_*\),
\(0\le i\le p\). These nodes \(\zeta_i\) have common spacing
\(d_g\ge(r-l)/(2p)\) because \(\lfloor u\rfloor\ge u/2\) for \(u\ge1\).
They end at or before \(r\), and span at least half the interval. For
\(q=m\) both endpoints are used.

Set \[
 \phi_i(z)=\frac{z-\zeta_i}{z+\zeta_i-2h},\quad
 Q=\prod_i\phi_i,\quad Q_i=\prod_{j\ne i}\phi_j,\quad
 \lambda=-\log\max_{\substack{z\in\mathcal K\\t\in[l,r]}}
       \left|\frac{z-t}{z+t-2h}\right|.
\] The squared denominator exceeds the squared numerator by
\(4(\Re z-h)(t-h)\). Thus \(\lambda>0\) by compactness, including the
whole rectangle, its corners and both distant points. It is finite since
\(\Re z>r\) on \(\mathcal K\). The factors are analytic on the closed
half-plane and have modulus one on its boundary. In particular
\(\sup_{\mathcal K}|Q|\le e^{-\lambda q}\). Using a constant computed
only on the central vertical line would not justify this step.

For \(\epsilon=\max_i|G(\zeta_i)|\), form
\(U(z)=\sum_iG(\zeta_i)Q_i(z)/Q_i(\zeta_i)\). It interpolates the
physical differences. Since
\(\prod_{j\ne i}|\zeta_i-\zeta_j|=d_g^p i!(p-i)!\), \[
 \sum_i|Q_i(\zeta_i)|^{-1}
 \le\left(\frac{4(r-h)p}{r-l}\right)^p\frac{2^p}{p!}
 \le C_0^p,\qquad C_0=\frac{8e(r-h)}{r-l}.
\] Hence \(\|U\|_{\Re z\ge h}\le C_0^p\epsilon\). Each zero of \(Q\) in
\((G-U)/Q\) is removable. On the boundary line the quotient has modulus
at most \(\mathcal H+C_0^p\epsilon\). On expanding half-circles centered
at \(h\), \(Q\to1\) uniformly for each fixed grid since
\(\phi_i-1=-2(\zeta_i-h)/(z+\zeta_i-2h)\). The half-disk maximum
principle followed by the radius limit proves the same quotient bound
throughout. Thus \[
 \sup_{\mathcal K}|G|\le e^{-\lambda q}\mathcal H+2C_0^{q-1}\epsilon . \tag{12.8}
\] The argument never continues the noise.

Choose \[
 \kappa=\max\{2,(A+5)/\lambda\},\qquad q=\lceil\kappa K\rceil .
\] For the capped \(K\ge1\), \(2\le q\le m\). Combining (12.5), (12.7),
(12.8) gives \[
 X\le C e^{-2K}X+C e^{-\lambda q}E_K+
       C e^{\kappa K\log C_0}\epsilon .
\] The first term absorbs for \(K\ge K_0\), where \(K_0\) is fixed. Two
candidates fitting the same transcript satisfy
\(\epsilon\le2\pi\delta/(k_BT\gamma^3)\). The estimate \(K!\ge(K/e)^K\)
now proves (12.2). At zero noise the factorial term remains. There is no
assertion of exact offset determination at a finite budget.

\subsection{Spectral consequence for all
budgets}\label{spectral-consequence-for-all-budgets}

Take \(J=\lfloor K/4\rfloor,\ N=J+1\). For clarity, the weighted
approximation of Section 10 uses \(W(x)=x\prod_{j=1}^J(1+x/t_j)\). It is
at least \(a\) on the band with uniformly bounded value and derivative
by \(\sum_{j\ge1}1/t_j<\infty\). A physical 1-Lipschitz test pulled back
by the square root and anchored at \(\sqrt a\) has bounded norm and
Lipschitz constant at most \(1/(2\sqrt a)\). Multiply it by \(W\) and
use Jackson approximation by a polynomial \(P\) of degree at most \(N\)
with error \(C/N\) and bounded band norm. In \(P/W\) the constant
integrates to zero by equal mass. The residues are \(P(-t_j)/W'(-t_j)\),
where \(W'(0)=1\) and \[
 |W'(-t_j)|=\frac{(J-j)!(J+j)!}{2(J!)^2}\ge1/2,\quad 1\le j\le J .
\] The scaled Chebyshev arguments are \(O(N^2)\) at every pole, so
bounded expansion coefficients and the three-term recurrence bound the
residue sum by \(\exp(2N\log N+O(N))\). Total variation and transport
duality give \[
 \begin{aligned}
 W_1(\eta_{\mu_1},\eta_{\mu_2})
 &\le C/N+C e^{AK}X\exp(2N\log N+O(N))\\
 &\le C/K+C(\delta/P_*)e^{K\log K/2+CK}
             +C e^{-3K\log K/2+CK}. 
 \end{aligned}\tag{12.9}
\] The factor \(e^{AK}\) converts the weighted discrepancy to a block
and is included in the linear exponent. With positive noise
\(K\log K\le L\) and \(CK\le CL/\log L\), so the noise term is at most
\(Ce^{-L/4}\) for sufficiently large \(L\). With exact readings it
vanishes. The factorial contribution is \(O(1/K)\) uniformly beyond a
fixed threshold. The floor in \(K\) changes the comparison in (12.1)
only by constants. Choose the small-noise threshold so that the noise
cap alone cannot cause \(K<K_0\). Remaining bounded budgets, including
zero and one reading, are covered by the diameter
\(M(\sqrt b-\sqrt a)\).

Use any feasible pair for the retained constraints, with an arbitrary
fallback on impossible transcripts. A deterministic choice minimizes the
shift first, then successively the positive integer moments on nested
compact feasible sets. The parameter space is compact in weak measure
times the offset interval, each constraint is closed by the physical
estimate above, and polynomial density gives uniqueness in the
intersection. The true pair is feasible. Both upper guarantees hold for
this one decoder.

\subsection{Lower bounds and scope}\label{lower-bounds-and-scope}

Restrict to \(s=0\) throughout. On \(m+2\) equally spaced physical
frequencies \(\omega_i\) from \(\sqrt a\) to \(\sqrt b\), take the
Euclidean unit sphere in \(\sum v_i=0\), a copy of \(S^m\). Assign mass
\(M(v_i)_+/(\|v\|_1/2)\) at \(\omega_i^2\). The map is continuous, the
denominator at least \(1/2\), and antipodes give fixed-mass measures on
disjoint supports. The exact transcript is continuous into
\(\mathbb R^m\) by joint pressure continuity and induction on the
distance rules. Borsuk--Ulam gives an antipodal coincidence, also
trivial for \(m=0\). Every coupling moves all \(M\) by at least one
physical spacing. Thus one error is at least
\(M(\sqrt b-\sqrt a)/(2(m+1))\), also under noise since exact
transcripts are allowed.

For positive noise use the Sections 2--3 pair with
\(N'=\lceil L/\log L\rceil\). Specifically, on \(N'+2\) equally spaced
squared nodes \(x_i\) take the residues of \[
 \frac{\prod_{j=0}^{N'-1}(t-t_j)}{\prod_i(t+x_i)}.
\] Their alternating signs and zero sum follow from simple poles and
decay as \(t^{-2}\). Normalize each sign to mass \(M\). Static and the
next \(N'-1\) values agree. With \(n=N'+1,\ \Delta=(b-a)/n\), the
unnormalized positive sum is at least
\(2^{n-1}a\nu^{2(N'-1)}((N'-1)!)^2/(\Delta^n n!)\) by the residue
product. At all later samples the rational function is at most
\(t_j^{-2}\). Equation (12.3) at the window\textquotesingle s positive
lower edge therefore bounds the full pressure gap by
\(CP_*\exp[-2N'\log N'+O(N')]\le2\delta\) for large \(L\). The common
midpoint works at every queried distance. The physical support gap is at
least \(\Delta/(2\sqrt b)\), yielding the second lower bound in (12.1).

This proves the sharp spectral order in both stated design classes.
Bounded-Lipschitz loss is equivalent up to constants to the fixed-mass
physical-frequency transport loss on the compact frequency band, by
subtracting a constant and rescaling its Lipschitz dual test. Holding
one spectrum fixed gives an offset lower bound of order \(\delta\) for a
nonzero offset allowance by the uniform derivative upper bound; the
offset upper bound is not claimed sharp. In the continuum exact-data
case, use arbitrarily large grid budgets and zero noise in the upper
estimates to conclude that both the offset and the spectrum are unique.
The comparison points are only used in the proof; they require no
measurements beyond the nominal window. The grid multiplier may be large
because the farthest comparison point can make \(\lambda\) small. Offset
sharpness, independent distance jitter, randomized designs and a count
lower bound for discontinuous adaptive rules are outside this result.

\section{The sharp scale of the unknown distance calibration error}

Fix a nonzero common offset allowance and set \(L=\log(P_*/\delta)\).
For deterministic absolute pressure error on the entire nominal window,
\[
 c\,(\delta/P_*)\exp(c L/\log L)
 \ \le\ \mathcal R_s(\delta)\
 \le\ C\,(\delta/P_*)\exp(C L/\log L).
\]
The fixed units are absorbed in \(c,C\). The upper bound is the offset
estimate of the preceding section at its noise cap. We prove a physical
matching lower construction in the logarithm of the amplification.

\subsection{Physical normalization and
plan}\label{physical-normalization-and-plan}

Keep \(T>0,\ \nu=2\pi k_BT/\hbar,\ \gamma=\nu/c,\ t_j=\nu^2j^2\), mass
\(M>0\) on \([a,b]\), \(0<a<b<\infty\), and the fixed known positive
reference \(\rho\) of mass \(M_f>0\) on \([a_f,b_f]\subset(0,\infty)\).
Write

\[
z=2\gamma d,\quad [l,r]=[2\gamma d_0,2\gamma d_1],\quad 0<l<r,\quad
 \tau=2\gamma s,\quad |s|\le s_0,\quad 0<s_0<d_0/4.
\]

Bounds on the closed window cover open endpoints too. Risk takes the
infimum over decoders of the worst absolute error for curves
\(P_\mu(d+s)\) with additive error bounded pointwise by \(\delta\).

Let \(A_\mu(z)=-\pi P_\mu(z/(2\gamma))/(k_BT\gamma^3)\). Put

\[
X_j=1+\int(t_j+x)^{-1}d\mu(x),\qquad F_j=1+\int(t_j+x)^{-1}d\rho(x).
\]

With \(v=(j/u)^2,\ p_X=\sqrt{1+(X-1)v}\), use
\(r_{\rm TE}=(1-p_X)/(1+p_X)\), \(r_{\rm TM}=(X-p_X)/(X+p_X)\), and
\(U_{jp}=r_p(F_j,v)r_p(X_j,v)\). The full pressure is

\[
A_\mu(z)=B_\mu z^{-3}+\sum_{j\ge1}\int_j^\infty u^2
       \sum_{p={\rm TE,TM}}\sum_{k\ge1}U_{jp}^k e^{-kuz}\,du ,
 \quad B_\mu=\operatorname{Li}_3(J(F_0)J(X_0)),\quad J(X)=\frac{X-1}{X+1}. \tag{D.2}
\]

The transverse Jacobian is \(k_\perp q\,dk_\perp=\gamma^3u^2du\). Static
TE vanishes, and the Matsubara half-weight cancels the factor two from
the integral. Uniformly \(0<B_-\le B_\mu\le B_+\) since \(X_0\ge1+M/b\).
On the real enlarged window, \(-A_\mu'\) has a positive uniform lower
bound from \(3B_\mu/z^4\) because both products are nonnegative. Its
upper bound follows by absolute convergence there. Thus a known spectrum
gives a uniform scalar inverse at one distance, and offsets separated by
a sufficiently small constant times \(\delta\) admit common midpoint
data on the entire window.

For an integer \(n\) tending to infinity we will construct an admissible
baseline \(\mu\) and a real signed direction \(\sigma\) satisfying

\[
\int d\sigma=\int x^{-1}d\sigma=0,\quad
 \|\sigma\|_{\rm TV}\le e^{C n\log n},\quad
 \|A_\mu'+D_\mu A_\mu[\sigma]\|_{[l,r]}\le C e^{-n}. \tag{D.3}
\]

Here the derivative in the measure variable acts on (D.2) through every
dielectric value. The static dielectric perturbation is exactly zero.
The target \(A_\mu'\) includes the full static translation derivative.
The baseline may depend on \(n\), always inside the same fixed class.

The key is an approximation in the separation variable. A dual test that
nearly annihilates sufficiently many high-index physical columns must
have exponentially small Laplace moments on an earlier band. We prove
this by analytic continuation in the column index and a triangular
integral estimate. We then realize the coefficients by a rational Cauchy
transform with extra prescribed zeros.

\subsection{Exact pressure derivatives and analytic continuation in the
index}\label{exact-pressure-derivatives-and-analytic-continuation-in-the-index}

For \(j\ge1\) denote the derivative of the \(j\)th summand of (D.2) with
respect to \(X_j\) by \(C_j(z)\). Use the columns \(B_j^c(z)=zC_j(z)\).
The superscript distinguishes these from the static coefficient. All
estimates in §§2--4 are uniform in the admissible baseline, which is
important when its support is chosen later.

For a complex index \(s\) with \(\Re s>S\) (only in §§2--3, \(s\)
denotes an index), define \(X_s,F_s\) by replacing \(t_j\) by
\(\nu^2s^2\). For \(t\ge0\) set \(u=s+t,\ v=s^2/u^2\) and

\[
U_p=r_p(F_s,v)r_p(X_s,v),\qquad
 f_{k,s}(t)=u^2\sum_p U_p^{k-1}r_p(F_s,v)\partial_Xr_p(X_s,v).
\]

Take \(S\) sufficiently large, depending only on the fixed inputs.
Indeed \(|\nu^2s^2+x|\ge\nu^2|s|^2-x\) and \(|s/u|\le1\). Thus both
contrasts are \(O(|s|^{-2})\) uniformly and the square root is the
analytic branch near 1. The Fresnel denominators stay away from zero.
Each amplitude and its \(v\)-derivative are \(O(|s|^{-2})\) by vanishing
at unit permittivity, and the \(X\)-derivatives and their
\(v\)-derivatives are bounded. In particular \(|U_p|\le q_0<1\)
uniformly. The product rule with \(\partial_t v=-2v/u\) gives, for some
\(q_0<q_1<1\),

\[
|f_{k,s}(0)|\le C q_1^{k-1},\qquad
 |\partial_t f_{k,s}(t)|\le C q_1^{k-1}\frac{|s|+t}{|s|^2}. \tag{D.4}
\]

For \(k\ge2\) the factor \((k-1)q_0^{k-2}\) is absorbed into
\(Cq_1^{k-1}\). These are uniform bounds up to the threshold \(t=0\).

For real positive integer \(j>S\), differentiating the powers
contributes \(k\). Integrating \(kz e^{-k(j+t)z}\) by parts cancels that
factor and gives the following analytic extension for real
\(z\in[l,r]\):

\[
B_s^c(z)=\sum_{k\ge1}
 \left[f_{k,s}(0)e^{-ksz}
       +\int_0^\infty \partial_t f_{k,s}(t)e^{-k(s+t)z}\,dt\right]. \tag{D.5}
\]

The endpoint at infinity vanishes. For complex \(s\) the right side
defines the extension directly. No deformation across a threshold is
needed. Equation (D.4) gives local normal convergence and
\(\sup_{z\in[l,r]}|B_s^c(z)|\le C e^{-l\Re s}\) for \(\Re s\ge S\),
taking \(S\) with slack. For real \(s\ge S\),

\[
f_{1,s}(0)=2s^2 H(F_s)H'(X_s)\ge c_0>0,\qquad
 H(X)=\frac{\sqrt X-1}{\sqrt X+1}. \tag{D.6}
\]

Both polarizations add, \(s^2(F_s-1)\) is uniformly bounded below, and
\(H'\) stays positive. The upper bound on \(C_j\) for large integers
follows from (D.5). In particular \(\sum_{j>S}\|C_j\|_{[l,r]}<\infty\).

\subsection{Dual estimate on a band of Laplace
moments}\label{dual-estimate-on-a-band-of-laplace-moments}

Let \(\lambda\) be any real signed measure on \([l,r]\) of total
variation at most one. Define

\[
M_\lambda(s)=\int e^{-sz}d\lambda(z),\quad
 b_\lambda(s)=\int B_s^c(z)d\lambda(z),\quad \beta=l/2 .
\]

For real \(s\ge S\), (D.5) expresses \(b_\lambda(s)\) exactly as the
same sum with exponentials replaced by \(M_\lambda(ks)\) and
\(M_\lambda(k(s+t))\). Exchanges are absolute by (D.4). Write
\(V_n=\sup_{s\ge n} e^{\beta s}|M_\lambda(s)|\). Isolating the \(k=1\)
endpoint by (D.6) gives

\[
c_0 e^{\beta s}|M_\lambda(s)|
 \le e^{\beta s}|b_\lambda(s)|+
 C\big(s^{-1}+e^{-\beta s}\big)V_n,\qquad s\ge n>S. \tag{D.7}
\]

In fact the first integral costs
\(C\int_0^\infty(s+t)s^{-2}e^{-\beta t}dt\le C'/s\). Every higher order
carries \(e^{-\beta(k-1)s}\), for its endpoint and its integral. No
value at a multiple threshold is assigned independently. Taking suprema
absorbs the last term for large \(n\).

We need the following quantitative implication. Given any fixed integer
\(D>1\) and any \(H_*>0\), there exist fixed integers \(U>D,\ V>2U\) and
a constant \(C_V\) such that

\[
\sup_{n\le s\le Dn}|M_\lambda(s)|
 \le C e^{-H_* n}+e^{C_V n}
      \max_{2Un\le j\le Vn,\ j\in\mathbb Z}|b_\lambda(j)| . \tag{D.8}
\]

Choose \(U\) so \((l-\beta)U>H_*+1\). For real \(s\ge Un\),
\(e^{\beta s}|b_\lambda(s)|\le C e^{-(l-\beta)Un}\). To handle
\([n,Un]\) put \(B(s)=e^{\beta s}b_\lambda(s)\), bounded and holomorphic
on the right of \(S\). Use factors \(\phi_j(s)=(s-j)/(s+j-2S)\) at
consecutive integers \(2Un,\ldots,Vn\). For their product \(Q\), on the
earlier real interval

\[
|Q(s)|\le\exp\left[-\sum_{j=2Un}^{Vn}\frac{2(s-S)}{j+s-2S}\right]
 \le\exp\left[-\frac{2n}{3}\log\frac{V}{2U}\right].
\]

Here \(n\ge2S,\ s\le j/2\), and the harmonic sum is bounded below by the
indicated logarithm. Choose \(V\) making the last exponent at most
\(-(H_*+1)n\).

For precision let \(p=(V-2U)n\), \(Q_j=Q/\phi_j\). The interpolant
\(\sum_j B(j)Q_j(s)/Q_j(j)\) has half-plane norm at most

\[
\max_j|B(j)| (2Vn)^p\,2^p/p!\le e^{C_V n}\max_j|b_\lambda(j)| .
\]

This follows by multiplying the integer distances on either side of each
node. Subtract the interpolant and divide by \(Q\). All singularities
are removable, the boundary modulus of \(Q\) is one, and \(Q\to1\)
uniformly on expanding half-circles for each fixed \(n\). Maximum
modulus bounds the quotient by the sum of the two original norms. This
proves the required estimate for \(B\) on \([n,Un]\). Together with the
tail and (D.7) it proves (D.8). These integers index physical
derivatives, not measurement locations.

\subsection{Approximating the full translation
derivative}\label{approximating-the-full-translation-derivative}

Set \(f(z)=-z A_\mu'(z)\). Under \(t=e^{-z}\), the real interval becomes
\([a_0,b_0]=[e^{-r},e^{-l}]\subset(0,1)\). With midpoint \(t_0\) and
half-length \(d_*\), choose \(d_*<R_*<\min(t_0,1-t_0)\). The function
\(f(-\log t)\) is analytic and uniformly bounded on this closed disk
centered at \(t_0\). Indeed \(\Re(-\log t)>0\) there and (D.2) and its
derivative converge uniformly on compact subsets. This includes the
static term.

Approximate \(t^{-n}f(-\log t)\) by its Taylor polynomial of degree
\((D-1)n\) at \(t_0\). The boundary norm is at most \(C(t_0-R_*)^{-n}\),
so after multiplication by \(t^n\) the uniform error is at most

\[
C\left(\frac{b_0}{t_0-R_*}\right)^n
    (d_*/R_*)^{(D-1)n}.
\]

Choose the fixed integer \(D\) large enough to make this at most
\(Ce^{-3n}\). Expanding the centered powers gives coefficients \(p_j\)
with

\[
\left\|f-\sum_{j=n}^{Dn}p_j e^{-jz}\right\|_\infty\le Ce^{-3n},
 \qquad\sum |p_j|\le e^{C_D n}.
\]

For the second bound use the Cauchy coefficient estimate and the
coefficient sum \((1+t_0)^i\) for \((t-t_0)^i\). Now use (D.8) with
\(H_*>C_D+4\). For all unit-ball dual measures,

\[
\left|\int f\,d\lambda\right|\le Ce^{-3n}+
 e^{C_3n}\max_{j\in\mathcal J_n}\left|\int B_j^c\,d\lambda\right|,
 \qquad \mathcal J_n=\{2Un,\ldots,Vn\}. \tag{D.9}
\]

By real convex separation in \(C([l,r])\) this implies existence of real
\(c_j\) with

\[
\sum_{j\in\mathcal J_n}|c_j|\le e^{C_3n},\qquad
 \left\|A_\mu'+\sum_{j\in\mathcal J_n}c_j C_j\right\|_\infty\le Ce^{-3n}. \tag{D.10}
\]

Indeed the image of the indicated finite-dimensional coefficient ball
under the column map for \(B_j^c\) is compact and convex. Adding the
closed sup-norm ball of radius \(Ce^{-3n}\) gives a closed convex set
with precisely the support bound in (D.9). Riesz representation covers
all real dual functionals. Then divide by \(z\ge l\). The coefficient
choice can equivalently minimize the uniform error on that compact ball.
The constants precede the baseline choice.

\subsection{Realizing the columns by a physical signed
direction}\label{realizing-the-columns-by-a-physical-signed-direction}

The extrapolation here must be small relative to the chosen
coefficients. A bare bound \(e^{O(n)}\) on leakage would not suffice.
Use a longer interpolation block with zeros beyond the active indices.

Choose a fixed integer \(W>V\) sufficiently large as quantified below,
put \(P=Wn\), and use \(P+2\) equally spaced squared nodes
\(x_i=a+i(b-a)/(P+1)\), \(0\le i\le P+1\). Take the baseline

\[
\mu=\frac{M}{P+2}\sum_i\delta_{x_i}.
\]

Obtain (D.10) for this very baseline and extend \(c_j=0\) on the rest of
\(1\le j\le P\). Put \(y_j=(\nu j)^{-2}\), \(Q_x(y)=\prod_i(1+x_i y)\).
Let \(p\) be the degree at most \(P-1\) interpolation polynomial with

\[
p(y_j)=c_j Q_x(y_j)/y_j^2,\qquad 1\le j\le P.
\]

Define the rational function

\[
D(t)=t^{-2}p(1/t)/Q_x(1/t)
     =\frac{t^P p(1/t)}{\prod_i(t+x_i)}=\sum_i\frac{w_i}{t+x_i},
 \qquad \sigma=\sum_i w_i\delta_{x_i}. \tag{D.11}
\]

The middle numerator is a polynomial divisible by \(t\) of degree at
most \(P\). Hence \(D(0)=0\), and \(D(t)=O(t^{-2})\) at infinity
implies \(\sum_i w_i=0\). All residues are real and \(D(t_j)=c_j\)
through \(P\). In particular, both static and mass constraints are
exact.

For \(j\in\mathcal J_n\),
\(Q_x(y_j)\le\exp[b(P+2)/(\nu^2(2Un)^2)]\le 2\) for all sufficiently
large \(n\) after fixing \(W\). For \(m>P\), \(Q_x(y_m)\ge1\). In
evaluating \(D(t_m)\), the ratio \(y_m^2/y_j^2\le1\). Each cardinal
polynomial obeys

\[
|\ell_j(y_m)|\le\prod_{i\ne j,\,1\le i\le P}\frac{j^2}{|i^2-j^2|}
 =\frac{2j^{2P}}{(P-j)!(P+j)!}
 \le 2(eV/W)^{2Wn}.
\]

The product follows by factoring integer differences of squares and the
last inequality uses \((P-j)!(P+j)!\ge(P!)^2\). Therefore

\[
\sup_{m>P}|D(t_m)|\le4 e^{C_3n}(eV/W)^{2Wn}\le Ce^{-3n} \tag{D.12}
\]

on choosing \(2W\log(W/(eV))>C_3+4\). This order of choices is
legitimate because (D.10) is uniform over all baselines. The inactive
part of the block suppresses every later dielectric contribution. By the
summability after (D.6), (D.10)--(D.12) imply (D.3)\textquotesingle s
pressure derivative estimate even with \(Ce^{-3n}\) on the right.

For the size of the direction, the exact residues are

\[
w_i=\frac{(-x_i)^P p(-1/x_i)}{\prod_{k\ne i}(x_k-x_i)} .
\]

The denominator magnitude is
\(((b-a)/(P+1))^{P+1}i!(P+1-i)!\ge ((b-a)/(2e))^{P+1}\). On the
reciprocal interpolation nodes the minimum gap is at least \(cP^{-3}\)
by differentiating \(1/(\nu^2 t^2)\) on \([1,P]\). At \(-1/x_i\) each
numerator factor of a cardinal polynomial has magnitude at most
\(1/a+\nu^{-2}\). The nonzero prescribed values are at most
\(2e^{C_3n}\nu^4 P^4\) in magnitude. Thus the Lagrange formula gives

\[
\|\sigma\|_{\rm TV}\le \exp(C_4 n\log n) \tag{D.13}
\]

for a fixed \(C_4\) and all large \(n\). This bound is deliberately
coarse. The construction has used no freely selectable jumps in the
pressure.

\subsection{Returning to two positive spectra and the nonlinear
translated
curves}\label{returning-to-two-positive-spectra-and-the-nonlinear-translated-curves}

Write \(\varepsilon=\pi\delta/(k_BT\gamma^3)\), so
\(\log(1/\varepsilon)=L+O(1)\). Choose a sufficiently small fixed
\(\xi>0\) with \(2C_4\xi<1/2\), and take

\[
n=\lfloor\xi L/\log L\rfloor,\qquad h=\varepsilon e^n .
\]

Use the two pairs

\[
(\mu_1,s_1)=(\mu,0),\qquad
 (\mu_2,s_2)=(\mu+h\sigma,h/(2\gamma)).
\]

Since \(n\log n=(\xi+o(1))L\), (D.13) gives
\(h\|\sigma\|_{\rm TV}=o(1/(P+2))\). Every final atom has mass at least
\(M/(2(P+2))\) for large \(L\). All intermediate measures
\(\mu+u\sigma,\ 0\le u\le h\), are positive of mass \(M\) on the
prescribed band. Also \(h/(2\gamma)<s_0\) eventually. The unchanged
static dielectric value does not eliminate the static pressure change
under this translation.

To verify the nonlinear error, for each real \(z\in[l,r]\) set
\(g_z(u)=A_{\mu+u\sigma}(z+u)\). Then

\[
g_z'(0)=A_\mu'(z)+D_\mu A_\mu[\sigma](z),\qquad
 \sup_{z,\,0\le u\le h}|g_z''(u)|\le C(1+\|\sigma\|_{\rm TV})^2. \tag{D.14}
\]

For the second bound the static term is exactly \(B_\mu/(z+u)^3\). At
positive indices the dielectric slope is \(D(t_j)\), bounded by
\(\|\sigma\|_{\rm TV}/a\). Fresnel amplitudes have modulus at most one
and uniformly bounded first two permittivity derivatives on the real
compact box. Differentiating a \(k\)th power once and twice costs at
most \(Ck\) and \(Ck^2\) in those derivatives, treating \(k=1\)
separately. A translation derivative on the exponential costs \(ku_r\),
where \(u_r\) denotes the radial variable in \([j,\infty)\). Thus a
majorant after two derivatives, apart from
\(C(1+\|\sigma\|_{\rm TV})^2\), is

\[
\sum_{j\ge1}\int_j^\infty u_r^2(1+u_r)^2
        \sum_{k\ge1} k^2 e^{-k u_r l}\,du_r<\infty .
\]

Counting \(j\le u_r\) proves integrability. This controls also the mixed
derivative and justifies all differentiations. The threshold
representation is in the fixed physical variable, so translating
distance changes the exponential at every threshold and every
reflection.

Taylor\textquotesingle s formula, (D.10)--(D.14) give uniformly

\[
\|A_{\mu+h\sigma}(\cdot+h)-A_\mu\|_{[l,r]}
 \le Ch e^{-3n}+C h^2(1+e^{C_4n\log n})^2=o(\varepsilon).
\]

Indeed division by \(\varepsilon\) gives a first term \(Ce^{-2n}\) and a
second at most \(C\exp[-L+2n+2C_4 n\log n+O(1)]\). In physical
pressure units the discrepancy is \(o(\delta)\), while the actual offset
gap is \(\varepsilon e^n/(2\gamma)\). Thus the midpoint curve is allowed
under both hypotheses. Any decoder incurs at least half their offset
separation on one, proving the lower half of (D.1) for every
sufficiently small noise radius.

\subsection{Conclusion and
limitations}\label{conclusion-and-limitations}

The common unknown offset is quantitatively harder to recover than with
a known spectrum. The two-sided statement is
\(\mathcal R_s(\delta)=(\delta/P_*)\exp[\Theta(L/\log L)]\) in fixed
units. The upper half uses the upper estimate (12.2) in the section on an unknown common distance zero and the lower half
uses the actual continuum discrepancy just proved. No sharp exponential
constant, independent jitter law or new spectral-risk claim is inferred.
The construction is existential through a finite-dimensional uniform
approximation problem. Its constants may be extremely unfavorable for a
given physical window.

\section{Exact ambiguity at arbitrary finite distance designs}
On the same fixed model, every \(m\)-point predetermined design,
including repeated or arbitrarily clustered distances, admits two positive
equal-mass spectra and distinct offsets with identical exact readings and
offset separation at least \(c\exp[-Cm\log(m+1)]\).
The matching upper bound below works on every design, counting only
distinct sites. We give a nonlinear exact matching argument; no finite-noise
stability of interpolation at clustered points is inferred.
\subsection{Setup and the coordinates of the
readings}\label{setup-and-the-coordinates-of-the-readings}

Use the common-offset setting of Section~\ref{an-unknown-common-distance-zero} with
\(T>0,\ \nu=2\pi k_BT/\hbar,\ \gamma=\nu/c,\ t_j=\nu^2j^2\), mass
\(M>0\) on \([a,b]\), \(0<a<b<\infty\), and the fixed known reference
\(\rho\) of mass \(M_f>0\) on a compact positive band \([a_f,b_f]\). The
offset allowance is \(0<s_0<d_0/4\). Set

\[
z=2\gamma d,\quad [l,r]=[2\gamma d_0,2\gamma d_1],\quad 0<l<r,\quad
 \tau=2\gamma s,\qquad A_\mu(z)=-\pi P_\mu(z/(2\gamma))/(k_BT\gamma^3).
\]

We use the closed window for estimates, so inclusion of its endpoints is
optional. Let \(z_i\) be the \(p\) distinct dimensionless nominal
locations, \(1\le p\le m\). Use an integer \(n\ge m\), later
\(n=\max(m,n_0)\) with \(n_0\) fixed.

Write \(x=e^{-z}\), \(x_i'=e^{-z_i}\), \(I_x=[e^{-r},e^{-l}]\). For a
function \(g\) of \(z\), let \(\mathcal T g\in\mathbb R^p\) be the
ascending monomial coefficients of the degree \(<p\) polynomial
interpolating \(x^{-n}g(-\log x)\) at \(x_i'\). Extend complex linearly
when needed. This transformation of exact readings is invertible.
Crucially,

\[
\mathcal T(e^{-(n+j)z})=e_j,\quad 0\le j<p, \tag{S.2}
\]

where \(e_j\) are coordinate vectors. Use the coefficient \(\ell^1\)
norm and its \(\ell^\infty\) dual.

Here is the estimate that avoids a minimum spacing. Fix a small
\(\rho_0>0\) so the closed \(\rho_0\)-neighborhood of \(I_x\) lies in
\(0<\Re x,\ |x|<1\), with \(\Re(-\log x)\ge 3l/4\). For
\(0<d\le\rho_0\), if \(g(-\log x)\) is analytic on a neighborhood of
this smaller closed tube of radius \(d\), then

\[
\|\mathcal T g\|_1\le e^{C n}\max(1,d^{-1})^{p-1}
       \sup_{\operatorname{dist}(x,I_x)\le d}|g(-\log x)|. \tag{S.3}
\]

Indeed \(|x^{-n}|\le e^{Cn}\) there. Each order \(k\) Newton divided
difference is bounded by the supremum of the \(k\)th derivative on the
interval divided by \(k!\), by the simplex integral formula (or repeated
use of the fundamental theorem of calculus). Cauchy\textquotesingle s
estimate gives \(d^{-k}\) times the tube supremum. Each Newton basis
product has coefficient sum at most \(2^k\). Summing for \(k<p\le n\)
proves (S.3). This controls analytic residuals only. It gives no
spacing-independent bound on the amplification of arbitrary measurement
errors.

\subsection{Exact physical columns and their complex-index
growth}\label{exact-physical-columns-and-their-complex-index-growth}

For any admissible baseline put

\[
X_j=1+\int(t_j+x)^{-1}d\mu(x),\qquad F_j=1+\int(t_j+x)^{-1}d\rho(x).
\]

For radial variable \(u\ge j\) put \(v=j^2/u^2,\ w_X=\sqrt{1+(X-1)v}\),
and use

\[
r_{\rm TE}=(1-w_X)/(1+w_X),\qquad
 r_{\rm TM}=(X-w_X)/(X+w_X),\qquad U_{j\alpha}=r_\alpha(F_j,v)r_\alpha(X_j,v).
\]

With \(J(X)=(X-1)/(X+1)\),

\[
A_\mu(z)=\frac{\operatorname{Li}_3(J(F_0)J(X_0))}{z^3}
 +\sum_{j\ge1}\int_j^\infty u^2\sum_{\alpha={\rm TE,TM}}
       \sum_{k\ge1}U_{j\alpha}^k e^{-kuz}\,du . \tag{S.4}
\]

This retains the radial transverse Jacobian, the vanishing static TE
term and the half-weight that cancels the two in the static integral.
Let \(C_j(z)\) be the derivative of the \(j\)th positive summand with
respect to \(X_j\), and \(B_j(z)=zC_j(z)\).

We use the complex-index continuation from the preceding section, with control in the new coordinates as derived below. For
complex index \(\zeta\) with \(\Re\zeta\ge S\) sufficiently large
replace \(t_j\) by \(\nu^2\zeta^2\) in both permittivities. Set
\(u=\zeta+t,\ v=\zeta^2/u^2\) for \(t\ge0\), use the same products
\(U_\alpha\), and define

\[
f_{k,\zeta}(t)=u^2\sum_\alpha U_\alpha^{k-1}
          r_\alpha(F_\zeta,v)\partial_Xr_\alpha(X_\zeta,v).
\]

Both contrasts are \(O(|\zeta|^{-2})\) since
\(|\nu^2\zeta^2+x|\ge\nu^2|\zeta|^2-x\), and \(|v|\le1\). The square
root is the analytic branch near 1. Each amplitude and its
\(v\)-derivative are \(O(|\zeta|^{-2})\), with bounded permittivity and
mixed derivatives. Taking \(S\) with slack and using
\(\partial_t v=-2v/u\) gives some \(q<1\) with

\[
|f_{k,\zeta}(0)|\le C q^{k-1},\qquad
 |f'_{k,\zeta}(t)|\le C q^{k-1}(|\zeta|+t)/|\zeta|^2. \tag{S.5}
\]

Here the prime is a \(t\)-derivative. The factor from differentiating
the power is absorbed by increasing the geometric ratio strictly below
one.

For a real integer index the power derivative supplies \(k\), and
integration by parts with \(kz e^{-kuz}\) gives

\[
B_\zeta(z)=\sum_{k\ge1}\left[
 f_{k,\zeta}(0)e^{-k\zeta z}
 +\int_0^\infty f'_{k,\zeta}(t)e^{-k(\zeta+t)z}\,dt\right]. \tag{S.6}
\]

The upper endpoint vanishes. For real \(z\in[l,r]\) this defines a
holomorphic extension to \(\Re\zeta\ge S\), by (S.5) and normal
convergence. For real \(\zeta=s\ge S\), its first endpoint obeys

\[
f_{1,s}(0)=2s^2 H(F_s)H'(X_s)\ge c_0>0,\qquad
 H(X)=(\sqrt X-1)/(\sqrt X+1).
\]

The TE and TM products add, \(H'\) stays positive, and \(s^2(F_s-1)\) is
bounded below by the specified reference class.

For the coefficient norm the complex-index bound needs care. Use the
moving half-plane \(\Re\zeta\ge n/2>S\), and apply (S.3) with
\(d=d_*/(1+|\zeta|/n)\), for fixed sufficiently small
\(0<d_*\le\rho_0\). On this tube \(z=-\log x\) satisfies
\(|\Im z|\le C d\). Thus

\[
\Re((\zeta+t)z)\ge (3l/4)(\Re\zeta+t)-Cd_* n
                    \ge (l/2)(\Re\zeta+t).
\]

This inequality holds before multiplication by \(k\), so (S.5)--(S.6)
converge on the tube for every reflection order. Equations (S.3) and
(S.6) now imply

\[
\|\mathcal T B_\zeta\|_1\le e^{C n}(1+|\zeta|/n)^n e^{-l\Re\zeta/2},
 \quad
 \|\mathcal T B_s\|_1\le e^{C n}e^{-3ls/4}\quad(s\ge n\text{ real}). \tag{S.7}
\]

The second estimate uses the fixed tube \(\rho_0\). All bounds so far
are uniform in the baseline and the nominal sites.

\subsection{Surjectivity from a band of actual pressure
columns}\label{surjectivity-from-a-band-of-actual-pressure-columns}

Let \(v_*\in\mathbb R^p\) have \(\|v_*\|_\infty=1\). Put

\[
M_*(s)=v_*\cdot\mathcal T(e^{-sz}),\qquad
 b_*(\zeta)=v_*\cdot\mathcal T B_\zeta,\qquad
 \beta=l/4,\qquad V_n=\sup_{s\ge n}e^{\beta s}|M_*(s)|
\]

with real \(s\) in the supremum. This is finite by (S.3) on the fixed
tube. By (S.2) at least one of \(M_*(n),\ldots,M_*(n+p-1)\) has modulus
one, hence \(V_n\ge1\). For real \(s\ge n\), apply the functional to
(S.6). At each fixed design the functional is a finite combination of
evaluations, so the integral identities are exact. All arguments
\(k(s+t)\) are at least \(n\). Isolating the first endpoint gives

\[
c_0 e^{\beta s}|M_*(s)|\le e^{\beta s}|b_*(s)|
                +C(s^{-1}+e^{-\beta s})V_n .
\]

Indeed the first integral costs at most
\(CV_n\int_0^\infty(s+t)s^{-2}e^{-\beta t}dt\). Higher endpoints and
integrals carry \(e^{-\beta(k-1)s}\) and sum by (S.5). Thus for large
\(n\),

\[
\sup_{s\ge n}e^{\beta s}|b_*(s)|\ge c_0/2 . \tag{S.8}
\]

This estimate never assumes that coincident threshold values can be
chosen independently.

Choose a fixed integer \(U>2\) large enough that (S.7) bounds the
portion \(s\ge Un\) by \(c_0/4\) for large \(n\). The remaining real
interval \([n,Un]\) is controlled from high integer indices. Define

\[
B(\zeta)=e^{\beta\zeta} b_*(\zeta)(1+\zeta/n)^{-n}.
\]

By (S.7), \(\sup_{\Re\zeta\ge n/2}|B(\zeta)|\le e^{C_0 n}\), using
\((1+|\zeta|/n)/|1+\zeta/n|\le\sqrt2\). On \([n,Un]\) undoing the
normalization costs at most \((1+U)^n\).

Take integer \(V>2U\) and \(\mathcal J=\{2Un,\ldots,Vn\}\). For the
half-plane with boundary \(n/2\), set

\[
Q(\zeta)=\prod_{j\in\mathcal J}\frac{\zeta-j}{\zeta+j-n}.
\]

At \(n\le s\le Un\), each absolute factor is \(1-(2s-n)/(j+s-n)\), at
most \(\exp[-2n/(3j)]\). Hence

\[
|Q(s)|\le\exp[-(2n/3)\log(V/(2U))].
\]

To account for nonzero values let \(Q_j\) omit factor \(j\), and
interpolate by \(\sum_j B(j)Q_j(\zeta)/Q_j(j)\). Its half-plane norm is
bounded by

\[
(2Vn)^d\,2^d/d!\ \max_{j\in\mathcal J}|B(j)|
 \le e^{C_V n}\max_{j\in\mathcal J}|b_*(j)|,\qquad d=(V-2U)n .
\]

The factorials come from the products of consecutive integer gaps on the
two sides of each node. Subtract the interpolant and divide by \(Q\).
The zeros are removable, the boundary modulus of \(Q\) is one, and \(Q\)
tends uniformly to one on expanding half-circles for each fixed \(n\).
Maximum modulus bounds the quotient by the sum of the two norms.
Consequently on \([n,Un]\)

\[
e^{\beta s}|b_*(s)|\le
 \exp\!\left[n\left(C_0+\log(1+U)-\tfrac23\log(V/(2U))\right)\right]
 +e^{C'_V n}\max_{j\in\mathcal J}|b_*(j)|.
\]

Fix \(V\) so the first exponent is at most \(-n\). By (S.8) this proves

\[
\inf_{\|v_*\|_\infty=1}\max_{j\in\mathcal J}
        |v_*\cdot\mathcal T B_j|\ge e^{-C_1n}. \tag{S.9}
\]

The factors used here are in the derivative index, irrespective of the
spacing of the measurement sites.

Let \(L_0 c=\sum_{j\in\mathcal J}c_j\mathcal T B_j\). By
finite-dimensional separation, (S.9) says the image of the real
\(\ell^1\) unit ball contains the \(\ell^1\) ball of radius
\(e^{-C_1n}\), since the two sides compare their support functions.
Choose preimages for each coordinate vector and extend linearly. This
gives a right inverse \(R_0\) with \(\ell^1\)-operator norm at most
\(e^{C_1n}\).

\subsection{A true oscillator right inverse, including every unsupplied
index}\label{a-true-oscillator-right-inverse-including-every-unsupplied-index}

Fix an integer \(W>V\) large as specified below, set \(P=Wn\), and let
\(x_i=a+i(b-a)/(P+1)\), \(0\le i\le P+1\). Use the baseline
\(\mu=M\sum_i\delta_{x_i}/(P+2)\). The preceding bounds apply to this
very baseline. For \(c\) supported on \(\mathcal J\), set \(c_j=0\)
elsewhere in \(1\le j\le P\). With \(y_j=(\nu j)^{-2}\) and
\(Q_x(y)=\prod_i(1+x_i y)\), interpolate a polynomial \(p_c\) of degree
at most \(P-1\) by

\[
p_c(y_j)=c_jQ_x(y_j)/y_j^2,\quad 1\le j\le P .
\]

Define \(Ec=\sum_i w_i\delta_{x_i}\) by the real partial fractions

\[
D_c(t)=\frac{t^P p_c(1/t)}{\prod_i(t+x_i)}
        =\sum_i\frac{w_i}{t+x_i}.
\]

Its numerator is divisible by \(t\) and its decay at infinity is
\(O(t^{-2})\). Thus \(Ec\) has both mass and static moment
\(\int x^{-1}d(Ec)\) zero, with \(D_c(t_j)=c_j\) on the entire block.

For \(j\in\mathcal J\), \(Q_x(y_j)\le\exp[b(P+2)/(\nu^2(2Un)^2)]\le2\)
for large \(n\) after fixing \(W\). For \(k>P\),
\(Q_x(y_k)\ge1,\ y_k^2/y_j^2\le1\), and the cardinal polynomial
satisfies

\[
|\ell_j(y_k)|\le\prod_{1\le i\le P,\,i\ne j}\frac{j^2}{|i^2-j^2|}
 =\frac{2j^{2P}}{(P-j)!(P+j)!}\le2(eV/W)^{2Wn}.
\]

These use the factored integer differences and
\((P-j)!(P+j)!\ge(P!)^2\). It follows that

\[
\sup_{k>P}|D_c(t_k)|\le4(eV/W)^{2Wn}\|c\|_1,\qquad
 \|Ec\|_{\rm TV}\le e^{C_W n\log n}\|c\|_1 . \tag{S.10}
\]

For the second estimate the residues have numerator
\((-x_i)^P p_c(-1/x_i)\) and denominator of magnitude
\(((b-a)/(P+1))^{P+1}i!(P+1-i)!\ge((b-a)/(2e))^{P+1}\). The reciprocal
nodes have gaps at least \(c'P^{-3}\). Evaluating the Lagrange formula
at \(-1/x_i\) costs at most \((C P^3)^{P-1}\) per cardinal polynomial,
and the nonzero input values are bounded by \(C P^4|c_j|\). This proves
(S.10).

Let \(L\sigma=\mathcal T(zD_\mu A_\mu[\sigma])\) at the chosen baseline.
Because the static moment is zero,

\[
LEc=L_0c+\sum_{k>P}D_c(t_k)\mathcal T B_k.
\]

By (S.7) and (S.10),
\(\|(LE-L_0)R_0\|_{1\to1}\le C e^{(C+C_1)n}(eV/W)^{2Wn}\). Choose \(W\)
so this is at most \(1/2\) for large \(n\). The constants in (S.7),(S.9)
were independent of \(W\). A Neumann inverse now gives

\[
R=ER_0(LER_0)^{-1},\qquad LR=I,\qquad
 \|R\|_{1\to{\rm TV}}\le e^{C_2 n\log n}. \tag{S.11}
\]

Every vector in its range is supported on the fixed nodes and satisfies
both zero constraints. In particular the error from the unsupplied
indices has been removed exactly at the derivative level.

\subsection{Exact nonlinear matching with a positive mass
margin}\label{exact-nonlinear-matching-with-a-positive-mass-margin}

Consider the finite-dimensional map

\[
\mathcal F(y,h)=\mathcal T\!\left(
 z\,[A_{\mu+Ry}(z+h)-A_\mu(z)]\right),\qquad y\in\mathbb R^p .
\]

Here \(h\) is a dimensionless physical translation. The prefactor is the
nominal \(z\) at both readings. We have
\(\mathcal F(0,0)=0,\ D_y\mathcal F(0,0)=I\) by (S.11). Choose
\(B=e^{C_3 n\log n}\) so \(B\ge\|R\|_{1\to{\rm TV}}\) and \(B\ge2\),
increasing \(C_3\) if necessary. On

\[
\|y\|_1\le M/[2(P+2)B],\qquad |h|\le l/4 ,
\]

the measures are positive with each mass at least \(M/[2(P+2)]\). Every
measure has mass \(M\) and exactly the same static dielectric value.

We give quantitative regularity in the coefficient norm. On the fixed
tube of (S.3), \(\Re(z+h)\ge l/2\) and \(z\) is bounded. In the original
measure and translation variables, derivatives through order two of
\(zA_{\mu+\sigma}(z+h)\) have uniformly bounded operator norms for the
total variation and absolute value norms on this positive region. Indeed
each dielectric variation is at most \(\|\Delta\sigma\|_{\rm TV}/a\).
The real Fresnel derivatives through order two are bounded on the
compact permittivity box and \(|U|\le1\). The first two derivatives of
powers cost at most \(Ck^2\), and each translation derivative
contributes \(ku\). For total order at most two the combined majorant
for positive indices is a constant times

\[
\sum_{j\ge1}\int_j^\infty u^2(1+u)^2\sum_{k\ge1} k^2 e^{-ku l/2}\,du<\infty .
\]

This follows by counting \(j\le u\). The static contribution in the
difference is exactly
\(z\operatorname{Li}_3(J(F_0)J(X_0))[(z+h)^{-3}-z^{-3}]\), with bounded
derivatives here. These bounds justify differentiation and analyticity
in \(z\) of the resulting functions. They include mixed derivatives and
all shifted exponentials.

Thus by (S.3) with fixed radius and (S.11), enlarging \(C_3\) so \(B\)
also dominates the fixed-tube coefficient cost times the derivative
constants, we have

\[
\|\mathcal F(0,h)\|_1\le B|h|,\qquad
 \|D_y\mathcal F(y,h)-I\|_{1\to1}
    \le B^3(\|y\|_1+|h|). \tag{S.12}
\]

For example the second derivative in \(y\) costs at most the tube cost
times \(\|R\|^2\), and the mixed derivative costs one power of
\(\|R\|\). All constants were chosen before selecting \(h\).

Set \(h=B^{-6}\) and use the closed \(\ell^1\) ball \(\|y\|_1\le 2Bh\).
For large \(n\), \(2Bh\le M/[2(P+2)B]\) and \(h<\min(l/4,2\gamma s_0)\).
By (S.12) the map \(y\mapsto y-\mathcal F(y,h)\) has Lipschitz constant
at most \(B^3(2Bh+h)<1/2\), and its value at zero has norm at most
\(Bh\). It maps this ball into itself. The contraction theorem gives a
real \(y_h\) with \(\mathcal F(y_h,h)=0\) exactly.

Take

\[
(\mu_1,s_1)=(\mu,0),\qquad
 (\mu_2,s_2)=(\mu+Ry_h,h/(2\gamma)).
\]

Vanishing of all interpolation coefficients is equivalent to vanishing
at every distinct site, since \(z_i>0\) and \((x_i')^{-n}\ne0\). This
also matches any duplicates. The true translated pressure curves agree
at all requested distances, and the offset gap is
\((2\gamma)^{-1}e^{-6C_3 n\log n}\). The positivity margin and mass
constraints continue to hold along the entire segment between the two
spectra.

\subsection{Uniform conclusion and
limits}\label{uniform-conclusion-and-limits}

Fix \(n_0\) above all the preceding thresholds. The order of choices is
the physical interval and tube, the index bounds \(U,V\), the support
multiplier \(W\), the inverse and contraction constants, then
\(n=\max(m,n_0)\). No choice requires a lower bound on nominal spacing.
For \(m<n_0\) the fixed value of \(n\) gives a fixed positive offset
gap. Adjusting the prefactor proves (S.1) for all \(m\ge1\). The common
exact transcript forces one error at least half the gap for any decoder.
The next subsection establishes the opposite exponential order
without a grid-spacing constraint. For zero readings
the full offset interval is indistinguishable.

The conclusion concerns predetermined exact readings only. Poor
conditioning of the coordinate change on unrelated noisy vectors has no
bearing on equality of the analytic curves at the selected sites. No
finite-noise interpolation stability, adaptive lower bound, independent
jitter law or leading exponent constant is asserted.

\subsection{The matching upper bound at arbitrary distinct exact sites}
The uniform-grid qualification is not needed for the upper bound at
zero noise. For a predetermined list \(D\) with \(p\) distinct sites
in the fixed nominal window, let \(r_s(D)\) be the minimax absolute
offset error given its exact readings. Then uniformly in the positions,
\[
 c e^{-C p\log(p+1)}\le r_s(D)\le C'e^{-c' p\log(p+1)}
 \qquad (p\ge1).
\]
For the lower bound apply the exact matching construction to the list
with duplicates removed. For the upper bound take any two compatible
spectral and offset pairs, and let
\(G(z)=A_{\mu_1}(z+\tau_1)-A_{\mu_2}(z+\tau_2)\) be their physical secant.
Use the half-plane \(\Re z\ge h_0\) and the fixed compact comparison
set \(\mathcal K\) of (12.5), strictly inside the half-plane, with
\(h_0<l\). The free parameters of that comparison are fixed before
choosing the design. The relative comparison and tail inequalities
(12.5) and (12.7) read
\[
 X\le C\sup_{\mathcal K}|G|,\qquad
 \mathcal H:=\sup_{\Re z\ge h_0}|G(z)|
 \le C\{e^{(A+3)K}X+E_K\},\qquad
 E_K=(b/\nu^2)^K/(K!)^2,
\]
where \(|\Delta\tau|\le X\). These inequalities keep both the
translated static contribution and the full positive-mode tail.

For distinct dimensionless sites \(z_i\in[l,r]\) let
\[
 Q_D(z)=\prod_{i=1}^p\frac{z-z_i}{z+z_i-2h_0},\qquad
 \rho=\max_{\substack{z\in\mathcal K\\t\in[l,r]}}
       \left|\frac{z-t}{z+t-2h_0}\right|<1.
\]
Indeed the squared modulus of the denominator minus that of the
numerator is \(4(\Re z-h_0)(t-h_0)>0\). Each factor of \(Q_D\) has
unit modulus on the boundary line and approaches one on expanding
half-circles, for each fixed finite design. All its zeros are removable
in \(G/Q_D\) by exact agreement; its poles are strictly outside the
half-plane. The maximum modulus principle on the half-disks, followed
by the radius limit, therefore gives
\(\sup_{\mathcal K}|G|\le\rho^p\mathcal H\). No divided-difference
condition number or inverse site spacing enters this step.

Put \(\lambda=-\log\rho\), choose fixed
\(\kappa>\max\{2,(A+5)/\lambda\}\) and
\(K=\lfloor p/\kappa\rfloor\) for sufficiently large \(p\).
The comparison now gives
\(X\le C e^{-2K}X+C\rho^p E_K\); absorb the first term. Stirling's
estimate gives the claimed upper bound on the diameter of compatible
physical offsets \(\Delta s=\Delta\tau/(2\gamma)\). Taking the midpoint
of the feasible offset range is a decoder. For the remaining finitely
many \(p\), the prescribed offset diameter suffices after enlarging the
constant. Repeats impose no extra zero multiplicity because no
derivatives are observed. This design-independent result is strictly
noiseless: it does not say that an arbitrarily clustered design is well
conditioned at any fixed positive noise level.

\section{A shrinking cluster of noisy pressure
readings}\label{a-shrinking-cluster-of-noisy-pressure-readings}

\subsection{Model, normalization and
result}\label{model-normalization-and-result}

Use \(0<d_0<d_1\), \(0<s_0<d_0/4\), a single \(|s|\le s_0\) per
hypothesis, and \(T>0\). The nominal distances are \(d_*+iw/(m-1)\),
\(0\le i<m\), for \(m\ge2\), with the whole interval inside the nominal
window. For \(m=1\) use \(d_*\). The errors at the sites are bounded
independently in magnitude by \(\delta>0\), with no probabilistic
assumption. Set \[
 \nu=2\pi k_BT/\hbar,\quad \gamma=\nu/c,\quad z=2\gamma d,\quad
 [l,r]=[2\gamma d_0,2\gamma d_1],\quad z_*=2\gamma d_*,
 \quad \tau=2\gamma s,\quad \tau_*=2\gamma s_0 .
\] In fixed units put \[
 \omega=2\gamma w,\quad D=\log(1/\omega),\quad
 L=\log(P_*/\delta),\quad Q=\min\{m,1+L/(D+\log L)\},
 \qquad \mathcal R=2\gamma R_s .
\] Here \(P_*>0\) is fixed and \(R_s\) is the minimax absolute offset
error over the physical class. For all sufficiently large \(D,L\),
independently, and all \(m\ge1\), \[
 c_1e^{-C_1 Q\log(Q+1)}\le\mathcal R\le C_2e^{-c_2 Q\log(Q+1)}. \tag{1}
\] The constants are uniform in allowed cluster locations. For
\(D\to\infty,\ D=o(\log L)\) and \(m\ge C_0 L/\log L\) with sufficiently
large fixed \(C_0\), \[
 \log\frac{\mathcal R}{\delta/P_*}=\Theta(LD/\log L). \tag{2}
\] This is a bound on amplification relative to the dimensionless noise
scale. It would not follow from (1) alone. The fixed-\(k\) assertion is
given below.

The unknown is a positive measure of prescribed mass \(M>0\) on
\([a,b]\subset(0,\infty)\), \(a<b\). The fixed reference is a positive
measure of mass \(M_f>0\) on a compact positive band. For
\(t_j=\nu^2j^2\) let \(X_j=1+\int(t_j+x)^{-1}d\mu(x)\) and define
\(F_j\) similarly for the reference. With
\(u=\sqrt{k_\perp^2+(j\gamma)^2}/\gamma,\ v=j^2/u^2,\ p_X=\sqrt{1+(X-1)v}\),
use \[
 r_{\rm TE}=(1-p_X)/(1+p_X),\qquad r_{\rm TM}=(X-p_X)/(X+p_X),\qquad
 U_\alpha=r_\alpha(F_j,v)r_\alpha(X_j,v).
\] The exact normalized pressure is \[
 A_\mu(z)=-\frac{\pi P_\mu(z/(2\gamma))}{k_BT\gamma^3}
   =B_\mu z^{-3}+T_\mu(z),\qquad
 T_\mu(z)=\sum_{j\ge1}\int_j^\infty u^2\sum_{\alpha={\rm TE,TM}}\sum_{k\ge1}
 U_\alpha^k e^{-kuz}\,du .
\] Indeed \(k_\perp q_{\rm rad}\,dk_\perp=\gamma^3u^2du\),
\(q_{\rm rad}=\gamma u\). With \(J(X)=(X-1)/(X+1)\),
\(B_\mu=\operatorname{Li}_3(J(F_0)J(X_0))\). Static TE is zero and the
prime cancels the two in \(2/(kz)^3\). Thus \(B_\mu\) is bounded above
and away from zero, and \(|\Delta B|\asymp|\Delta X_0|\), by the compact
permittivity ranges and strictly positive derivatives.

For a secant \(G(z)=A_1(z+\tau_1)-A_2(z+\tau_2)\), common data exist if
and only if \[
 \max_i|G(z_i)|\le\epsilon,\qquad
 \epsilon=\frac{2\pi\delta}{k_BT\gamma^3}=C_*e^{-L},\quad
 C_*=\frac{2\pi P_*}{k_BT\gamma^3}.
\] Two error intervals overlap exactly at this threshold. Sitewise
midpoint data prove sufficiency. The radius \(\mathcal R\) is exactly
half the supremal compatible \(|\Delta\tau|\). For the upper direction
take the midpoint of the extreme feasible shifts for each transcript,
regardless of connectedness. This accounts separately for the pressure
factor 2, the half-diameter in loss and the shift conversion
\(2\gamma\).

\subsection{Physical secants and factorial
tails}\label{physical-secants-and-factorial-tails}

Fix \(\tau_*<h_0<l\), \(h'=h_0-\tau_*>0\), let \(D_j=\Delta X_j\) and
\(\mathcal H=\sup_{\Re z\ge h_0}|G(z)|\). Uniform bounds follow by
summing the majorant \(2u^2(1+u)/(e^{h'u}-1)\). For \(j\ge1\), let
\(f_j(u)=u^2\sum_\alpha\Delta U_\alpha\), \(b_j=f_j(j)\). With
\(H(X)=(\sqrt X-1)/(\sqrt X+1)\), \[
 b_j=2j^2H(F_j)\Delta H(X_j),\qquad |b_j|\asymp|D_j|.
\] At normal incidence the signs are opposite for TE and TM but both
products add. The factor \(j^2(F_j-1)\) has fixed positive upper and
lower bounds. Smoothness of \(r_\alpha(F,v)/(F-1)\) through \(F=1\),
permittivity integration along the full unknown segment and
\(u\partial_uv=-2v\) give \[
 \sum_\alpha|\Delta U_\alpha|\le C_f|b_j|/j^2,\quad
 |f_j'|\le 2C_fu|b_j|/j^2 .
\] For \(\Re z=x\ge h'\) the power secant multiplier is at most \(k\).
Integrating \(ku^2e^{-kxu}/j^2\) from \(j\) gives
\(e^{-kjx}(1/x+2/(kjx^2)+2/(k^2j^2x^3))\). Summing all orders and
translating one full curve by the derivative bound yields \[
 |T_1(z)-T_2(z)|\le C\sum_{j\ge1}e^{-jx}|D_j|,\qquad
 \mathcal H\le C\left(|\Delta\tau|+|\Delta B|+\sum_{j\ge1}e^{-h'j}|D_j|\right). \tag{3}
\] The full derivative bound follows by Cauchy on a half-plane with half
the margin. Separately \(|T_i'(z)|\le Ce^{-x}\) for \(x\ge2\) by
\(ku\ge1\) and summability after extracting \(e^{-(x-1)}\).

For the reverse estimate choose \(A>\max(\pi,r+\tau_*+1,2\tau_*+2)\). On
\(z=A+iy,\ |y|\le\pi\), compare \(z(A_1-A_2)\) to the Fourier series
with coefficients \(a_0=\Delta B/A^2,\ a_j=e^{-Aj}b_j\) multiplying
\(e^{-ijy}\). The static change is bounded by \(2\pi|a_0|/A\).
Integration by parts in the first reflection gives the stated endpoint
and error at most \(4C_f|a_j|/(jA)\). The preceding integral with
\(|z|\le2A\) bounds each higher order by \(10C_f|a_j|e^{-(k-1)jA}\).
Thus the normalized \(L^2\) error is at most \[
 \left(2\pi/A+4C_f\pi/(\sqrt6 A)+10C_fe^{-A}/(1-e^{-A})^2\right)\|a\|_2 .
\] This counts coincident thresholds too. Fix \(A\) making this below
\(1/2\). By Parseval, then translating the second curve, \[
 Y=|\Delta B|+\left(\sum_{j\ge1}e^{-2Aj}|D_j|^2\right)^{1/2}
 \le C_A(\sup_{\mathcal S}|G|+|\Delta\tau|),\qquad
 \mathcal S=[A-\tau_*,A+\tau_*]+i[-\pi,\pi].
\] For \(X=Y+|\Delta\tau|\) and \(x\ge A+\tau_*+2\), (3) and
Cauchy--Schwarz bound the equal-argument tail difference by
\(CY(\sum_{j\ge1}e^{-2(x-\tau_*-A)j})^{1/2}\). Translating the second
tail adds at most \(Ce^{-x+\tau_*}|\Delta\tau|\). Together these cost
\(C_A e^{-x}X\).

At \(R,2R\) the inverse cube roots of the static values are
\(B_i^{-1/3}(x+\tau_i)\). Taking inverse cube roots costs \(CR^4\),
since the positive static values are comparable to \(R^{-3}\). Slope and
intercept recover the two parameters with no further growing cost.
Consequently the inequality for \(X\) has error \(C_A R^4e^{-R}X\),
which absorbs for a fixed sufficiently large \(R\) after fixing \(A\).
Hence \[
 X\le C\sup_{\mathcal K}|G|,\qquad \mathcal K=\mathcal S\cup\{R,2R\}.
\] Both unknown static coefficients were retained.

Finally \(D_j=y_j^2g(y_j)\) for \(j\ge1,\ y_j=(\nu j)^{-2}\),
\(g(y)=-\int x(1+xy)^{-1}d(\mu_1-\mu_2)\), by mass cancellation.
Interpolate \(g\) at \(y_1,\ldots,y_K\). At later nodes the cardinal
magnitudes are at most \(2i^{2K}/((K-i)!(K+i)!)\le2e^{2K}\) by factoring
differences of squares. The kernel error is
\((-x)^K\prod_i(y-y_i)/[(1+xy)\prod_i(1+xy_i)]\), verified by clearing
the linear denominator. Since \(y_j^2/y_i^2\le1\) for \(j>K\ge i\), the
absolute discrepancy at \(j>K\) is at most
\(2Ke^{2K}\max_{1\le i\le K}|D_i|+2Mb\,y_j^2 E_K\), with
\(E_K=(b/\nu^2)^K/(K!)^2\). The block maximum is at most \(e^{AK}X\).
Thus (3) gives \[
 \mathcal H\le C(e^{(A+3)K}X+E_K). \tag{4}
\] All margins and comparison points were fixed independently of the
shrinking cluster.

\subsection{Noisy upper estimate from the actual
sites}\label{noisy-upper-estimate-from-the-actual-sites}

Retain \(q\) sites, \(2\le q\le m\), with index stride
\(\lfloor(m-1)/(q-1)\rfloor\). Write \(p=q-1\). The spacing is at least
\(\omega/(2p)\) since \(\lfloor t\rfloor\ge t/2\) for \(t\ge1\). Denote
these sites by \(\zeta_i\), \(0\le i\le p\), and set \[
 Q_b(z)=\prod_i\frac{z-\zeta_i}{z+\zeta_i-2h_0},\quad Q_i=\text{product omitting }i,\quad
 \lambda=-\log\max_{z\in\mathcal K,\,t\in[l,r]}
   \left|\frac{z-t}{z+t-2h_0}\right|>0.
\] Strict contraction follows from the squared modulus difference
\(4(\Re z-h_0)(t-h_0)\). For the interpolant
\(U=\sum_i G(\zeta_i)Q_i/Q_i(\zeta_i)\) the actual gap product gives \[
 \sup_{\Re z\ge h_0}|U|\le
 \epsilon\left(\frac{4(r-h_0)p}{\omega}\right)^p
 \frac{2^p}{p!}\le\epsilon\left(\frac{8e(r-h_0)}{\omega}\right)^p .
\] In particular no additional \(q^{q}\) loss remains. The quotient
\((G-U)/Q_b\) extends through all nodes. Its modulus on the boundary
line is bounded by \(\mathcal H+\|U\|_\infty\). For fixed sites
\(Q_b\to1\) uniformly on expanding half-circles. Maximum modulus
followed by the radius limit gives \[
 X\le C\left[e^{-\lambda q}\mathcal H+2\epsilon(8e(r-h_0)/\omega)^{q-1}\right].
\] With \(\kappa>\max(2,(A+5)/\lambda)\) fixed and
\(K=\lfloor q/\kappa\rfloor\), the relative term in (4) has coefficient
at most \(Ce^{-2K}\). Absorbing for \(q\ge q_0\) and using the factorial
bound gives \[
 \mathcal R\le C\left(e^{-(2/\kappa)q\log q+Cq}
             +e^{-L+(q-1)D+Cq}\right). \tag{5}
\] The floor changes the factorial exponent by \(O(q)\). The factor
multiplying \(D\) is exactly \(q-1\) in the interpolation cost. No
sample error was treated as an analytic function or derivative.

\subsection{Physical derivative inverse for the lower
bound}\label{physical-derivative-inverse-for-the-lower-bound}

The critical question is whether a \(q\)-site match can be made for
\textbf{every} sufficiently small translation \(h\), with off-site
analytic norm at most \(e^{Cq}h\). An \(e^{Cq\log q}h\) bound would be
inadequate for (2).

Take any \(q\ge1\) distinct auxiliary sites in the cluster and
\(n=\max(q,n_0)\). Let \(\mathcal T g\) be the vector of monomial
coefficients of the interpolant of \(x^{-n}g(-\log x)\) of degree \(<q\)
at the exponentials of the negative sites. Then
\(\mathcal T(e^{-(n+i)z})=e_i\) for \(0\le i<q\). On a complex tube of
radius \(d\le d_*\) around \([e^{-r},e^{-l}]\), choose \(d_*\) small
enough for \(\Re x>0,\ \Re(-\log x)\ge3l/4\). Newton divided differences
of order \(i\) are bounded by the \(i\)th derivative supremum divided by
\(i!\) by the simplex formula. The Newton products have coefficient sum
at most \(2^i\). Cauchy's bound therefore gives \[
 \|\mathcal T g\|_1\le e^{Cn}\max(1,d^{-1})^{q}
     \sup_{\rm tube}|g(-\log x)|. \tag{6}
\] This is applied to analytic functions generated by the model. It is
separate from the estimate on noisy site values in §3.

\subsubsection{Derivative columns and their
rank}\label{derivative-columns-and-their-rank}

For the \(j\)th positive mode use \(B_j^c(z)=z\partial_{X_j}A_\mu(z)\),
treating \(X_j\) as the argument of that summand. To check the inherited
rank bound, extend the index to \(\Re\zeta\ge n/2\) by replacing \(t_j\)
with \(\nu^2\zeta^2\) in both permittivities. Put
\(u=\zeta+t,\ t\ge0,\ v=\zeta^2/u^2\), and \[
 f_{k,\zeta}(t)=u^2\sum_\alpha U_\alpha^{k-1}r_\alpha(F_\zeta,v)\partial_X r_\alpha(X_\zeta,v).
\] For \(n_0\) large, both contrasts are \(O(|\zeta|^{-2})\),
\(|v|\le1\), and the square root is analytic close to 1. The amplitudes
and their \(v\)-derivatives are \(O(|\zeta|^{-2})\). Bounded mixed
derivatives and \(u\partial_t v=-2v\) yield, for a fixed \(b_1<1\), \[
 |f_{k,\zeta}(0)|\le C b_1^{k-1},\qquad
 |\partial_t f_{k,\zeta}(t)|\le C b_1^{k-1}(|\zeta|+t)/|\zeta|^2 .
\] The geometric factor absorbs the differentiated power. At integer
indices the factor \(kz\) from the derivative and the nominal multiplier
gives, by integration by parts, \[
 B_\zeta^c(z)=\sum_{k\ge1}\left[f_{k,\zeta}(0)e^{-k\zeta z}
        +\int_0^\infty \partial_t f_{k,\zeta}(t)e^{-k(\zeta+t)z}\,dt\right]. \tag{7}
\] The right side supplies the analytic continuation. For a real index
\(s\ge n\) the first endpoint is \(2s^2H(F_s)H'(X_s)\ge c>0\). For
complex \(\zeta\), use \(d=d_*'/(1+|\zeta|/n)\) with small fixed
\(d_*'\). Then
\(\Re((\zeta+t)z)\ge3l(\Re\zeta+t)/4-Cd_*'n\ge l(\Re\zeta+t)/2\). This
controls the exponential before raising its decay factor to order \(k\).
Normal convergence and (6) imply \[
 \|\mathcal T B_\zeta^c\|_1\le e^{Cn}(1+|\zeta|/n)^n e^{-l\Re\zeta/2},
 \qquad
 \|\mathcal T B_s^c\|_1\le e^{Cn}e^{-3ls/4}\quad(s\ge n\text{ real}).
\] The second uses the fixed tube.

For a real dual vector \(v_*\) of \(\ell^\infty\) norm one, write
\(m_*(s)=v_*\cdot\mathcal T(e^{-sz})\),
\(b_*(s)=v_*\cdot\mathcal T B_s^c\), \(\beta=l/4\) and
\(V_n=\sup_{s\ge n}e^{\beta s}|m_*(s)|\). The coordinate identity and
(6) give \(1\le V_n<\infty\). In (7) all arguments \(k(s+t)\) are at
least \(n\). The first integral costs
\(CV_n\int_0^\infty(s+t)s^{-2}e^{-\beta t}dt\le CV_n/s\) after
weighting. Higher orders together cost \(Ce^{-\beta s}V_n\), including
their endpoints. Thus \[
 c e^{\beta s}|m_*(s)|\le e^{\beta s}|b_*(s)|+C(s^{-1}+e^{-\beta s})V_n.
\] Taking the supremum absorbs the last term. The real-index bound then
localizes a fixed positive lower bound on \(\sup e^{\beta s}|b_*(s)|\)
to \([n,Un]\) for a fixed integer \(U>2\).

For completeness normalize by
\(F(\zeta)=e^{\beta\zeta}b_*(\zeta)(1+\zeta/n)^{-n}\). Its half-plane
norm is at most \(e^{C'n}\), since
\((1+|\zeta|/n)/|1+\zeta/n|\le\sqrt2\). For integers
\(j\in\mathcal J=[2Un,Vn]\cap\mathbb Z\), the product of
\((\zeta-j)/(\zeta+j-n)\) on \([n,Un]\) has modulus at most
\(\exp[-(2n/3)\log(V/(2U))]\) by summing \((2s-n)/(j+s-n)\ge2n/(3j)\).
Interpolating as in §3 on the index half-plane costs at most
\((2Vn)^d2^d/d!\max_j|F(j)|\), \(d=(V-2U)n\), by the unit integer
spacing. The same removable quotient argument applies. Undoing the
normalization on \([n,Un]\) costs at most \((1+U)^n\). Fix \(V\) with
\((2/3)\log(V/(2U))>C'+\log(1+U)+1\). The global-norm contribution is
then at most \(e^{-n}\), forcing
\(\max_{j\in\mathcal J}|b_*(j)|\ge e^{-C_V n}\). By real convex
separation the image of the unit \(\ell^1\) ball under
\(L_0c=\sum_{j\in\mathcal J} c_j\mathcal T B_j^c\) contains the
\(\ell^1\) ball of that radius. Taking preimages of coordinate vectors
gives a real linear right inverse \(R_0\) of norm at most \(e^{C_V n}\).
All constants up to this point are uniform in the baseline and the site
spacings.

\subsubsection{Realization and the two inverse
costs}\label{realization-and-the-two-inverse-costs}

Fix \(P=Wn\) with a sufficiently large integer \(W>V\). Use baseline
mass \(M/(P+2)\) at each of \(P+2\) equally spaced squared frequencies
\(x_i\) on \([a,b]\), and take the preceding inverse at this baseline.
Extend \(c\) by zeros to \(1,\ldots,P\). Put
\(Q_x(y)=\prod_i(1+x_i y)\), and interpolate
\(p_c(y_j)=c_j Q_x(y_j)/y_j^2\) in degree at most \(P-1\). Define \(Ec\)
by the residues at \(-x_i\) of \[
 \int\frac{d(Ec)(x)}{t+x}=\frac{t^P p_c(1/t)}{\prod_i(t+x_i)} .
\] The numerator is divisible by \(t\), and decay is \(O(t^{-2})\). Thus
the static moment and total mass are exactly zero. Writing
\(d_j(\sigma)=\int(t_j+x)^{-1}d\sigma(x)\), we have \(d_j(Ec)=c_j\) on
\(1,\ldots,P\). For active \(i\),
\(Q_x(y_i)\le\exp[b(P+2)/(\nu^2(2Un)^2)]\le2\) eventually. For \(j>P\),
\(Q_x(y_j)\ge1,\ y_j^2/y_i^2\le1\), and the cardinal bound in §2 is at
most \(2(eV/W)^{2Wn}\). Hence \[
 \sup_{j>P}|d_j(Ec)|\le4(eV/W)^{2Wn}\|c\|_1 .
\] For the total variation estimate the residue denominators are at
least \(((b-a)/(2e))^{P+1}\) by the factorial product on the equally
spaced nodes. The numerator is \((-x_i)^P p_c(-1/x_i)\). Reciprocal
interpolation gaps are at least \(c'P^{-3}\), so each cardinal magnitude
here is at most \((CP^3)^{P-1}\), and nonzero input magnitudes cost at
most \(CP^4|c_j|\). This gives
\(\|E\|_{1\to{\rm TV}}\le e^{C_W n\log n}\).

Set \(\mathcal L\sigma=\mathcal T(zD_\mu A_\mu[\sigma])\). The
difference \(\mathcal LE-L_0\) is precisely the sum over \(j>P\) of
\(d_j(Ec)\mathcal T B_j^c\). The real-column bound yields
\(\|(\mathcal LE-L_0)R_0\|\le Ce^{(C+C_V)n}(eV/W)^{2Wn}\). Choose \(W\)
before \(n_0\) so the bound is eventually below \(1/2\). For
\(R_b=ER_0(\mathcal LER_0)^{-1}\) the last inverse has norm at most two.
We obtain \[
 \mathcal LR_b=I,\qquad
 \|R_by\|_{\rm TV}\le e^{C n\log n}\|y\|_1,\qquad
 \sup_{j\ge0}|d_j(R_by)|\le e^{Cn}\|y\|_1 . \tag{8}
\] The last bound follows by applying the block and tail estimates
directly before any total variation bound. This distinction retains the
factorial gain in the physical tail.

\subsection{Exact nonlinear match and its off-site
pressure}\label{exact-nonlinear-match-and-its-off-site-pressure}

Put \[
 \mathcal F(y,h)=\mathcal T\{z[A_{\mu+R_by}(z+h)-A_\mu(z)]\},\qquad
 B=e^{C_B n\log n}.
\] Here \(h\) is a dimensionless shift. Choose \(C_B\) so \(B\)
dominates the inverse cost and the fixed-tube coefficient and derivative
constants. On \(\|y\|_1\le M/[2(P+2)B]\) each atom retains at least half
the equal share, the total mass is \(M\), and the static permittivity is
unchanged. For \(|h|\le l/4\) the fixed tube gives \(\Re(z+h)\ge l/2\).
The static difference after multiplying by \(z\) is exactly
\(z B_\mu[(z+h)^{-3}-z^{-3}]\). It must be cancelled in the match.

For the positive part the dielectric slope of a signed direction is
bounded by its total variation divided by \(a\). The compact real
Fresnel box gives bounded first and second permittivity derivatives.
Differentiating a power and the shifted exponential to total order at
most two costs at most \(C k^2(1+u)^2\), including the mixed derivative.
The majorant after stripping direction norms is \[
 C\sum_{j\ge1}\int_j^\infty u^2(1+u)^2\sum_{k\ge1}k^2e^{-kul/2}du<\infty
\] by \(j\le u\). Thus \(D_y\mathcal F(0,0)=I\), and with (6) and up to
two factors of (8), \[
 \|D_y\mathcal F(y,h)-I\|\le B^3(\|y\|_1+|h|),\qquad
 \|\mathcal F(0,h)\|_1\le e^{C n}|h|.
\] The second bound differentiates the unperturbed pressure in
translation alone and incurs no inverse cost.

For every \(0<h\le B^{-6}\), \(y\mapsto y-\mathcal F(y,h)\) maps
\(\|y\|_1\le2Bh\) into itself with Lipschitz constant at most
\(2B^{-2}+B^{-3}<1/2\). Indeed \(2B^2h\le2B^{-4}\le M/[2(P+2)]\)
eventually. Increase \(n_0\) so \(h\le\min(l/4,\tau_*)\) also. The fixed
point obeys \(\|y_h\|_1\le2\|\mathcal F(0,h)\|_1\le2e^{Cn}h\). This
sharper bound follows by comparing the fixed point with zero inside the
contraction ball. Its radius alone would not suffice.

The two physical pairs are \((\mu,0)\) and \((\mu+R_by_h,h/(2\gamma))\)
in physical offset units. They agree exactly at the \(q\) sites since
\(\mathcal T\) is invertible and \(z_i>0\). Equation (8) and the full
secant bound (3) give \(\mathcal H\le e^{C n}h\), including the shift of
the static term. With fixed constants accommodating \(q<n_0\), this
proves the claimed match for every \[
 0<h\le h_q=c_b e^{-C_bq\log(q+1)},\qquad
 \mathcal H\le e^{C'q}h. \tag{9}
\] No linearized equality is substituted for the physical one.

Divide \(G\) by the half-plane product over these \(q\) exact zeros. The
same boundary argument as in §3 gives quotient norm at most
\(\mathcal H\). Throughout the cluster each numerator is at most
\(\omega\) in modulus and each denominator at least \(2(l-h_0)\). Hence
the entire cluster discrepancy is at most \(h e^{-qD+C_4q}\) for fixed
\(C_4>0\). Choosing \(h\) in (9) proves \[
 \mathcal R\ge\tfrac12\min\{h_q,\epsilon e^{q(D-C_4)}\}
       \quad(q\ge1),\qquad \mathcal R\ge h_m/2 . \tag{10}
\] The first inequality uses auxiliary zeros only to construct two
curves with common midpoint readings at all actual sites, even if
\(q>m\). The second matches the actual sites. No extra measurements
enter either inequality.

\subsection{Width-dependent threshold}\label{width-dependent-threshold}

\textbf{Count scale.} Set \(T_L=L/(D+\log L)\). In (5) choose
\(q=\lfloor\min(m,T_L/4)\rfloor\) when at least \(q_0\). Then
\(q\asymp Q\), \(qD\le L/4\), \(Cq=o(L)\) uniformly and
\(q\log q\le L\). The noise term is at most \(Ce^{-L/2}\) and the
factorial term is at most \(Ce^{-cQ\log(Q+1)}\) after adjusting
constants. When this \(q\) is smaller than \(q_0\), \(Q\) is bounded and
the fixed shift diameter suffices.

If \(m\le1+T_L\), the second bound of (10) proves the lower side.
Otherwise choose \(q=\lceil A_0T_L\rceil\) for sufficiently large fixed
\(A_0\). The exact condition for the smaller entry in (10) to be \(h_q\)
is \[
 q[D-C_4+C_b\log(q+1)]\ge L+\log(c_b/C_*).
\] For \(D\ge\log L\), the left side is at least \(A_0 L/4\) eventually
using \(D-C_4\ge D/2\). For \(D<\log L\), use \(q\ge A_0L/(2\log L)\),
\(\log(q+1)\ge(\log L)/2\), and \(D\ge C_4\), obtaining at least
\(A_0 C_b L/4\). Choose \(A_0\) with strict slack in both cases. Since
\(q\le(A_0+1)Q\), this proves (1), including the case \(D\gg L\). In
particular \(D\gtrsim L\) leaves a positive floor, and when
\(\log L\ll D\ll L\) the saturation count is of order \(L/D\).

\textbf{Amplification.} For \(C_0>2\kappa\) and the hypotheses of (2),
\(q=\lceil2\kappa L/\log L\rceil\le m\) eventually. In (5) the first
exponent is \(-(4+o(1))L\) and the second is \(-L+O(LD/\log L)\). For
the lower bound choose \(q=\lfloor a_0 L/\log L\rfloor\) with
\(C_ba_0<1/3\). Then \(\log h_q\ge-L/2\) eventually, while
\(\log(\epsilon e^{q(D-C_4)})=-L+o(L)\). Thus the noise entry is the
smaller one. Because \(D\to\infty\), the gain \(q(D-C_4)\) absorbs the
fixed normalization constants and dominates \(cLD/\log L\). This proves
(2). The condition \(D=o(\log L)\) is used to select this branch, and
the large fixed sample multiplier is a sufficient condition, with no
optimality claim for its value.

\subsection{Fixed derivative experiment in the strict
limit}\label{fixed-derivative-experiment-in-the-strict-limit}

Fix \(d_*\) and a positive integer \(k\). Assume \(m\ge k\) eventually,
\(\omega^k=o(\epsilon)\) and \(\epsilon=o(\omega^{k-1})\). Equivalently
\(kD-L\to+\infty\) and \(L-(k-1)D\to+\infty\). Write \[
 J_k=\tfrac12\max\{|\Delta\tau|:\ G^{(j)}(z_*)=0,\ 0\le j<k\}
\] over the original physical pairs. Then \(\mathcal R\to J_k>0\).

For \(k\ge2\), the \(k\) equally strided actual sites from §3 have
scaled gaps at least \(1/[2(k-1)]\) in \(t=(z-z_*)/\omega\). For every
compatible pair the Taylor polynomial \[
 \sum_{j=0}^{k-1}\frac{\omega^j G^{(j)}(z_*)}{j!}t^j
\] has values bounded by \(\epsilon+C_k\omega^k\) there. The derivative
bound used for the remainder follows on a fixed positive half-plane by
Cauchy's estimate, uniformly for both translated curves. The Lagrange
numerators have coefficient sums at most \(2^{k-1}\) and denominators at
least \([2(k-1)]^{-(k-1)}\). Thus
\(|G^{(j)}(z_*)|\le C_k(\epsilon+\omega^k)\omega^{-j}\to0\) for every
\(j<k\). At \(k=1\) the left endpoint itself gives
\(|G(z_*)|\le\epsilon\).

The parameter space is compact for weak convergence and the ordinary
shift topology. Derivatives at each fixed order are continuous since
each permittivity is weakly continuous, and the additional factors
\((ku)^j\) in the positive tail are summable under the fixed exponential
margin. The static expression is smooth there. Therefore subsequential
limits of extremizing pairs give \(\limsup\mathcal R\le J_k\).
Conversely a maximizing equal-derivative pair differs by
\(O_k(\omega^k)=o(\epsilon)\) over the whole cluster. It admits midpoint
data, proving \(\liminf\mathcal R\ge J_k\).

For strict positivity take (9) with \(q=k\), fixed \(h=h_k\) and the
\(k\) strided sites coalescing to \(z_*\). Zero discrepancies in the
same polynomial estimate and compactness yield a physical
equal-derivative pair retaining the offset gap. Hence \(J_k\ge h_k/2\).
This argument works also with a single left-endpoint match. For
\(\omega=(\delta/P_*)^\alpha\) with \(1/\alpha\) nonintegral, the stated
choice \(k=\lceil1/\alpha\rceil\) is correct. Equality-scale boundaries
are excluded from this limit.

\textbf{Final scope.} The two-sided order is uniform for sufficiently
large \(L,D\). The count is an offset-accuracy scale. The stronger
logarithmic amplification and the fixed-\(k\) limit each use their own
stricter hypotheses. No exact leading constant or derivative-limit
assertion at comparable powers is certified.

\section{Two separated clusters at the same reading
budget}\label{add0848-two-separated-clusters-at-the-same-reading-budget}

Use
\(T>0,\ \nu=2\pi k_BT/\hbar,\ \gamma=\nu/c,\ z=2\gamma d,\ \tau=2\gamma s\).
The fixed nominal window is bounded by
\(0<l=2\gamma d_0<r=2\gamma d_1\), with \(0<\tau_*=2\gamma s_0<l/4\).
Each hypothesis has one \(|\tau|\le\tau_*\). For \(m\ge2\) the sites are
\[
 z_{a,i}=z_a+\omega(i/(m-1)-1/2),\quad
 a=1,2,\quad 0\le i<m,\qquad \omega=2\gamma w .
\] For \(m=1\) use the centers. The centers are interior with fixed
\(\Delta=z_2-z_1>0\), and both clusters are inside the window with
\(\omega<\Delta/2\) eventually. The comparator is one width-\(\omega\)
arithmetic cluster of \(2m\) sites. Write \(\mathcal R_2,\mathcal R_1\)
for the two absolute offset minimax errors multiplied by \(2\gamma\).
For \(P_*>0\) fixed set \[
 L=\log(P_*/\delta),\quad D=\log(1/\omega),\quad
 Q=\min\{2m,1+L/(D+\log L)\}.
\] The two-window theorem, with fixed constants and \(i=1,2\), are \[
 c e^{-C Q\log(Q+1)}\le\mathcal R_i\le C'e^{-c' Q\log(Q+1)}
 \quad(L,D\text{ sufficiently large},\ m\ge1), \tag{1}
\] and \[
 \log\frac{\mathcal R_i}{\delta/P_*}=\Theta(LD/\log L)
 \quad\text{if }D\to\infty,\ D=o(\log L),\
 2m\ge C_0 L/\log L \tag{2}
\] for sufficiently large fixed \(C_0\). The single-cluster assertions
were proved above at budget \(2m\). The proof below treats the
two-center design, including the smaller amplification scale in (2).

\subsection{Normalization and physical tail
estimates}\label{add0848-normalization-and-physical-tail-estimates}

The unknown \(\mu\) is positive of mass \(M>0\) on
\([a,b]\subset(0,\infty)\), \(a<b\), with a known reference of positive
mass on its fixed compact positive band. Put
\(t_j=\nu^2 j^2,\ X_j=1+\int(t_j+x)^{-1}d\mu(x)\), and define \(F_j\) by
the reference. In the normalized pressure
\(A_\mu(z)=-\pi P_\mu(z/(2\gamma))/(k_BT\gamma^3)\) the exact law is \[
 A_\mu(z)=B_\mu z^{-3}+T_\mu(z),\qquad
 T_\mu(z)=\sum_{j\ge1}\int_j^\infty u^2\sum_{\alpha={\rm TE,TM}}\sum_{k\ge1}
 U_\alpha^k e^{-kuz}\,du ,
\] where \(v=j^2/u^2,\ w_X=\sqrt{1+(X-1)v}\),
\(r_{\rm TE}=(1-w_X)/(1+w_X)\), \(r_{\rm TM}=(X-w_X)/(X+w_X)\),
\(U_\alpha=r_\alpha(F_j,v)r_\alpha(X_j,v)\). The radial change gives
\(k_\perp q_{\rm rad}\,dk_\perp=\gamma^3u^2du\). Static TE vanishes, and
the zero-index half cancels the factor two in \(2/(kz)^3\). Thus
\(B_\mu=\operatorname{Li}_3(J(F_0)J(X_0))\) with \(J(X)=(X-1)/(X+1)\).
This coefficient is positive uniformly and
\(|\Delta B|\asymp|\Delta X_0|\) on the admissible class.

For the difference \(G(z)=A_1(z+\tau_1)-A_2(z+\tau_2)\), compatibility
is equivalent to \(|G|\le\epsilon=2\pi\delta/(k_BT\gamma^3)=C_* e^{-L}\)
at every reading. Intersecting the two error intervals gives precisely
this factor two. Common midpoint data realize the intersection. For
either design the dimensionless risk equals half the supremal compatible
\(|\Delta\tau|\), by taking the midpoint of the feasible scalar range
for each transcript.

Fix \(\tau_*<h_0<l,\ h'=h_0-\tau_*\) and
\(\mathcal H=\sup_{\Re z\ge h_0}|G(z)|\). The majorant
\(2u^2(1+u)/(e^{h'u}-1)\) gives holomorphy and, with a smaller margin,
uniform derivative bounds. At positive index \(j\), compact smoothness
of the Fresnel functions, including \(r_\alpha(F,v)/(F-1)\) at \(F=1\),
gives \(\sum_\alpha|\Delta U_\alpha|\le C|\Delta X_j|/j^2\). The
multiplier in the exact power difference is bounded by \(k\).
Integrating \(ku^2e^{-kxu}/j^2\) from \(j\) at \(x\ge h'\) gives
\(e^{-kjx}(1/x+2/(jkx^2)+2/(j^2k^2x^3))\). After summation and a
horizontal translation of the second curve this proves \[
 \mathcal H\le C\left(|\Delta\tau|+|\Delta B|+
                   \sum_{j\ge1}e^{-h'j}|\Delta X_j|\right). \tag{3}
\] This is a bound on the nonlinear pair. The estimates below never
truncate (3).

\subsection{Joint finite coordinates and
conditioning}\label{add0848-joint-finite-coordinates-and-conditioning}

Construct the simultaneous derivative constraints directly. Put
\(p=2q,\ n=\max(p,n_0),\ x_a=e^{-z_a}\). For an analytic \(g\), let
\(\mathcal T g\) be the monomial coefficient vector of the degree \(<p\)
remainder of \(x^{-n}g(-\log x)\) modulo
\(\Omega(x)=(x-x_1)^q(x-x_2)^q\). This uses the first \(q\) Taylor
coefficients at each node. Vanishing is equivalent to vanishing of \(g\)
through derivative order \(q-1\) at both centers. The change of variable
has nonzero derivative and the multiplier never vanishes.

The determinant of the map from monomial coefficients to the two lists
of Taylor coefficients (derivatives divided by factorials) is, in
absolute value, \(|x_2-x_1|^{q^2}\). Indeed replace the monomials by
\(1,(x-x_1),\ldots,(x-x_1)^{q-1}\) followed by
\((x-x_1)^q(x-x_2)^j,\ 0\le j<q\). The monic basis change has
determinant one, and the second diagonal block has diagonal
\((x_2-x_1)^q\). Ordinary derivatives multiply this determinant by
\(\prod_{j=0}^{q-1}(j!)^2\). No uniform positive determinant lower
constant is asserted.

For the conditioning check put \(\eta=|x_2-x_1|\ge e^{-r}\Delta\). The
forward normalized Taylor matrix has norm at most \(e^{Cp}\) by the
binomial formula. To recover the polynomial from jets \(J_a\), sum over
\(a\) the terms \[
 (x-x_b)^q\left[\frac{J_a(x)}{(x-x_b)^q}\right]_{<q,x_a},
 \qquad b\ne a ,
\] where brackets denote Taylor truncation about \(x_a\). The order
\(j<q\) coefficient of the inverse factor has magnitude
\(\binom{q+j-1}{j}\eta^{-q-j}\). Expanding to monomials costs at most
\(2^{O(p)}\). Thus the log condition number is
\(O(p[1+\log^+(1/\eta)])\) in normalized coordinates. For raw
derivatives one allows \(O(p\log(p+1))\) extra. Multiplication by
\(x^{\pm n}\) and composition with the local analytic inverse coordinate
changes cost \(e^{Cn}\) on normalized truncated jets by Cauchy on fixed
small disks around each individual node. The disks need not be disjoint
for this local operation. This explains why using the reciprocal
determinant alone would lose a spurious quadratic exponent.

The bound actually used for analytic inputs is stronger in its
separation dependence. On the boundary \(\Gamma_d\) of a tube of radius
\(d\le d_*\) around \([e^{-r},e^{-l}]\), choose \(d_*\) small so
\(\Re x>0,\ \Re(-\log x)\ge3l/4\). The remainder polynomial equals \[
 \frac{1}{2\pi i}\int_{\Gamma_d}\xi^{-n}g(-\log\xi)
   \frac{\Omega(\xi)-\Omega(x)}{(\xi-x)\Omega(\xi)}\,d\xi .
\] Subtract from Cauchy's formula to see exact divisibility by
\(\Omega(x)\). Telescoping the product difference bounds its divided
polynomial's coefficient sum by \(pC^p\), and \(|\Omega(\xi)|\ge d^p\).
Hence \[
 \|\mathcal T g\|_1\le e^{Cn}\max(1,d^{-1})^p
           \sup_{\rm tube}|g(-\log x)|,\qquad
 \mathcal T e^{-(n+i)z}=e_i\quad(0\le i<p). \tag{4}
\] The constant here uses only the window. The formula also holds for
\(p\) distinct simple nodes by replacing \(\Omega\) with their monic
product. All noisy upper estimates below use actual readings, never (4)
on noise.

\subsection{Rank of the physical columns, including higher
reflections}\label{add0848-rank-of-the-physical-columns-including-higher-reflections}

Let \(B_j^c=z\partial_{X_j} A_\mu(z)\) be the positive-mode derivative
column. For index \(\Re\zeta\ge n/2\) continue the two permittivities by
\(\nu^2\zeta^2\), take \(u=\zeta+t,\ t\ge0,\ v=\zeta^2/u^2\), and let \[
 f_{k,\zeta}(t)=u^2\sum_\alpha U_\alpha^{k-1}
                 r_\alpha(F_\zeta,v)\partial_X r_\alpha(X_\zeta,v).
\] The contrasts are \(O(|\zeta|^{-2})\) by the reverse triangle
inequality. Since \(|v|\le1\), the root is analytic near one for large
\(n_0\). The amplitudes and their first \(v\)-derivatives are
\(O(|\zeta|^{-2})\) with bounded mixed derivatives. Using
\(u\partial_t v=-2v\), for some \(\theta<1\) we have \[
 |f_{k,\zeta}(0)|\le C\theta^{k-1},\qquad
 |f'_{k,\zeta}(t)|\le C\theta^{k-1}(|\zeta|+t)/|\zeta|^2 .
\] A slightly larger geometric ratio absorbs the differentiated power.
Differentiation supplies \(kz\), so integration by parts at real
integers yields the extension \[
 B_\zeta^c(z)=\sum_{k\ge1}\left[f_{k,\zeta}(0)e^{-k\zeta z}
 +\int_0^\infty f'_{k,\zeta}(t)e^{-k(\zeta+t)z}\,dt\right]. \tag{5}
\] The upper endpoint vanishes. For real index \(s\ge n\),
\(f_{1,s}(0)=2s^2H(F_s)H'(X_s)\ge c>0\), where
\(H(X)=(\sqrt X-1)/(\sqrt X+1)\). Both polarizations add and
\(s^2(F_s-1)\) is uniformly positive.

Take \(d=d_*'/(1+|\zeta|/n)\) in (4). Since \(|\Im(-\log x)|\le Cd\),
for small fixed \(d_*'\) we have \(\Re((\zeta+t)z)\ge l(\Re\zeta+t)/2\)
before multiplication by \(k\). Normal convergence on local
neighborhoods justifies the Taylor operations and holomorphy in
\(\zeta\). We obtain \[
 \|\mathcal T B_\zeta^c\|_1\le e^{Cn}(1+|\zeta|/n)^n e^{-l\Re\zeta/2},
 \qquad \|\mathcal T B_s^c\|_1\le e^{Cn}e^{-3ls/4}\quad(s\ge n\text{ real}). \tag{6}
\] The second estimate uses the fixed tube. There is no factor growing
like \(k^p\) outside the sum.

For a real dual vector \(v_*\) with \(\|v_*\|_\infty=1\), put
\(m_*(s)=v_*\cdot\mathcal T(e^{-sz})\),
\(b_*(\zeta)=v_*\cdot\mathcal T B_\zeta^c\), \(\beta=l/4\),
\(V_n=\sup_{s\ge n}e^{\beta s}|m_*(s)|\). Equation (4) gives
\(1\le V_n<\infty\). Apply the functional to (5). For real \(s\ge n\),
the first integral after weighting costs at most
\(CV_n\int_0^\infty(s+t)s^{-2}e^{-\beta t}dt\le CV_n/s\). Each repeated
order carries \(e^{-\beta(k-1)s}\) on both its endpoint and integral.
Thus \[
 c e^{\beta s}|m_*(s)|\le e^{\beta s}|b_*(s)|+
 C(s^{-1}+e^{-\beta s})V_n .
\] The supremum absorbs the error. By (6),
\(\sup_{n\le s\le Un}e^{\beta s}|b_*(s)|\ge c/2\) for a sufficiently
large fixed integer \(U\) and large \(n\).

Normalize \(b_*\) to
\(F(\zeta)=e^{\beta\zeta}b_*(\zeta)(1+\zeta/n)^{-n}\). The half-plane
norm is at most \(e^{C_0'n}\) by (6) and
\((1+|\zeta|/n)/|1+\zeta/n|\le\sqrt2\). Use the integer band
\(\mathcal J=[2Un,Vn]\cap\mathbb Z\), \(V>2U\) a fixed integer. The
product \(Q_b\) of \((\zeta-j)/(\zeta+j-n)\) on \([n,Un]\) has modulus
at most \(\exp[-(2n/3)\log(V/(2U))]\), since
\((2s-n)/(j+s-n)\ge2n/(3j)\). The interpolant
\(\sum_j F(j)Q_j(\zeta)/Q_j(j)\), with \(Q_j\) omitting factor \(j\),
costs at most \((2Vn)^d2^d/d!\max_j|F(j)|\), \(d=(V-2U)n\), from the
consecutive gaps. After subtraction the quotient by \(Q_b\) has
removable singularities. Unit boundary modulus and uniform convergence
of \(Q_b\) to one on expanding half-circles for fixed \(n\) give the
quotient norm bound by maximum modulus. Undoing normalization on the
real interval costs \((1+U)^n\). Choose \(V\) so
\((2/3)\log(V/(2U))>C_0'+\log(1+U)+1\). This leaves a global-norm
contribution at most \(e^{-n}\) and forces \[
 \max_{j\in\mathcal J}|v_*\cdot\mathcal T B_j^c|\ge e^{-C_Vn}. \tag{7}
\]

For the finite matrix \(L_0\) of these columns, (7) proves row rank
\(p\). To check an actual determinant, choose a maximal absolute
\(p\)-column minor \(M_0\). It is nonzero. Every column of
\(M_0^{-1}L_0\) has entries of magnitude at most one by column
replacement. Applying (7) to each row of \(M_0^{-1}\) after
normalization bounds its maximum entry by \(e^{C_Vn}\). Consequently
\(\|M_0^{-1}\|_1\le p e^{C_Vn}\). Equation (6) gives
\(\|M_0\|_1\le e^{Cn}\). The log condition number is \(O(n)\) and
\(|\det M_0|\ge e^{-Cnp}\) by Hadamard on the inverse. This proves the
existence of a well-controlled choice, without assuming arbitrary
prescribed minors work. Let \(R_0\) embed its inverse into the
coefficient band.

\subsection{Positive nonlinear realization with a single
shift}\label{add0848-positive-nonlinear-realization-with-a-single-shift}

As in the one-cluster proof, fix a sufficiently large integer \(W>V\),
\(P=Wn\), and use equal baseline masses \(M/(P+2)\) at the \(P+2\)
equally spaced squared frequencies \(\xi_i\) from \(a\) to \(b\). Take
the inverse of §4 at this same baseline. Its constants were uniform over
baselines.

Write \(d_j(\sigma)=\int(t_j+x)^{-1}d\sigma(x)\). Extend a band vector
\(c\) by zeros through \(1,\ldots,P\). With
\(y_j=(\nu j)^{-2},\ Q_x(y)=\prod_i(1+\xi_i y)\), interpolate
\(p_c(y_j)=c_j Q_x(y_j)/y_j^2\) in degree \(<P\). Define \(Ec\) by the
residues of \[
 \int\frac{d(Ec)(x)}{t+x}=\frac{t^P p_c(1/t)}{\prod_i(t+\xi_i)} .
\] Both the interpolation Vandermonde and all pole denominators are
nonzero by strict distinctness. The numerator vanishes at zero and the
transform is \(O(t^{-2})\) at infinity. Thus the static moment and total
mass are exactly zero. The block gives \(d_j(Ec)=c_j\). For
\(i\in\mathcal J\), \(Q_x(y_i)\le\exp[b(P+2)/(\nu^2(2Un)^2)]\le2\)
eventually. For \(j>P\), \(Q_x(y_j)\ge1\), \(y_j^2/y_i^2\le1\), and the
cardinal magnitude at \(y_j\) is at most
\(2i^{2P}/((P-i)!(P+i)!)\le2(eV/W)^{2Wn}\) by factoring the integer
differences of squares. Therefore \[
 \sup_{j>P}|d_j(Ec)|\le4(eV/W)^{2Wn}\|c\|_1,\qquad
 \|Ec\|_{\rm TV}\le e^{C_W n\log n}\|c\|_1. \tag{8}
\] For the second bound the residue denominators have magnitudes at
least \(((b-a)/(2e))^{P+1}\) by the factorial product of the gaps.
Evaluating \(p_c\) at \(-1/\xi_i\) costs at most \((CP^3)^{P-1}\) per
cardinal polynomial since the reciprocal nodes have minimum gap at least
\(c'P^{-3}\). The input magnitudes cost at most \(CP^4|c_j|\) and the
numerator includes \((-\xi_i)^P\). These losses give (8).

Let \(\mathcal L\sigma=\mathcal T(zD_\mu A_\mu[\sigma])\). The omitted
derivative columns in \(\mathcal LE-L_0\) are exactly the sum of
\(d_j(Ec)\mathcal T B_j^c\) over \(j>P\). The static derivative vanishes
on \(Ec\). By (6) and (8), \[
 \|(\mathcal LE-L_0)R_0\|_{1\to1}\le C e^{C'n}(eV/W)^{2Wn}.
\] Here \(C'\) precedes \(W\). Take \(W\) so this is eventually at most
\(1/2\), then fix \(n_0\). The physical square matrix on the selected
directions equals \((I+E_*)M_0\) with \(\|E_*\|_1\le1/2\). Its
determinant is nonzero with magnitude at least \(2^{-p}|\det M_0|\) by
the eigenvalue bound. Its log condition number in coefficient
coordinates is still \(O(n)\). The conversion to signed oscillator
weights costs up to \(O(n\log n)\) in log norm. Explicitly \[
 R_b=ER_0(\mathcal LER_0)^{-1},\quad
 \mathcal LR_b=I,\quad \|R_by\|_{\rm TV}\le e^{C n\log n}\|y\|_1,\quad
 \sup_{j\ge0}|d_j(R_by)|\le e^{Cn}\|y\|_1. \tag{9}
\] For the last bound use the exact block and the first bound of (8)
before taking total variation. This smaller norm is indispensable for
(2).

For one dimensionless displacement \(h\) define \[
 \mathcal F(y,h)=\mathcal T\{z[A_{\mu+R_by}(z+h)-A_\mu(z)]\}.
\] At zero \(D_y\mathcal F=I\). Set \(B=e^{C_B n\log n}\) large enough
to dominate the inverse and the fixed-tube analytic costs. On
\(\|y\|_1\le M/[2(P+2)B]\) every mass is at least half its equal share.
The total mass and static moment are unchanged. Nevertheless the static
pressure difference in braces includes exactly
\(zB_\mu[(z+h)^{-3}-z^{-3}]\).

For \(|h|\le l/4\) the fixed tube gives \(\Re(z+h)\ge l/2\). Each
measure derivative in permittivity costs at most total variation divided
by \(a\). The first two Fresnel derivatives are uniformly bounded on the
real box. Translation brings a factor \(ku\) and power differentiation
costs at most \(Ck\) per derivative. A common majorant for total
differential order at most two, including mixed derivatives, is a
constant times \[
 \sum_{j\ge1}\int_j^\infty u^2(1+u)^2
                \sum_{k\ge1}k^2e^{-kul/2}\,du<\infty .
\] This follows by counting \(j\le u\). The static difference has
bounded derivatives on this tube. Thus (4) and (9) imply \[
 \|D_y\mathcal F(y,h)-I\|_1\le B^3(\|y\|_1+|h|),
 \qquad \|\mathcal F(0,h)\|_1\le e^{Cn}|h|.
\] Only the translation acts in the second estimate. For every
\(0<h\le B^{-6}\), the map \(y\mapsto y-\mathcal F(y,h)\) contracts the
ball \(\|y\|_1\le2Bh\) into itself with Lipschitz constant at most
\(2B^{-2}+B^{-3}<1/2\). Indeed \(2B^2h\le2B^{-4}\le M/[2(P+2)]\) and
\(h<\min(l/4,\tau_*)\) after increasing \(n_0\). Comparing the fixed
point with zero yields \(\|y_h\|_1\le2e^{Cn}h\).

The hypotheses \((\mu,0)\) and \((\mu+R_by_h,h/(2\gamma))\) now use one
displacement across both centers. Since multiplication by \(z\) does not
change the order of a zero at a positive center,
\(G^{(j)}(z_1)=G^{(j)}(z_2)=0\) for \(0\le j<q\). By (3) and the last
bound in (9), \(\mathcal H\le e^{Cn}h\), including translation of the
static term. Adjusting fixed constants for \(p<n_0\), this works for
every \[
 0<h\le h_p=c_b e^{-C_b p\log(p+1)},\qquad
 \mathcal H\le e^{C'p}h,\qquad p=2q. \tag{10}
\] An equivalent coalescence argument also works: in that argument
\(q,h\) are fixed through coalescence, the atom margin persists on the
same support, and local uniform convergence follows by domination of the
full pressure. No limit of ill-conditioned raw inverse matrices is
required. For the simple-node version at the actual \(2m\) points the
polynomial determinant is the ordinary nonzero Vandermonde, and (4)
holds unchanged. Thus an exact-site gap \(h_{2m}\) also follows.

\subsection{Two independent lower-bound
checks}\label{add0848-two-independent-lower-bound-checks}

Write \(\phi_t(z)=(z-t)/(z+t-2h_0)\). In the right half-plane
\(|\phi_t|\le1\) for \(t\in[l,r]\), with equality on its boundary. By
(10) the quotient \(G/(\phi_{z_1}\phi_{z_2})^q\) has removable
singularities and norm at most \(\mathcal H\), by maximum modulus on
expanding half-disks for each fixed \(q\). At an actual site the local
factor is at most \(\omega/[2(l-h_0)]\) and the other factor is at most
one. Thus compatible midpoint data are possible on both entire clusters
whenever \(h e^{-qD+C_4q}\le\epsilon\) and \(h\le h_{2q}\). In
particular \[
 \mathcal R_2\ge\tfrac12\min\{h_{2q},\epsilon e^{q(D-C_4)}\}
 \quad(q\ge1),\qquad
 \mathcal R_2\ge h_{2m}/2 . \tag{11}
\] The first bound places no restriction \(q\le m\). The \(2q\)
constraints are imposed on a witness and are never supplied as data. The
width exponent here is \(q\), despite the \(2q\) constraints.

\textbf{Log-risk order.} Put \(T_L=L/(D+\log L)\), \(N=1+T_L\). For
\(2m\le N\) the exact-site bound gives (1)'s lower side. Otherwise
choose \(q=\lceil A_0 T_L\rceil\), so \(2q\le2(A_0+1)Q\). The condition
for \(h_{2q}\) to be the smaller entry is \[
 q[D-C_4+2C_b\log(2q+1)]\ge L+\log(c_b/C_*).
\] When \(D\ge\log L\) the left side is at least \(A_0L/4\) eventually.
When \(D<\log L\), take \(D\ge C_4\) and use \(q\ge A_0L/(2\log L)\) and
\(\log(2q+1)\ge(\log L)/2\), giving at least \(C_b A_0 L/2\). Fixed
sufficiently large \(A_0\) handles both cases, including bounded \(Q\).
This proves the lower side of (1).

\textbf{Amplification order.} For (2) set
\(q=\lfloor a_0 L/\log L\rfloor\) with \(2C_b a_0<1/3\). Then
\(\log h_{2q}=-(2C_ba_0+o(1))L\), whereas
\(\log(\epsilon e^{q(D-C_4)})=-L+o(L)\) since \(D=o(\log L)\). The
latter is smaller. After division by \(\delta/P_*\) and taking logs, the
gain \(q(D-C_4)+\log(C_*/2)\) is at least \(c LD/\log L\) eventually
because \(D\to\infty\). The small dielectric norm in (9) prevents a loss
of order \(q\log q\) from overwhelming this gain.

\subsection{Upper comparison using one measured
grid}\label{add0848-upper-comparison-using-one-measured-grid}

The physical secant estimates proved above apply on a fixed compact set
\(\mathcal K\) strictly to the right of \(r\). With \(A\) fixed large
and \(K\ge1\), \[
 X=|\Delta\tau|+|\Delta B|+
       \left(\sum_{j\ge1}e^{-2Aj}|\Delta X_j|^2\right)^{1/2}
 \le C\sup_{\mathcal K}|G|,\qquad
 \mathcal H\le C\left(e^{(A+3)K}X+\frac{(b/\nu^2)^K}{(K!)^2}\right). \tag{12}
\] To check their use here, the positive-mode first endpoint is
\(2j^2H(F_j)\Delta H(X_j)\), comparable in magnitude to
\(|\Delta X_j|\). On \(A+i[-\pi,\pi]\) after multiplying by the
argument, the static coefficient is compared to \(\Delta B/A^2\), and
the endpoints carry weights \(e^{-Aj}\). The static error is
\(O(A^{-1})\) relative to its coefficient. Integration by parts bounds
the first integral error by \(C/(jA)\) times its weighted coefficient,
and (3)'s power integral bounds higher orders by \(Ce^{-(k-1)jA}\) times
that coefficient. Cauchy--Schwarz and summation make the total error
less than half the Fourier coefficient norm. Parseval and translation
give control on the rectangle \([A-\tau_*,A+\tau_*]+i[-\pi,\pi]\) up to
\(C_A|\Delta\tau|\). At fixed \(R,2R\) chosen later, the translated
positive-mode difference is at most \(C_Ae^{-R}X\) by (3)'s unshifted
tail estimate, Cauchy--Schwarz and the exponentially small individual
tail derivative. Taking inverse cube roots of the static parts gives
affine functions \(B_i^{-1/3}(x+\tau_i)\) at cost \(CR^4\), so
\(C_AR^4e^{-R}X\) absorbs. The rectangle and two points form
\(\mathcal K\).

For the other half of (12), the mass cancellation gives
\(\Delta X_j=y_j^2g(y_j)\), \(g(y)=-\int x(1+xy)^{-1}d(\mu_1-\mu_2)\).
Interpolation at the first \(K\) positive reciprocal nodes costs at most
\(2Ke^{2K}\) times the block maximum at later indices by the cardinal
product in §5 and the ratio \(y_j^2/y_i^2\le1\) for \(j>K\ge i\). The
exact kernel remainder is
\((-x)^K\prod_i(y-y_i)/[(1+xy)\prod_i(1+xy_i)]\). The absolute tail term
is therefore at most \(2M b\, y_j^2 (b/\nu^2)^K/(K!)^2\). Inserting the
block maximum bound \(e^{AK}X\) in (3) proves (12). This argument uses
the common nominal window throughout.

Now discard the second grid for the upper bound. Any compatible pair
remains compatible on the first grid. Select \(2\le q\le m\) existing
sites by index stride \(\lfloor(m-1)/(q-1)\rfloor\), giving spacing at
least \(\omega/[2(q-1)]\). For these sites form \(Q_g=\prod_t\phi_t\),
and let \(Q_t\) omit the indicated factor. Put
\(\lambda=-\log\max_{z\in\mathcal K,\,t\in[l,r]}|\phi_t(z)|>0\). For
\(d=q-1\), the interpolant \(\sum_t G(t)Q_t(z)/Q_t(t)\) has half-plane
norm at most \[
 \epsilon\left(\frac{4(r-h_0)d}{\omega}\right)^d
 \sum_{i=0}^d\frac1{i!(d-i)!}
 \le\epsilon\left(\frac{8e(r-h_0)}{\omega}\right)^d .
\] Here the genuine within-grid gaps enter the bound. Dividing the
difference from the interpolant by \(Q_g\) and applying maximum modulus
gives \[
 \sup_{\mathcal K}|G|\le e^{-\lambda q}\mathcal H+
                    2\epsilon(8e(r-h_0)/\omega)^{q-1}.
\] Take \(\kappa>\max(2,(A+5)/\lambda)\) fixed,
\(K=\lfloor q/\kappa\rfloor\). Absorb \(Ce^{-2K}X\) from (12). For \(q\)
above a fixed threshold this gives \[
 \mathcal R_2\le C\left(
 e^{-(2/\kappa)q\log q+Cq}+e^{-L+(q-1)D+Cq}\right). \tag{13}
\] Only the physical secant is continued. Neither derivative information
nor a bound on extrapolating arbitrary noisy data is assumed.

For (1), take \(q=\lfloor\min(m,T_L/4)\rfloor\) when large enough. Then
\(q\asymp Q\), \(qD\le L/4,\ q\log q\le L\), and \(Cq=o(L)\) uniformly.
If this choice is too small, \(Q\) is bounded and the shift diameter
suffices. For (2), already \(q=\lceil\kappa L/\log L\rceil\) works on
the first grid if \(2m\ge C_0 L/\log L\) with \(C_0>2\kappa\). The first
exponent in (13) is \(-(2+o(1))L\), sufficient to be negligible against
\(e^{-L}\). The second is at most \(-L+O(LD/\log L)\). This verifies the
stated sufficient multiplier without needing both grids to attain the
upper order. The \(2m\)-site single-cluster comparator satisfies the
same bounds by the preceding section on a shrinking cluster of noisy pressure readings.

These comparisons concern logarithmic orders, not a constant-factor
ratio of the two risks or the leading exponent constant.

\section{Two temperatures with a shared unknown distance origin}
Take the same unknown positive equal-mass oscillator spectrum at the
two fixed temperatures \(T\) and \(2T\), with one bounded distance
offset \(s\) common to both experiments. Each exact pressure curve
is observed throughout the same fixed nominal window, with independent
adversarial error bounds of size \(\delta\) in absolute pressure
(the errors are not assumed stochastic).
Let \(R_T,R_{T,2T}\) denote the minimax absolute errors in the offset.
Put \(\varepsilon=\delta/P_0\), \(L=\log(1/\varepsilon)\), and
\(\gamma=2\pi k_BT/(\hbar c_{\rm light})\). There exist fixed positive
constants, on the physical class and for sufficiently small noise, such that
\[
 c\varepsilon e^{c' L/\log L}\le 2\gamma R_{T,2T}
 \le 2\gamma R_T\le C\varepsilon e^{C' L/\log L}.
 \tag{DT1}
\]
Thus the two-temperature protocol cannot change the order of the
logarithmic amplification over the noise scale. This is not a
constant-factor comparison of the risks.

\subsection{Exact normalization and the shared even frequencies}

Let \(0<d_0<d_1<\infty\) bound the fixed observation interval, \(0<s_0<d_0/4\), \(|s|\le s_0\). Bounds on the closed interval cover open endpoints by continuity of the physical curves. Put
\[
 \nu=2\pi k_BT/\hbar,\quad t_j=\nu^2 j^2,\quad z=2\gamma d,\quad
 \tau=2\gamma s,\quad \tau_*=2\gamma s_0,\quad [l,r]=[2\gamma d_0,2\gamma d_1].
\]
The shared spectrum is a positive measure \(\mu\) of mass \(M>0\) on \([a,b]\subset(0,\infty)\), \(a<b\). The known fixed reference \(\rho\) has positive mass \(M_f\) on its compact positive band \([a_f,b_f]\). Write
\[
 X_j=1+\int(t_j+x)^{-1}d\mu(x),\qquad
 F_j=1+\int(t_j+x)^{-1}d\rho(x).
\]
Use the same \(\gamma\) and the same radial integration variable \(u=q_{\rm rad}/\gamma\) at both temperatures. For \(j\ge1\), put \(v=j^2/u^2,\ p_X=\sqrt{1+(X-1)v}\),
\[
 r_{\rm TE}=\frac{1-p_X}{1+p_X},\qquad
 r_{\rm TM}=\frac{X-p_X}{X+p_X},\qquad
 U_{j\alpha}=r_\alpha(F_j,v)r_\alpha(X_j,v),
\]
\[
 A_j(z)=\int_j^\infty u^2\sum_{\alpha={\rm TE,TM}}
                   \sum_{k\ge1} U_{j\alpha}^k e^{-kuz}\,du .
\]
The static term is \(A_0(z)=B_\mu/z^3\), \(B_\mu=\operatorname{Li}_3(J(F_0)J(X_0))\), \(J(X)=(X-1)/(X+1)\). Static TE vanishes and the prime halves \(2/(kz)^3\). Define
\[
 E_\mu=A_0+\sum_{j\ge2,\ j\ {\rm even}}A_j,\qquad
 O_\mu=\sum_{j\ge1,\ j\ {\rm odd}}A_j,\qquad
 P_0=k_BT\gamma^3/\pi .
\]
Then the actual observed ideal curves are
\[
 P_{\mu,T}(d+s)=-P_0(E_\mu+O_\mu)(z+\tau),\qquad
 P_{\mu,2T}(d+s)=-2P_0 E_\mu(z+\tau). \tag{DT2}
\]
Indeed the \(2T\) index \(i\) has frequency \(2i\nu\), threshold \(u=2i\) and exactly the \(j=2i\) dielectric values. The Jacobian \(k_\perp q_{\rm rad}\,dk_\perp=\gamma^3u^2du\) is unchanged in these units. Equivalently the factor \(2^4\) in the natural \(2T\) prefactor loses \(2^3\) under the radial change of variables. The physical static contributions are \(-k_BT B_\mu/[8\pi(d+s)^3]\) and twice this value. In particular \(P_{\mu,T}-P_{\mu,2T}/2\) cancels the entire even sector including zero. Parity here labels the \emph{Matsubara index}, never the product \(kj\). All repetitions of an odd index stay in \(O_\mu\), including repetitions at even thresholds.

Define \(L=\log(1/\varepsilon)\), where the pressure normalization \(\varepsilon=\delta/P_0\) is as below. For two candidate pairs write \(\Delta E,\Delta O\) for differences evaluated at their respective translated arguments. With \(\varepsilon=\delta/P_0\), common data exist exactly when
\[
 \|\Delta E+\Delta O\|_{[l,r]}\le2\varepsilon,\qquad
 \|\Delta E\|_{[l,r]}\le\varepsilon .
\]
This is the intersection condition for the two physical error boxes, realized by the two midpoint curves. The derived parity data have dependent error constraints. We will achieve \(o(\varepsilon)\) in each sector, so no independence assumption is needed.

\subsection{Continuum upper bound and exact identification}

It suffices to use the \(T\) curve. Here is how the continuum comparison follows without sampling. Set \(G=\Delta E+\Delta O\), choose \(\tau_*<h_0<l\), and write \(\mathcal H=\sup_{\Re z\ge h_0}|G(z)|\). The preceding continuum comparison (12.5)--(12.7) gives fixed \(A,R\), the compact set
\(\mathcal K=([A-\tau_*,A+\tau_*]+i[-\pi,\pi])\cup\{R,2R\}\) strictly right of the interval, and
\[
 X=|\Delta\tau|+|\Delta B|+
     \left(\sum_{j\ge1}e^{-2Aj}|\Delta X_j|^2\right)^{1/2}
 \le C\sup_{\mathcal K}|G|,\qquad
 \mathcal H\le C\left(e^{(A+3)K}X+\frac{(b/\nu^2)^K}{(K!)^2}\right). \tag{DT3}
\]
These comparisons are between untruncated physical curves. The first uses the nonvanishing normal-incidence endpoints and the two static affine inverse cube roots at \(R,2R\), with translated positive-mode tail bounded by \(C_Ae^{-R}X\). The second uses mass cancellation in reciprocal frequency and includes the static variation separately.

On the slit half-plane the harmonic function
\[
 V(z)=\frac1{r-l}\int_l^r\log\left|\frac{z+t-2h_0}{z-t}\right|dt
\]
is positive, zero on the boundary line, continuous up to both slit faces and endpoints by integrability of the logarithmic singularity, and tends to zero at infinity. Divide by its positive maximum on the slit. The normalized function is at most one on the slit and has a positive minimum \(\alpha\) on \(\mathcal K\). The maximum principle for \(\log|G|\) gives \(\sup_{\mathcal K}|G|\le\mathcal H^{1-\alpha}(2\varepsilon)^\alpha\) when \(2\varepsilon\le\mathcal H\), and the bound is trivial otherwise. Take \(K=\lfloor L/\log L\rfloor\). The factorial term in (DT3) is \(e^{-2L+o(L)}\). If \(X>\varepsilon\), substitution gives \(X^\alpha\le C e^{C K}\varepsilon^\alpha\); if \(X\le\varepsilon\) the desired bound already holds. Taking the midpoint of the feasible scalar offset range proves the upper side of (DT1).

At exact equality, analyticity and (DT3) force \(X=0\). The equal samples at \(j\ge1\) imply that \(\int (1+xy)^{-1}d(\mu_1-\mu_2)(x)\) vanishes at \(y=1/t_j\to0\). It is analytic near zero. All moments therefore vanish, implying equality on the compact band. This uniqueness argument alone gives no noisy lower bound.

\subsection{A parity-restricted approximation by physical pressure derivatives}

The problem is to hide translation of \(E_\mu\) and \(O_\mu\) with one measure. For a baseline \(\mu\), let \(C_j(z)=\partial_{X_j}A_j(z)\) for \(j\ge1\), and \(B_j^c(z)=zC_j(z)\). For \(a'=0,1\) denote the sectors by \(S_0=E_\mu,\ S_1=O_\mu\). We show that fixed integers \(U,V\), \(V>2U\), and constants independent of the baseline exist such that for every large \(n\) one can choose real coefficients on
\[
 \mathcal J_{a'}=\{2Un\le j\le Vn:\ j\equiv a'\pmod 2\}
\]
with
\[
 \sum_{j\in\mathcal J_{a'}}|c_j|\le e^{C_1n},\qquad
 \left\|S_{a'}'+\sum_{j\in\mathcal J_{a'}}c_j C_j\right\|_{[l,r]}
       \le Ce^{-3n}. \tag{DT4}
\]
The even target includes \(-3B_\mu/z^4\) in \(E_\mu'\). The positive even columns must approximate this part too. The restriction to each separate parity is the extra step beyond the single-temperature construction in Section~13.

\subsubsection{Endpoint estimate for the actual Fresnel columns}

For a complex index \(\zeta\) with \(\Re\zeta\ge S\) sufficiently large, set \(X_\zeta,F_\zeta\) by replacing \(t_j\) by \(\nu^2\zeta^2\) in the two integrals. Use \(u=\zeta+t,\ t\ge0,\ v=\zeta^2/u^2\), and define
\[
 f_{k,\zeta}(t)=u^2\sum_\alpha U_\alpha^{k-1}
                  r_\alpha(F_\zeta,v)\partial_Xr_\alpha(X_\zeta,v).
\]
Both contrasts are \(O(|\zeta|^{-2})\) by the reverse triangle inequality, and \(|v|\le1\). The roots are analytic near one, away from denominator zeros. The amplitudes and their \(v\)-derivatives are \(O(|\zeta|^{-2})\) by vanishing at unit permittivity. Mixed derivatives are uniformly bounded. Consequently, for some fixed \(0<q_0<1\),
\[
 |f_{k,\zeta}(0)|\le Cq_0^{k-1},\qquad
 |\partial_t f_{k,\zeta}(t)|\le Cq_0^{k-1}(|\zeta|+t)/|\zeta|^2 .
\]
This follows by \(u\partial_t v=-2v\), absorbing the derivative of \(U_\alpha^{k-1}\) into a slightly larger geometric ratio. At integer indices the factor \(kz\) from differentiation and multiplication by \(z\) gives by integration by parts
\[
 B_\zeta^c(z)=\sum_{k\ge1}\left[f_{k,\zeta}(0)e^{-k\zeta z}
       +\int_0^\infty\partial_t f_{k,\zeta}(t)e^{-k(\zeta+t)z}\,dt\right]. \tag{DT5}
\]
This defines the analytic extension directly on the index half-plane for real \(z\in[l,r]\), with uniform bound \(Ce^{-l\Re\zeta}\) by normal convergence. No complex temperature is introduced. For a real index \(s\ge S\), the first endpoint is
\[
 f_{1,s}(0)=2s^2H(F_s)H'(X_s)\ge c_0>0,\qquad
 H(X)=(\sqrt X-1)/(\sqrt X+1).
\]
Both polarization products add at normal incidence, and \(s^2(F_s-1)\) stays bounded below by the fixed reference mass and band. The constants do not require a special baseline.

\subsubsection{Recovering a dual bound from just one parity}

For a real signed measure \(\lambda\) of total variation at most one on \([l,r]\), write
\(M_\lambda(s)=\int e^{-sz}d\lambda(z)\), \(b_\lambda(\zeta)=\int B_\zeta^c(z)d\lambda(z)\) and \(\beta=l/2\). On the real index axis let \(Z_n=\sup_{s\ge n} e^{\beta s}|M_\lambda(s)|\). Applying the functional to (5) and isolating the first endpoint gives
\[
 c_0 e^{\beta s}|M_\lambda(s)|
 \le e^{\beta s}|b_\lambda(s)|+C(s^{-1}+e^{-\beta s})Z_n,\qquad s\ge n .
\]
Indeed the first integral costs \(CZ_n\int_0^\infty(s+t)s^{-2}e^{-\beta t}dt\). Each higher endpoint and integral retains \(e^{-\beta(k-1)s}\); the sum converges by the preceding geometric bounds. Thus for large \(n\),
\[
 Z_n\le C\sup_{s\ge n} e^{\beta s}|b_\lambda(s)| . \tag{DT6}
\]
In particular an odd column with an even repeated threshold imposes no independent free coefficient at that threshold.

Fix any desired \(H_*>0\). Choose \(U\) so \((l-\beta)U>H_*+2\). For \(s\ge Un\) the right-hand integrand in (DT6) is at most \(Ce^{-(H_*+2)n}\). On \([n,Un]\) consider the bounded holomorphic function \(b_\lambda(\zeta)e^{\beta\zeta}\). For \emph{either one} of the two index bands form
\[
 Q(\zeta)=\prod_{j\in\mathcal J_{a'}}\frac{\zeta-j}{\zeta+j-2S}.
\]
For \(n\ge2S,\ n\le s\le Un\) the modulus of each factor is at most \(\exp[-2n/(3j)]\). The parity-restricted harmonic sum is at least
\(\tfrac12\log(V/(2U+1))\): integrate \(1/x\) on the step-two intervals from the first node (at most \(2Un+1\)) to two beyond the last (greater than \(Vn\)). Hence
\[
 \sup_{s\in[n,Un]}|Q(s)|\le
 \exp[-(n/3)\log(V/(2U+1))].
\]
Choose \(V\) making this at most \(e^{-(H_*+2)n}\). Losing half the nodes changes only a fixed band multiplier.

Let \(p+1\) be the number of nodes and \(Q_j\) omit factor \(j\). Interpolate with \[\sum_j e^{\beta j}b_\lambda(j)Q_j(\zeta)/Q_j(j).\] At node number \(i\), starting at zero, the product of the integer distances is \(2^p i!(p-i)!\). The half-plane norm of the interpolant is therefore at most
\[
 e^{\beta Vn}(2Vn)^p/p!\ \max_{j\in\mathcal J_{a'}}|b_\lambda(j)|
 \le e^{C_Vn}\max_{j\in\mathcal J_{a'}}|b_\lambda(j)|.
\]
Here \(p\asymp n\) with fixed multipliers. Subtract the interpolant and divide by \(Q\). The quotient has removable singularities, boundary denominator modulus one, and \(Q\to1\) uniformly on expanding half-circles for each fixed \(n\). Maximum modulus bounds the quotient by the sum of the original and interpolant norms. Together with (DT6) this yields
\[
 Z_n\le C e^{-H_*n}+e^{C_V'n}\max_{j\in\mathcal J_{a'}}|b_\lambda(j)| . \tag{DT7}
\]
The continuation concerns the exact column index only. Neither the data nor a presumed sequence of independently measurable dielectric values has been continued.

\subsubsection{Approximating both translation targets}

For either sector put \(f(z)=-zS_{a'}'(z)\). The functions \(f(-\log x)\) are uniformly bounded and holomorphic on a common closed disk centered at the midpoint \(x_0\) of \([e^{-r},e^{-l}]\) with radius \(R_*\) strictly between its half-length \(d_*\) and \(\min(x_0,1-x_0)\). The principal logarithm maps it under negation into a compact subset of the right half-plane. Absolute convergence follows for each subseries using \(2u^2(1+u)/(e^{hu}-1)\) at any fixed margin \(h>0\), and Cauchy bounds the derivative on smaller domains. The even static term is analytic there as well.

Taylor-expand \(x^{-n} f(-\log x)\) about \(x_0\) through degree \((D-1)n\). After multiplication by \(x^n\) the uniform error is at most
\[
 C\left(\frac{e^{-l}}{x_0-R_*}\right)^n(d_*/R_*)^{(D-1)n}.
\]
Fix the integer \(D\) large enough for this to be at most \(Ce^{-4n}\) for both targets. The monomial coefficient sum is at most \(e^{C_D n}\), by Cauchy's estimate and the coefficient sum \((1+x_0)^i\) for \((x-x_0)^i\). This approximates \(f\) by \(\sum_{j=n}^{Dn}p_j e^{-jz}\). These exponentials are only used to test a dual measure.

Choose \(H_*>C_D+5\) in (DT7). Since the moments of every degree \(j\ge n\) are bounded by \(Z_n\), we get
\[
 \left|\int f\,d\lambda\right|
 \le Ce^{-3n}+e^{C_1n}
      \max_{j\in\mathcal J_{a'}}\left|\int B_j^c\,d\lambda\right|.
\]
By real convex separation in \(C([l,r])\) this places \(f\) within \(Ce^{-3n}\) of the image of the real \(\ell^1\) coefficient ball of radius \(e^{C_1 n}\) under those physical columns. Indeed the ball image is compact, its sum with the closed error ball is closed and convex, and the displayed bound is its support inequality against every unit dual functional. Divide by \(z\ge l\) to obtain (DT4). The constants are common to the two parities. Crucially, the even and odd coefficient lists have \emph{disjoint index supports}, while their pressure functions may have overlapping Laplace thresholds. We combine their coefficients only after proving (4) for each target.

\subsection{Realization by one positive-spectrum perturbation}

Choose a fixed integer \(W>V\) as below, \(P=Wn\), and use the baseline
\[
 x_i=a+i(b-a)/(P+1),\quad 0\le i\le P+1,\qquad
 \mu=\frac{M}{P+2}\sum_i\delta_{x_i}.
\]
Apply (DT4) at this same baseline. The joint vector has \(\ell^1\) norm at most \(2e^{C_1n}\). Set \(c_j=0\) at the remaining indices through \(P\). This specifies the even values only once, simultaneously for \(T\) and \(2T\).

Let \(y_j=1/t_j\) for \(j\ge1\), \(Q_x(y)=\prod_i(1+x_i y)\), and interpolate a polynomial \(p\) of degree at most \(P-1\) by \(p(y_j)=c_j Q_x(y_j)/y_j^2\) for \(1\le j\le P\). Define \(\sigma=\sum_i w_i\delta_{x_i}\) by the partial fractions
\[
 D_\sigma(t)=\frac{t^P p(1/t)}{\prod_i(t+x_i)}
             =\sum_i\frac{w_i}{t+x_i}.
\]
All weights are real. The numerator is divisible by \(t\) and has degree at most \(P\), giving \(D_\sigma(0)=0\) and \(\int d\sigma=0\) by the decay at infinity. Also \(D_\sigma(t_j)=c_j\) through \(P\). Thus along the physical perturbation both static permittivities stay fixed, but the translated static pressure still changes.

For an active index \(j\) one has \(Q_x(y_j)\le\exp[b(P+2)/(\nu^2(2Un)^2)]\le2\) for all large \(n\) after \(W\) is fixed. For \(m>P\), \(Q_x(y_m)\ge1\), \(y_m^2/y_j^2\le1\), and the cardinal magnitude is bounded by
\[
 \prod_{1\le i\le P,\ i\ne j}\frac{j^2}{|i^2-j^2|}
 =\frac{2j^{2P}}{(P-j)!(P+j)!}
 \le 2(eV/W)^{2Wn}.
\]
This follows by factoring differences of squares and using \((P-j)!(P+j)!\ge(P!)^2\). Consequently
\[
 \sup_{m>P}|D_\sigma(t_m)|\le8 e^{C_1n}(eV/W)^{2Wn}\le Ce^{-4n} \tag{DT8}
\]
when \(2W\log(W/(eV))>C_1+5\). The choice is noncircular because (DT4) was uniform over all admissible baselines. Since \(\sum_{j>S}\|C_j\|_\infty<\infty\) by (DT5), (DT8) bounds the entire unsupplied tail in each derivative. We have proved simultaneously
\[
 \max_{a'=0,1}\|S_{a'}'+D_\mu S_{a'}[\sigma]\|_\infty\le Ce^{-3n}. \tag{DT9}
\]
The directional derivative contains no static spectral variation. Its even translation target still includes the derivative of \(B_\mu z^{-3}\).

For the mass cost, \(w_i=(-x_i)^P p(-1/x_i)/\prod_{k\ne i}(x_k-x_i)\). The denominator magnitude is at least \(((b-a)/(2e))^{P+1}\) by the factorial product of the equally spaced gaps. The reciprocal interpolation nodes have gaps at least \(cP^{-3}\), and at \(-1/x_i\) each cardinal numerator factor is bounded by \(1/a+\nu^{-2}\). The nonzero interpolated values are at most \(2\nu^4P^4 |c_j|\). Lagrange evaluation and summation therefore yield
\[
 \|\sigma\|_{\rm TV}\le e^{C_2 n\log n} . \tag{DT10}
\]
The inactive block in (DT8) is needed because (DT10) alone gives no small tail at either temperature.

\subsection{Two actual translated pressure curves per hypothesis}

Take
\[
\begin{gathered}
 n=\lfloor\xi L/\log L\rfloor,\qquad
 0<2C_2\xi<1/2,\qquad h=\varepsilon e^n,\\
 (\mu_1,s_1)=(\mu,0),\quad
 (\mu_2,s_2)=(\mu+h\sigma,h/(2\gamma)).
\end{gathered}
\]
For all sufficiently large \(L\), \(h/(2\gamma)<s_0\), and \(h\|\sigma\|_{\rm TV}=o(1/(P+2))\) since \(n\log n=(\xi+o(1))L\). Thus every atom along \(\mu+\theta\sigma,\ 0\le\theta\le h\), has weight at least \(M/[2(P+2)]\). The entire path has mass \(M\), with support on the original fixed band. Both experiments use precisely this same path and displacement.

For either sector let \(g_{a',z}(\theta)=S_{a',\mu+\theta\sigma}(z+\theta)\). Its derivative at zero is the sum in (DT9). Its second derivative satisfies
\[
 \sup_{a',\,z\in[l,r],\,0\le\theta\le h}|g_{a',z}''(\theta)|
 \le C(1+\|\sigma\|_{\rm TV})^2 .
\]
To see this, the even static term is exactly \(B_\mu/(z+\theta)^3\). Each dielectric variation is bounded by \(\|\sigma\|_{\rm TV}/a\). On the positive physical path Fresnel derivatives through order two are bounded, and the product has modulus at most one. Differentiating the power twice costs \(O(k^2)\), and each translation derivative contributes \(ku\). Including mixed derivatives, a common majorant apart from the norm factor is
\[
 C\sum_{j\ge1}\int_j^\infty u^2(1+u)^2\sum_{k\ge1}k^2 e^{-kul}\,du<\infty .
\]
The number of admissible indices at \(u\) is at most \(u\), with \(u\ge1\). This proves the bound for both subseries, including all multiple reflections at their true shifted arguments.

Taylor's formula with (DT9)--(DT10) gives
\[
 \max(\|\Delta E\|_\infty,\|\Delta O\|_\infty)
 \le Ch e^{-3n}+C h^2(1+e^{C_2 n\log n})^2=o(\varepsilon).
\]
After division by \(\varepsilon\) the terms are bounded by \(Ce^{-2n}\) and \(C\exp[-L+2n+2C_2 n\log n+O(1)]\). By (DT2) the full physical discrepancies are \(o(\delta)\) at both temperatures. The two midpoint curves are admissible for both hypotheses under the original absolute noise limits. At least one physical shift error is at least \(h/(4\gamma)\). This proves the lower side of (DT1) for every sufficiently small noise radius.

\subsection{Interpretation}

The \(2T\) experiment separates the even modes, including the entire static pressure, from the odd modes present at \(T\). Each parity retains enough physical high-index derivatives to approximate its own translation response on the fixed window. One mass-preserving signed direction realizes both lists with uniformly small residual tails, and its small positive step gives two legal shared spectra. This is why exact uniqueness coexists with the same noisy amplification order. The conclusion concerns only the two specified continuum curves and their shared shift. No leading constant or constant-factor risk comparison is claimed.

\section{Two noncommensurate temperatures: \texorpdfstring{\(T\) and \(\sqrt2T\)}{T and sqrt(2) T}}
Keep all physical assumptions and the shared unknown distance origin of the preceding section, including one common spectrum per hypothesis, fixed positive separation window, and absolute pressure error at most \(\delta\) on each complete curve. For \(\alpha=\sqrt2\) the same matching order holds:
\[
 c\varepsilon\exp(c' L/\log L)\le 2\gamma R_{T,\alpha T}
 \le 2\gamma R_T\le C\varepsilon\exp(C' L/\log L),
 \qquad \varepsilon=\delta/P_0,\quad L=\log(1/\varepsilon).
\]
The upper bound uses only the \(T\) curve and the continuum comparator (DT3). The new lower bound uses the physical union of the two distinct positive Matsubara ladders, not a common integer grid.

\paragraph{Normalization and two scalar tests.}
Let \(h=1,\alpha\) and normalize the physical pressure with \(P_0\) at \(T\). In the common coordinates \(z=2\gamma d,\ \tau=2\gamma s\), the exact pressure at \(hT\) is \(h\) times the sum of the columns with frequencies \(w\in h\mathbb N_0\), evaluated at \(z+\tau\), with its own half-weight static term. In its native coordinates \(z_h=hz,\ \tau_h=h\tau,\ u_h=u/h\), this equals \(h^4\) times the native normalized pressure. The radial measure contributes \(h^3\), the temperature prefactor \(h\); the permittivity samples in the native variables use \((h\nu)^2 j^2\). The static dielectric term transforms consistently as \(z_h^{-3}\). Both rescaled observation windows are fixed compact subsets of the positive real axis.

On each native ladder, apply the scalar column argument (DT4)--(DT6) with \(\nu\) replaced by \(h\nu\) and the native window. In that argument the continued column is holomorphic on a fixed right half-plane, its first reflection endpoint is bounded below, and integrating the radial derivative costs \(O(1/j)\) in the weighted dual exponential norm. All higher reflections retain exponential slack. This first bounds the dual exponential norm by the weighted physical column transform on the continuous index. Bounded half-plane interpolation on a native integer band \([U_h n,V_h n]\) then controls that transform by a sum of sampled column tests times \(e^{C_h n}\), up to any chosen \(e^{-An}\). Finally the Taylor approximation of the native shift derivative including its static term, in \(e^{-z_h}\), applies on the rescaled compact window. The true shift derivative in these variables has the fixed multiplier \(h\) (not a separate nuisance parameter). The real dual separation argument gives two arrays of coefficients of combined \(\ell^1\) norm at most \(e^{C n}\), with physical first-order residual at most \(C e^{-3n}\) on both curves. Their distinct positive physical nodes allow the arrays to be combined directly without odd/even projection.

\paragraph{One rational perturbation.}
Choose \(W\) much larger than the largest active physical index divided by \(n\); retain every positive \(w\le Wn\) on either ladder and set the inactive controls to zero. There are \(P\asymp n\) nodes. Use one baseline of mass \(M\) equally spread over \(P+2\) equally spaced atoms \(x_i\) on \([a,b]\). The two scalar column estimates are uniform over this baseline choice. With \(y_w=(\nu w)^{-2}\) and \(Q_x(y)=\prod_i(1+x_i y)\), interpolate a real polynomial \(p\) of degree less than \(P\) with values \(c_wQ_x(y_w)/y_w^2\). The real residues of
\[
 D_\sigma(t)=\frac{t^P p(1/t)}{\prod_i(t+x_i)}
\]
give a single signed measure on those same atoms, attaining both prescribed arrays. The numerator is divisible by \(t\) and the rational function decays as \(O(t^{-2})\). Thus the static variation and the total mass variation vanish exactly.

To bound the cardinal polynomials at every physical node beyond the common cutoff, for an active \(w\) use
\[
 |\ell_w(y)|\le\prod_{q\ne w}\frac{w^2}{|q^2-w^2|}
               \le\prod_{q\ne w}\frac{w}{|q-w|},
 \qquad 0\le y\le\min_q y_q.
\]
Take the product separately on each arithmetic progression. The closest cross-ladder gap is at worst of order \(1/n\), by \(|j^2-2k^2|\ge1\) when the two nearest indices are of order \(n\). In each progression after its closest point, the \(k\)-th smallest distance is at least the step times \((k-1)/2\); the same-ladder active node is omitted. Thus the remaining denominators include factorials. The product is bounded by a polynomial factor times \((C V/W)^{P-O(1)}\) with a fixed \(V\) bounding the active nodes. Taking \(W\) large after the scalar coefficient cost makes the pressure tail exponentially small in \(n\); the other factors \(Q_x(y_w)\) and \(y^2/y_w^2\) cost at most a fixed constant on active nodes. This controls all nodes beyond the cutoff on both curves. The individual reciprocal gaps, at least \(1/[\nu^2(Wn)^4]\), are used instead for the residue bound. Evaluating the interpolation polynomial at \(-1/x_i\) and using the atom-pole factorial product gives \(\|\sigma\|_{\rm TV}\le e^{C_2 n\log n}\).

\paragraph{Real finite displacement.}
Choose \(n=\lfloor\kappa L/\log L\rfloor\) with fixed sufficiently small \(\kappa>0\), and set \(\eta=\varepsilon e^n\). Replace the baseline and common shift by \(\mu+\eta\sigma\) and \(\eta/(2\gamma)\), using the chosen sign of the two controls. Each atom remains positive since \(\eta\|\sigma\|_{\rm TV}=o(1/n)\). The physical remainder is bounded by \(C\eta^2(1+\|\sigma\|_{\rm TV})^2=o(\varepsilon)\) on both windows. Indeed, at physical radius \(u\) the derivative estimates on both fixed right-half-plane margins bound the mixed shift and spectrum terms by a polynomial in \(u\) times an exponential, uniformly in the segment; the number of contributing native indices up to \(u\) is \(O(1+u)\). This dominates the summed full reflection series and covers both shifted static terms, whose dielectric values are unchanged. The linear residual is also \(o(\varepsilon)\). The two pressure midpoints are therefore legal data in both original noise boxes, while the offsets are separated by \(\eta/(2\gamma)\). This proves the lower bound for all sufficiently small noise, and does not identify a leading constant, a finite sampling result, or a general temperature schedule.

\section{Any fixed finite family of temperature ladders}
Do more complete temperature curves repair the conditioning of the
\emph{same} distance-origin inference? We retain the model, one
shared positive oscillator spectrum and one shared shift per hypothesis
from Sections 17--18, with the same compact positive distance window
and absolute pressure noise \(\delta\) on every entire curve. Take a
fixed finite family \(T_i=h_iT\) with \(h_1=1\), all \(h_i>0\).
Let \(\mathcal W=\bigcup_i h_i\mathbb N_+\) with repeated physical
frequencies counted once. For the
minimax distance-origin error \(R_{\{T_i\}}\), with
\(\epsilon=\delta/P_0\) and \(L=\log(1/\epsilon)\), there are
constants depending on the fixed temperature family such that
\[
 c\epsilon e^{c' L/\log L}
 \ \le\ 2\gamma R_{\{T_i\}}\
 \le\ C\epsilon e^{C' L/\log L}.
 \tag{FT2}
\]
Thus no such fixed finite family improves the order of the
logarithmic noise amplification. The upper bound simply uses
one complete curve as in (DT3). This is not uniform in a growing
number of temperatures, a continuum temperature experiment,
or a sequence of temperature ratios depending on the noise.

The key is to require separation only at the nodes that carry a
nonzero perturbation. Near-coincident inactive nodes remain exact
zero constraints in the physical interpolation.

\paragraph{Compatible controls in the presence of overlaps.}
The common \(z=2\gamma d\) normalization in Section 18 gives each
pressure divided by \(-h_iP_0\) as the static term plus the
physical nonzero columns at \(h_i\mathbb N_+\). The column at a
given physical \(w\) is the same whenever it occurs; the
temperature prefactor has been divided out. Partition the
temperatures into classes of rational ratios. For each class,
choose a positive base \(s\) so all its ladders are
\(s m_i\mathbb N_+\) with positive integers \(m_i\). Positive
nodes of different classes are disjoint. In one class partition
\(j=w/s\in\mathbb N_+\) by the nonempty membership set
\(\{i:m_i\mid j\}\). Each resulting sector is a finite union
of residue classes modulo the least common multiple \(M_0\)
of these \(m_i\). Assign the static term to the sector common
to all ladders of the class, which exists because the multiples
of \(M_0\) occur there. Thus each physical curve, after its
known prefactor is removed, sums precisely its sectors. A
node is assigned to at most one sector and a sector will be
compensated only once even if several curves contain it.

In native coordinates \(z_s=s z\) each sector contains the true
positive Fresnel columns from its indices, with the known \(s^3\)
radial factor and frequencies \((s\nu)j\). If it contains the
static term, retain its full translated derivative in the
target. A shift of \(z\) differentiates in \(z_s\) with the
fixed multiplier \(s\). The sector target and its derivative
are uniformly holomorphic on the same compact right-half-plane
margins employed in (DT4); absolute convergence is bounded by
the entire native ladder and the static term is analytic there.
For each sector choose one contained residue progression
\(w=s(r+M_0j)\) for the possible active controls. Choose a fixed
\(b_*>0\) smaller than half of each rational class's base step and
so \(\sum_i 2b_*/h_i<1/4\). Discard from the active set every
point within \(b_*\) of \(h_i\mathbb Z\) for a ladder in a different
rational class. This restricts only the active controls, not
any measurement or constraint. The remaining active nodes have a
fixed positive distance from all other distinct nodes in the union.

To count the discarded points on a fixed interval \([An,Bn)\)
of native indices, \(0<A<B\), use the rotation
\(j\mapsto s(r+M_0j)/h_i\bmod 1\). Its step is irrational.
For every nonzero integer Fourier mode \(m\), the mean over \(K\)
consecutive values is at most
\(2/(K|1-\exp(2\pi i m sM_0/h_i)|)\) by the geometric sum,
uniformly in the starting index. Continuous upper approximants to
the excluded arcs and trigonometric polynomial approximation bound
the limiting bad fraction for this ladder by \(2b_*/h_i\). A union
bound leaves at least half of the residue progression in any fixed
finite list of such intervals for large \(n\), without a requested
rate or uniformity over temperature ratios.

The continuous-index part (DT5)--(DT6) is unchanged. For (DT7) take
a fixed finite list of successive disjoint dyadic bands starting at
\(2Un\). Each contributes at least \(1/(5M_0)\) to the reciprocal
sum of surviving indices for sufficiently large \(n\), by the lower
count above and the largest index in that band. Choose the number
of bands first, to get a Blaschke remainder \(e^{-Hn}\) for the
desired fixed \(H\), and only then let \(n\) grow. The greatest
selected index is at most \(Vn\) for a fixed \(V\). For \(p+1\)
sorted selected indices, the product of distances to the \(i\)-th
node is bounded below by \(M_0^p i!(p-i)!\), as discarding points
only increases their sorted spacings. The interpolation norm still
costs \(e^{Cn}\). All bounds are uniform over admissible baselines.
The real dual separation then approximates each entire sector's
shift derivative, including any assigned static term, with
error \(Ce^{-3n}\) and coefficient norm \(e^{C n}\).
There are finitely many sectors, so one can take common
physical low and high active bounds \(u_0 n\le w\le V_*n\)
and a common cost \(e^{C_1 n}\). The estimate is uniform
over the baseline positive spectrum of fixed mass on the
given band. Summing the sectors gives a compatible first-order
target for every temperature; in particular this step does
not assume independent control of coincident samples.

\paragraph{One spectral direction and its tail bounds.}
Retain distinct \(w\in\mathcal W\) through \(W_*n\), now using
\(W_*\) larger than \(4V_*\), and set all inactive controls
there to zero. Their number \(P\) is of order \(n\) since the
family is fixed. Choose the same baseline in all curves:
mass \(M\) spread equally over \(P+2\) equally spaced atoms
\(x_i\) of the original band. With \(y_w=(\nu w)^{-2}\) and
\(Q_x(y)=\prod_i(1+x_i y)\), interpolate a real polynomial
\(p\) of degree less than \(P\) using
\(p(y_w)=c_wQ_x(y_w)/y_w^2\). In its Lagrange representation only active nodes have nonzero coefficients, so the denominators only compare an active node to some other node. Inactive nodes, however close, are still exact zero constraints. The real simple residues of
\(D_\sigma(t)=t^Pp(1/t)/\prod_i(t+x_i)\) define a single
signed spectral direction on those atoms. It has zero total
mass and zero static dielectric variation, since the numerator
is divisible by \(t\) and the rational function decays as
\(O(t^{-2})\).

At \(0\le y\le \min_w y_w\) the cardinal product for an active
node \(w\) is at most
\(\prod_{r\ne w} w^2/|r^2-w^2|\). For an upper bound, multiply
over the finitely many original progressions, counting repeated
factors if needed in the following manner. First in each
progression replace factors larger than one by their absolute
upper bounds as below, allowing repeats. For the strongly
suppressing final block it suffices to keep a single original
progression; use each of its distinct factors only once and
drop all other factors at most one. This avoids relying on
duplication of any contracting factor.

In one progression \(r=s j\) put \(u=w/s\); for \(j\le2u\)
each factor is at most \(u/|j-u|\). If the nearest integer node
coincides with \(w\) it is omitted; otherwise the nearest
possible single factor is \(O(n)\) by the fixed separation of active nodes.
The other grid distances are bounded below by half the
corresponding integer distance from a chosen nearest integer.
On either side the products are then bounded by
\((2u)^k/k!\le e^{2u}\) for \(k\) such terms; ties and empty
subsets obey the same bound. Consequently the product of all
expanding factors, over the finite family, is bounded by
\(n^{C_2} e^{C_3V_* n}\), with constants independent of
\(W_*\) after \(W_*>4V_*\) (any nearest node with factor above
one lies at \(r\le2V_* n\)). For the single retained progression,
each \(r\in[W_*n/2,W_*n]\) has factor at most
\((16/3)(V_*/W_*)^2\), and there are at least \(c_4W_*n\)
such distinct factors for large \(n\). With \(W_*\) fixed large
after \(C_1,V_*\), this proves any prescribed exponential tail
bound \(e^{-A n}\), say \(A>C_1+5\).
Since \(Q_x(y_w)\le2\) on active nodes for sufficiently large
\(n\), \(Q_x(y)\ge1\) on the nonnegative tail, and
\(y^2/y_w^2\le1\), all omitted dielectric controls are
\(O(e^{-4n})\). For residue costs, the gaps between an active reciprocal node and
any other reciprocal node are bounded below by \(c n^{-3}\): use
\[
 |y_w-y_r|=\frac{|w-r|(w+r)}{\nu^2 w^2r^2},
 \qquad \frac{w+r}{w^2r^2}\ge\frac{2}{(W_*n)^3}.
\]
There is no denominator formed between two inactive nodes, since
neither one's Lagrange coefficient is used. Evaluating the active
cardinal polynomials at \(-1/x_i\) therefore costs \(e^{O(n\log n)}\).
The residue denominator at the equally spaced atoms has
magnitude at least a constant to the power \(P+1\) by its
two factorials, as in (DT10). Thus
\(\|\sigma\|_{\rm TV}\le e^{C_5n\log n}\).
The spacing bound is used for the residue cost, not in place
of the tail product estimate.

\paragraph{One finite physical displacement for all curves.}
Take \(n=\lfloor\xi L/\log L\rfloor\) with fixed sufficiently
small \(\xi>0\), \(\eta=\epsilon e^n\), and use the two
hypotheses \((\mu,0)\), \((\mu+\eta\sigma,\eta/(2\gamma))\).
The entire path of measures is positive since
\(\eta\|\sigma\|_{\rm TV}=o(n^{-1})\), of the same total mass
and same support. Along the path the first-order error on each
sector is \(O(e^{-3n})\), including its omitted-column tail;
static spectral variation is zero but static translation is
included in the sector target. Two derivatives along the
physical path cost at most \(C(1+\|\sigma\|_{\rm TV})^2\):
the exact Fresnel products on the positive path remain
contractive, and the positive separation margin dominates
their differentiated full reflection series by a polynomial
times an exponential in radial frequency. The finite family
has only linearly many indices up to any radial frequency, so
the common majorant is summable. Thus all actual pressure
differences are bounded by
\(C\eta e^{-3n}+C\eta^2(1+\|\sigma\|_{\rm TV})^2=o(\epsilon)\).
Their midpoint curves obey the original deterministic noise
boxes for both hypotheses simultaneously, while their offsets
differ by \(\eta/(2\gamma)\), proving the lower in (FT2).

In particular, for a fixed pair whose ratio is Liouville, the full
union may have distinct nodes at separations smaller than every
power along a subsequence. The proof retains these nodes without
using a global lower bound on their differences. Neither the
noise threshold nor the proof constants are asserted to be
uniform as the fixed family varies.

\section{A continuous temperature interval improves spectral recovery}
We now change the measured data, not the spectrum class. Observe the
complete physical pressure on a fixed positive nominal distance window
at every Matsubara step \(h\in[h_0,h_1]\), with
\(0<h_0<h_1<\infty\). The same bounded unknown distance shift and the
same positive fixed-mass spectrum on \([a,b]\), in squared oscillator
frequency, are used at all temperatures. Keep the reference dielectric
and its nonzero response fixed. A single uniform absolute pressure error
bound \(\delta\) is imposed on the rectangle, without any regularity,
averaging, or independence assumption on the error. In particular the
measurements are not direct dielectric data.
Shelden and Munday's \href{https://arxiv.org/abs/2601.10118}{Casimir-force spectroscopy}
uses model-trained inversion of force--distance curves. The question
here is the worst-case resolution over an arbitrary positive spectrum
in the stated band when the data include a temperature interval.

For fixed physical inputs and all sufficiently small
\(\epsilon=\delta/P_0>0\), the minimax spectral error in \(W_1\), or
bounded Lipschitz distance, is
\[
             \asymp \frac{1}{\log(1/\epsilon)}.                 \tag{CT1}
\]
The statement also holds in oscillator frequency (rather than its
square), since the positive band admits a bi-Lipschitz square-root
map. The spectral result does not assert a linear calibration
bound for the distance offset. In contrast, any fixed finite
family of temperatures has spectral error at least of order
\(\log\log(1/\epsilon)/\log(1/\epsilon)\), a bound attained by using
just one curve even with the unknown offset.

\paragraph{Uniform access to the first nonzero dielectric value.}
Take any two compatible hypotheses with rectangle discrepancies
at most \(2\delta\). One fixed interior temperature suffices to
bound the difference of their offsets by \(C\epsilon^\kappa\)
for some \(\kappa>0\), for instance by the one-curve estimate (DT3)
and its consequent nearly linear modulus from Section 17.
Over all \(h\in[h_0,h_1]\) the real derivative in distance of the
pressure is bounded on the allowed positive range, by differentiating
the absolutely convergent reflection series and summing the uniform
positive-temperature majorant. Translating one pressure argument
to the offset of the other thus leaves a pressure difference at most
\(C\epsilon^{\kappa_0}\) with \(\kappa_0=\min(1,\kappa)\), in fixed
pressure units. This compares equal physical separations on a translated
window of the original positive length. Apply the known-gap transfer
(9)--(10) of the pressure-to-Matsubara estimate with \(n=1\).
All constants can be chosen uniformly on this compact interval
of temperatures and the compact family of translated windows:
the physical separation stays uniformly positive, the scaled window
has length bounded below, the reference contrast in (7)--(9) has
uniform positive lower bounds as specified there, and one may choose
the real part \(R\) larger than the supremum of the required finite
thresholds. The explicit propagation exponent in (10) is then bounded
below by a positive constant. With \(\sigma=\mu_1-\mu_2\) we obtain
\[
 \sup_{h\in[h_0,h_1]}|H(h^2)|\le C\epsilon^{\kappa_1},
 \qquad H(t)=\int_a^b\frac{d\sigma(x)}{x+t},\quad \kappa_1>0.  \tag{CT2}
\]

\paragraph{Interval Stieltjes stability.}
Choose a fixed center \(t_*\in(h_0^2,h_1^2)\) and radius \(r_*>0\)
with closed disk in \(\Re t>0\); choose them so its intersection
with the real measurement interval contains a smaller interval
about \(t_*\). The transform \(H\) is holomorphic and bounded on
each fixed closed positive half-plane, since
\(\|\sigma\|_{\rm TV}\le 2M\). To bound it on the circle of radius
\(r_*\), propagate (CT2) from a closed subinterval strictly
inside the disk using the slit potential of (10), in a positive
half-plane containing the disk. The circle has positive distance
from the slit, so the potential has a positive minimum there.
Cauchy's estimate on the circle gives for every \(j\ge1\),
\[
 \left|\int (x+t_*)^{-j}\,d\sigma(x)\right|
 \le C\epsilon^{\kappa_2}r_*^{-(j-1)},\qquad \kappa_2>0.
\]
The zeroth moment is zero by the known mass. Under
\(y=(x+t_*)^{-1}\) any anchored Lipschitz test of seminorm one in
\(x\) becomes a uniformly bounded Lipschitz test on the fixed
positive \(y\) interval. A Jackson polynomial of degree \(N\)
approximates it to \(C/N\) uniformly, with bounded sup norm.
Its monomial coefficient sum is at most \(C_1^N\): map the interval
affinely onto \([-1,1]\), use the cosine orthogonality bound on
each Chebyshev coefficient, and apply the Chebyshev recursion
after the affine substitution to bound the monomial coefficient
sums geometrically. The approximate integral is therefore at most
\(C/N+C_2^N\epsilon^{\kappa_2}\) with fixed \(C_2>1\).
Choosing \(N\) a sufficiently small fixed multiple of
\(\log(1/\epsilon)\) proves the upper in (CT1) for every compatible
pair. Selecting any feasible spectrum and shift yields the indicated
minimax upper bound without a statistical noise model.

\paragraph{A matching pair for the full physical observation.}
For \(N\ge1\), use \(x_i=a+(b-a)i/N\), \(0\le i\le N\).
The signed difference with weights
\(M2^{1-N}(-1)^i\binom Ni\) is the difference of two legal spectra
of mass \(M\); finite differences cancel every polynomial of degree
less than \(N\). Its \(W_1\) norm in \(x\) is exactly \(M(b-a)/N\):
the signed cumulative sums on consecutive cells have alternating
magnitudes \(M2^{1-N}\binom{N-1}i\). The corresponding piecewise-linear
dual test may be centered by a constant and scaled by a fixed
factor to give the same order in bounded Lipschitz distance.
Writing \(x=x_c+(x-x_c)\) with \(x_c=(a+b)/2\), expand
\((t+x)^{-1}\) geometrically through degree \(N-1\). For all
\(t\ge0\) the ratio is at most \(\rho=(b-a)/(b+a)<1\), so the
remaining transform difference is \(O(\rho^N)\) uniformly,
including the static dielectric value. The true pressure difference
at equal offsets is also \(O(\rho^N)\) uniformly over the rectangle:
interpolate along the positive segment of spectra and bound the full
sum of pressure derivatives with respect to the dielectric values.
At constant positive distance, \(n\ge1\) terms are bounded by a
polynomial times a decaying exponential in \(nh\); the static term
is bounded as well. Choose \(N\) a sufficiently large fixed multiple
of \(\log(1/\epsilon)\). The pressure midpoint is admissible under
the deterministic noise bound for both spectra, proving the lower.

Finally, to compare with \emph{any fixed finite family}, use the
alternating-residue construction of Section 2 with all distinct
physical squared-frequency nodes up to the common threshold
\((h_0P)^2\), including zero. Call them \(t_0=0<t_1<\cdots<t_{Q-1}\),
so \(Q\asymp P\). The ordered positive square roots satisfy
\(\sqrt{t_j}\ge c j\) because the fixed union has only linearly many
frequencies up to any positive cutoff. Use \(Q+2\) equally spaced
spectral atoms and the same rational product \(F_Q\). Outside the
observed finite union of constrained nodes, all sample values are
above its largest node and \(|F_Q(t)|\le t^{-2}\).
The residue normalization obeys
\[
 \frac{1}{S_Q}\le
 \frac{2((b-a)/2)^{Q+1}}{a\prod_{j=1}^{Q-1} t_j}
 \le \exp[-2Q\log Q+O(Q)] .
\]
This uses no lower spacing between temperature ladders' frequencies.
The opposite signs of adjacent atoms give separation \(\gtrsim1/Q\)
in both metrics. The same-offset pressure secant majorant turns
the transform bound into a common legal midpoint at noise
\(\epsilon\) by taking \(P\) a sufficiently large multiple of
\(\log(1/\epsilon)/\log\log(1/\epsilon)\). This gives the finite
family lower claimed above. Neither this comparison nor (CT1)
determines the optimal number of temperatures when that number is
allowed to increase as noise decreases.
\section{The optimal number of complete temperature curves}
A true continuum of temperatures is not needed to achieve (CT1).
We now allow the number \(m\ge1\) of temperature tags and their
placements in the fixed interval \([h_0,h_1]\) to depend on the error
radius. Tags are predetermined before observing the data. Each tag
returns its entire physical distance curve with the same uniform
absolute error model. The positive fixed-mass spectrum, reference
dielectric, nuisance shift, and nominal distance window are exactly
as in Section 20. Let \(\mathcal R_m(\epsilon)\) denote the best-design
minimax spectral error, for either of the two metrics there, and
put \(L=\log(1/\epsilon)\). For fixed physical inputs,
\[
 \mathcal R_m(\epsilon)\ \ge\
 c\,\frac{\log(2+L/m)}{L}
 \quad(m\ge1),\qquad
 \mathcal R_m(\epsilon)\ \le\ \frac{C}{L}
 \quad(m\ge C_*L).                                           \tag{CT3}
\]
The constants are independent of the moving temperature design.
Thus order \(L\) distinct complete temperature curves are necessary
and sufficient for achieving the continuum spectral order \(1/L\),
in the sense that any \(O(1/L)\) family of protocols must have
\(m\gtrsim L\), with the comparison constant allowed to depend on
the specified risk constant. The result also holds if extra curves
are permitted and ignored. We do not claim matching upper bounds
for the entire intermediate range \(m=o(L)\), or optimal numeric
constants or adaptive tag counts.

\paragraph{An actual temperature grid.}
Pick a nondegenerate fixed closed interval \(J\) strictly inside
\((h_0^2,h_1^2)\). Reserve one fixed interior temperature to estimate the offset by (DT3).
Use the additional \(k=\lceil C_1L\rceil\) temperatures whose squared
Matsubara steps are the affine images in \(J\) of the Chebyshev zeros
\(\cos((2j-1)\pi/(2k))\), \(1\le j\le k\). If the reserved tag is
already present, reuse it. Choose the constant \(C_*\) in (CT3)
larger than \(C_1+1\), so all these curves are available. Thus the pressure alignment
and true first-mode transfer in (CT2) give
\(|H(h_j^2)|\le C\epsilon^\alpha\) at the sampled Chebyshev nodes,
with fixed \(\alpha>0\).

On a fixed Bernstein ellipse of parameter \(\varrho>1\) about
\(J\) entirely contained in \(\Re t>0\), the Stieltjes transform
\(H\) is analytic and bounded by a fixed constant. Expanding
\(H\) after the affine map and the substitution
\(z=(w+w^{-1})/2\), Cauchy's formula for the Laurent series
bounds the degree \(k-1\) Chebyshev truncation error on \(J\) by
\(C\varrho^{-k}\). The interpolation operator on the exact
Chebyshev zeros has sup norm from nodal error to the real interval
at most \(2k\): its coefficients in the Chebyshev basis are
normalized discrete cosine sums, each bounded by twice the greatest
nodal error, by orthogonality. Consequently the difference of
admissible transforms, on all of \(J\), is bounded by
\(2kC\epsilon^\alpha+(1+2k)C\varrho^{-k}\).
At \(k\asymp L\) this is a fixed positive power of \(\epsilon\).
The interval stability argument of Section 20 then gives
\(\mathcal R_m(\epsilon)\le C/L\).

\paragraph{Uniform lower bound against moving tags.}
Take any \(m\le L\) tags, including possibly coincident ones, and fix
\(P\ge 2\) to be chosen below. Impose zeros of the dielectric
difference at zero and at every distinct physical squared frequency
from these ladders up to \(h_0P\) in unsquared frequency.
There are at most \(mP\) positive nodes. Pad their union to exactly
\(Q=mP\) positive nodes by adding arbitrary distinct auxiliary
frequencies in \([h_0P/2,h_0P]\) not already in the set.
These auxiliaries are only extra zero constraints, not physical
observations. If \(w_j\) is the resulting \(j\)-th positive
frequency, \(w_j\ge h_0j/(2m)\): below \(h_0P/2\) there are no
auxiliaries and at most \(mw_j/h_0\) true nodes up to \(w_j\), and
above that threshold use \(j\le mP\). This bound depends on no
pairwise node spacings or arithmetic properties of the design.

Write \(t_0=0,t_j=w_j^2\) for \(1\le j\le Q\). With \(Q+3\)
equally spaced spectral atoms \(x_i\) in \([a,b]\), apply the
alternating-residue construction from Section 2 to
\[
 F(t)=\frac{\prod_{j=0}^{Q}(t-t_j)}
             {\prod_{i=0}^{Q+2}(t+x_i)}.
\]
Its signed residues alternate, sum to zero (decay \(t^{-2}\)),
and after positive normalization give two spectra of exactly equal
mass \(M\). The normalization \(S\), half the sum of absolute
residues before scaling, obeys
\[
 S^{-1}\ \le\
 \frac{2((b-a)/2)^{Q+2}}{a\prod_{j=1}^{Q}t_j}
 \ \le\ C\exp[-2Q\log P+C_0Q],                                \tag{CT4}
\]
since \(\prod_{j=1}^Qt_j\ge (h_0/(2m))^{2Q}(Q!)^2\) and
\(Q/m=P\). The signs alternate on the fixed equally spaced atoms,
so \(W_1\) and the bounded Lipschitz separation are at least \(c/Q\)
by the test of Section 4. All true controlled nodes, including static,
have exactly equal dielectric values; at all other physical tags
\(t>(h_0P)^2\), \(|F(t)|\le t^{-2}\).
Section 3's uniform physical pressure bound then bounds the
whole distance curve for each tag by the same constant times
\(\exp[-2Q\log P+C_0Q]\), taking identical zero shifts.
Here the majorant is chosen using \(h_0,h_1\) alone, and no sum
over the number of observed temperatures enters the uniform noise.
A common midpoint for all curves is allowed under the original
noise model when this bound is at most \(2\delta\).

Put \(R=L/m\ge1\) and choose
\(P=\lceil K(1+R/\log(2+R))\rceil\) for one sufficiently large
fixed \(K\). For \(R\ge1\),
\(\log(1+R/\log(2+R))/\log(2+R)\) has positive infimum
(by continuity and limit one at infinity).
It follows that \(2\log P-C_0\ge c_0\log(2+R)\) with fixed
\(c_0>0\) once \(K\) offsets \(C_0\). As
\(Q=mP\ge KL/\log(2+R)\), increasing \(K\) makes
\(2Q\log P-C_0Q\ge 2L\). Conversely
\(Q\le C_K L/\log(2+R)\) because \(\log(2+R)/R\) is bounded
on \(R\ge1\). The midpoint pair proves
\(c\log(2+R)/L\) for \(m\le L\). For \(m>L\) simply use the
continuous-rectangle lower bound (CT1), since additional observations
cannot hurt and \(\log(2+L/m)\) is then bounded. This proves (CT3)
without any assumption of minimum gaps or well-distributed actual
tags in the lower bound. It is a count of complete distance curves,
not of individual pressure samples.
\section{One distance suffices for noisy consistency if temperature is swept}
All preceding temperature designs observe complete distance curves.
Here the data are different: fix one nominal distance and observe only
the pressure there for every \(h\) in a fixed compact nontrivial
positive temperature-step interval \(I\). The true distance \(d\),
absorbing the unknown offset into the nominal value, lies in a fixed
compact positive interval. The reference and allowed positive spectral
measures are exactly as before, constant across temperature. No distance
derivative, second distance or direct measurement of a dielectric
value is supplied. The error is uniformly bounded by \(\delta\) on \(I\).

There is joint exact identification of the true distance and spectrum.
For the same noise units as before, put \(L=\log(1/\epsilon)\),
\(\epsilon=\delta/P_0\). There are fixed constants \(c,C>0\) and
\(\beta>0\) (depending on the physical inputs and windows) such that
one can attain the uniform bounds
\[
       |\widehat d-d|\le C e^{-c L^\beta},\qquad
       W_1(\widehat\mu,\mu)\le C L^{-\beta}.                    \tag{OT1}
\]
The spectral assertion also holds in bounded Lipschitz distance and in
oscillator frequency instead of its square. These are upper bounds,
not optimal exponents. In particular the single-distance record does
not have a locally uniform \(O(\delta)\) distance bound near an
interior positive-density spectrum. Thus distance variation is not
required for consistent recovery in this model, though dispensing
with it does not yield a linear calibration guarantee.

\paragraph{The actual thermal sum and continuation in temperature.}
Divide the signed pressure by its known negative temperature
prefactor \(-k_BT/\pi\). The resulting positive attraction is
\[
 S(h)=C_0+\sum_{n\ge1}G(nh),\qquad
 G(w)=\int_{w/c_{\rm light}}^\infty q^2
 \sum_p\frac{u_p(w,q)e^{-2dq}}{1-u_p(w,q)e^{-2dq}}\,dq,          \tag{OT2}
\]
where \(C_0\) is the full static contribution and \(u_p\) is
the exact Fresnel product. \(C_0\) does not depend on \(h\).
Dividing the observed difference by the prefactor changes its bound
by at most a fixed constant on \(I\). A modified M\"obius inverse
for physical sums of this form was used by Chen for other inverse
problems (\href{https://doi.org/10.1103/PhysRevLett.64.1193}{Phys.
Rev. Lett. 64, 1193 (1990)}); here it is applied to the actual
imaginary-frequency Lifshitz integrals including all reflections.

There is a common sector
\(\Omega=a_*+\{re^{i\phi}:r>0,\ |\phi|<\theta\}\), where
\(0<a_*<\inf I\) and \(0<\theta<\pi/4\), in which \(S\) is
holomorphic and uniformly bounded over the admissible physical class.
In the dynamic terms set \(q=nh/c_{\rm light}+u\), \(u\ge0\).
For large \(|nh|\) in that sector the two susceptibilities are
\(O(|nh|^{-2})\): the real part of \((nh)^2\) is comparable to
\(|nh|^2\) and the oscillator supports are fixed and positive.
Also \(|nh/(c_{\rm light}q)|\le1\) since \(u\ge0\). In the
reflection formulas expressed using
\(v=\sqrt{1+(E-1)(nh/(c_{\rm light}q))^2}\), the two
reflection factors are \(O(|nh|^{-2})\), holomorphic near
\(v=1,E=1\), and the cavity denominators are bounded away from
zero. The integrals summed over these \(n\) are bounded by
polynomials times \(e^{-2d_{\min}n\Re h/c_{\rm light}}\);
\(d_{\min}>0\) is the minimum true distance. For the bounded
\(|nh|\) terms, there are only finitely many \(n\) since
\(\Re h>a_*\). On any bounded \(u\) interval, choose \(\theta\)
small by compactness: for real \(nh\) all square-root,
reflection and cavity denominators are strictly separated from
zero, uniformly in \(E,F,d\) on their physical compact sets.
The Stieltjes formulas give uniform continuity when varying \(nh\)
into this smaller sector. At large \(u\) in this bounded-frequency
part, the square root in \(v\) is uniformly near one, the Fresnel
denominators stay positive up to small complex perturbations, and
\(e^{-2d\Re q}\) is uniformly small. These estimates justify both
the stated holomorphy and the uniform bound. For real \(w\) bounded
away from zero we also have \(G(w)=O(e^{-c_0 w})\) for some \(c_0>0\).

Fix a closed interval \(I'\) inside \(I\) and choose \(h_2>\sup I\)
fixed. For any two admissible records within \(2\delta\) on \(I\),
apply the half-plane slit argument of (10) after mapping
\(h\mapsto(h-a_*)^p\) with \(p=\pi/(2\theta)\). On the positive
real axis to the right of \(I\), the slit harmonic lower bound
from the fixed image of \(I'\) is at least \(c_1(1+h)^{-p}\):
in the half-plane slit potential the logarithmic ratio has
order \(1/\zeta\) as real \(\zeta\to+\infty\), and on the
remaining compact range it has a positive minimum.
It follows that for \(U=L^{1/(p+1)}\) and \(L\) sufficiently large,
\[
 \sup_{h\in[h_2,U]}|\Delta S(h)|\le C e^{-c_2 U}.
\]
Each true thermal tail at \(h=U\) is \(O(e^{-c_0 U})\), so the
same type of bound holds for the difference \(\Delta C_0\).
Absolute convergence and the divisor sum identity give
\[
 \Delta G(w)=\sum_{m\ge1}\mathfrak m(m)
                    [\Delta S(mw)-\Delta C_0],\quad w\ge h_2,             \tag{OT3}
\]
where \(\mathfrak m\) is the integer M\"obius function. Indeed
\(\sum_{k\ge1}\sum_{m\mid k}|G(kw)|<\infty\) by exponential
decay, so the coefficient of \(G(kw)\) is \(1\) for \(k=1\)
and zero otherwise. In (OT3) use the continuation bound and
\(|\mathfrak m|\le1\) when \(mw\le U\). For \(mw>U\) use
the actual exponential thermal tails, not any unobserved data
bound. Uniformly for \(w\in[h_2,U]\) this gives
\[
                   |\Delta G(w)|\le C e^{-b U},\qquad b>0.              \tag{OT4}
\]

\paragraph{Extracting the distance without model bias at high frequency.}
Put \(y=w^{-1}\), so \(q=w/c_{\rm light}+u\). In the single
reflection contribution, after factoring out \(w^{-2}e^{-2dw/c_{\rm light}}\),
the integrand is \(e^{-2du}K(y,u)\), where
\[
 K(y,u)=c_{\rm light}^{-2}(1+c_{\rm light}uy)^2
      \sum_p \frac{r_p(E,y,u)}{y^2}\frac{r_p(F,y,u)}{y^2}.
\]
Here the scalar permittivity takes the form
\(E=1+y^2\int (1+xy^2)^{-1}d\mu(x)\), and the angular
variable in the reflection formulas is
\((1+c_{\rm light}uy)^{-2}\). The two quotients extend
holomorphically across \(y=0\) for each \(u\). For
\(|y|\le r_*/(1+u)\), with a sufficiently small fixed \(r_*>0\),
\(K\) is holomorphic and bounded uniformly across the physical
class, by the same analytic reflection formulas and direct
quotient cancellation. At zero the two quotients for the unknown
plate are respectively \(-M/4\) and \(M/4\), and those for the
known plate replace \(M\) by \(M_f\). Thus
\(K(0,u)=MM_f/(8c_{\rm light}^2)>0\) independent of \(u\).
For small positive \(y\) and arbitrary \(u\ge0\) we also have
\(|K(y,u)|\le C(1+uy)^2\), because the angular variable lies
in \([0,1]\) and the divided reflection factors remain bounded.

Choose a small fixed \(\kappa>0\) with \(2\kappa<1\) and
\(4d_{\max}\kappa/c_{\rm light}<b/2\). Use
\(w\in[\kappa U,2\kappa U]\) in (OT4).
Truncate the \(u\)-integral defining the single-reflection
amplitude at \(A U\), for a positive fixed \(A\) chosen small
enough that \(|z|\le 2/\kappa\), \(0\le u\le AU\), implies
\(|z/U|\le r_*/[2(1+u)]\) for large \(U\). Write
\[
 F_U(z)=\int_0^{AU} e^{-2du}K(z/U,u)\,du .
\]
It is holomorphic on that fixed disk. Cauchy's bound on
the \(y\)-disk gives
\(|K(z/U,u)-K(0,u)|\le C |z|(1+u)/U\). Hence \(F_U(z)\)
is within \(C/U\) of \(F_U(0)\), and \(F_U(0)\) has a uniform
positive lower bound for large \(U\). Its principal logarithm
is bounded and holomorphic. On the real high-frequency band,
the omitted \(u\)-tail is exponentially small in \(U\) by the
bound on positive \(y\), after removing the common
\(w^{-2}e^{-2dw/c_{\rm light}}\) factor. The higher cavity powers
have the same property: the extra factor \(u_pe^{-2dq}\)
is uniformly exponentially small at \(q\ge w/c_{\rm light}\),
and summing their geometric series is valid there.
Consequently the exact physical kernel equals
\(w^{-2}e^{-2dw/c_{\rm light}}
[F_U(U/w)+O(e^{-c_3U})]\) on this real band.

Since \(G(w)\) is uniformly bounded below there by a positive
constant times \(w^{-2}e^{-2d_{\max} w/c_{\rm light}}\),
(OT4) and the choice of \(\kappa\) imply a difference of the
real logarithms of at most \(Ce^{-c_4 U}\). With \(z=U/w\),
consider the holomorphic difference between the two candidate
functions
\[
                      -2d/c_{\rm light}+(z/U)\log F_U(z).
\]
It is bounded on the fixed disk and is \(O(e^{-c_5U})\) on the
real interval \([1/(2\kappa),1/\kappa]\), by the full physical
kernel estimate just proved. Apply the two-constants theorem
to the disk slit by a closed subinterval strictly inside this
real interval. The harmonic measure of either face, taken
together at \(z=0\), is a fixed positive number (for example
by the positive disk Green potential averaged over the
subinterval, normalized by its bounded maximum there).
Evaluation at zero gives \(|\Delta d|\le C e^{-c_6 U}\).
This second continuation is on a \emph{fixed} rescaled disk of
a bounded amplitude. It does not rely on using the leading
large-\(w\) expansion as exact data or on summing a divergent
expansion in inverse frequency.

\paragraph{The spectrum and the obstruction to linear ranging.}
On an arbitrary fixed nontrivial interval of \(w>h_2\), (OT4)
bounds the difference of two candidates' physical kernels.
Align their distances using the last estimate and the uniform
distance derivative bound there. At each such \(w\) the
aligned \(G(w)\) has derivative with respect to the scalar
unknown dielectric value strictly positive and uniformly
bounded below on the compact physical sets. Indeed the TE
reflection and its derivative in that value are both negative
for positive \(w\); the TM reflection and its derivative are
both positive. The nonzero dielectric reference has those same
reflection signs. Their products in the differentiated cavity
integral are nonnegative and strictly positive at the normal
incidence endpoint, hence on an interval of positive radial
length. Compactness makes the integrated lower bound uniform.
Thus \(\Delta E(w^2)=O(e^{-c_7U})\) on a fixed positive interval.
The interval Stieltjes estimate of Section 20 gives
\(W_1\le C/U\) for every compatible pair. Choose any feasible
pair: the distance and spectrum bounds give (OT1) with
\(\beta=1/(p+1)\). At exact agreement both bounds can be applied
for arbitrarily small \(\epsilon\), yielding exact identification.

For clarity, the non-Lipschitz assertion is separate from these
upper bounds. At one fixed true distance and at a baseline
spectrum with density bounded below on \([a,b]\), call the
derivatives of the normalized pressure with respect to the
individual dielectric arguments \(A_n(h)\), including the
static weight, and call its distance derivative \(B(h)\).
The spectrum derivative in a smooth mass-zero direction \(v\)
uses the kernel \(\sum_{n\ge0}A_n(h)/(x+(nh)^2)\).
If a signed measure \(\lambda\) on \(I\) annihilates all these
directions, the Stieltjes transform of
\(\sum_{n\ge0}(h\mapsto(nh)^2)_*(A_n\lambda)\) is constant
on \((a,b)\), thus zero by continuation and decay at infinity.
The measure vanishes by Stieltjes uniqueness. Push instead to
\(nh\); below \(2\inf I\) this forces \(A_1\lambda=0\).
Induct on half-open doubling bands starting at \(\inf I\):
in each band all terms \(n\ge2\) come from a preceding band,
and the static atom is separate. Since \(A_1>0\),
\(\lambda=0\). Hahn--Banach implies that the spectrum derivative
range is dense in the continuous records, in particular
contains \(-B\) in its closure. Approximate \(-B\) uniformly
to \(1/j\) by a fixed smooth mass-zero direction for each \(j\).
Take a positive displacement \(s_j\downarrow0\) small enough
for positivity and for its joint pressure remainder to be at
most \(s_j/j\). The two exact pressure records then differ
by at most \(2s_j/j\), with offset difference \(s_j\);
their midpoint disproves a locally uniform \(O(\delta)\) bound.
The argument uses an interior allowed distance. It supplies no
matching lower scale in (OT1). Material responses changing with
temperature, errors in the temperature tags, and finite temperature
sampling of this single-distance design are not included.
\section{Finite scalar temperature sampling at one unknown distance}
Section 22 uses an entire temperature curve at one distance. Here
each tag gives only one scalar pressure value, and there are \(m\)
predetermined real temperature tags in the fixed window \(I\).
The distance, positive spectrum, fixed mass, reference plate and
deterministic uniform absolute pressure error are otherwise
unchanged. Put \(N=\min\{m,L\}\), \(L=\log(1/\epsilon)\) with the
same fixed pressure unit, and take \(N=m\) at exact data. There is
a fixed real subinterval of \(I\) and a Chebyshev tag design on it
for which a \emph{single} jointly feasible estimator has
\[
     W_1(\widehat\mu,\mu)\le C N^{-1/2},
     \qquad |\widehat d-d|\le C\exp(-c\sqrt{N}).                 \tag{FS1}
\]
As before the spectral upper also bounds the bounded Lipschitz
error, either in squared or ordinary oscillator frequency.
For every predetermined scalar design the spectral minimax risk
is at least
\[
                      c\max\{m^{-1},L^{-1}\},                 \tag{FS2}
\]
with the second term omitted at exact data. Neither spectral
rate is asserted sharp, and (FS2) is not a distance lower bound.
The two coordinates estimated in (FS1) use the same finite
observed record, not a separate distance scan. 

\paragraph{A translated high-temperature half-plane.}
Use the exact \(G\) and \(S\) of (OT2), with \(c_{\rm light}\)
the speed of light. For complex \(w\) with \(\Re w>H\) for a
large fixed \(H\), parametrize the actual radial formula by
\(q=w/c_{\rm light}+u\), \(0\le u<\infty\).
Then \(|q|\ge |w|/c_{\rm light}\), \(\Re q=\Re w/c_{\rm light}+u\),
and \(|w^2+x|\ge |w|^2-b\), with the analogous bound for
the fixed reference band. These estimates use \emph{no}
restriction on \(\Im w\). Both dielectric contrasts are
\(O(|w|^{-2})\). In the exact Fresnel expressions, with
\(v=(w/(c_{\rm light}q))^2\) and
\(p=\sqrt{1+(E-1)v}\) on the branch near one,
\[
       r_{\rm TE}=-\frac{(E-1)v}{(1+p)^2},\qquad
       r_{\rm TM}=\frac{(E-1)(E+1-v)}{(E+p)^2}.
\]
Thus both roots and denominators are controlled, each
reflection is \(O(|w|^{-2})\), and after increasing \(H\)
the complete cavity denominator has magnitude at least \(1/2\).
The resulting complex integrand is bounded by
\[
 C(|w|+u)^2|w|^{-4}\exp[-2d_-(\Re w/c_{\rm light}+u)] .
\]
Holomorphic parameter integration on the horizontal
endpoint-parametrized contour agrees with the physical radial
formula on positive real \(w>H\). No contour is moved across
a dielectric pole. The normally convergent sum at \(w=nh\)
therefore defines the paired physical analytic continuations
of \(S\) as bounded holomorphic functions on \(\Re h>H\).
The static term is the same constant in \(h\) as in (OT2).
For the connecting bounded real segment from the data to a
fixed short interval \(J_H\subset(H+1,H+3)\), use a thin
uniform complex neighborhood: the large \(n\) part is already
covered by the high-\(\Re w\) bounds; for the finitely many
remaining \(n\) the real Fresnel and cavity margins at bounded
radial \(u\) persist in a sufficiently small fixed neighborhood,
uniformly over the compact dielectric ranges and \(d\).
At large \(u\), \(|v|\) is uniformly small, and the cavity
repetitions have exponential radial decay there as well. This
gives bounded holomorphy on one thin rectangle containing the
two intervals in its interior. Both definitions agree on
the overlap by the same radial parametrization.

\paragraph{Scalar tags and the two continuation steps.}
Choose a fixed real closed interval \(J\) strictly inside \(I\)
with a fixed Bernstein ellipse inside that rectangle.
Sample \(k=\lfloor N\rfloor\) affine Chebyshev zeros on \(J\),
and disregard additional tags. On the interval the normalized
observations have error at most \(C\epsilon\). The Chebyshev
interpolation norm from nodal values to the real interval
is at most \(2k\) by discrete cosine orthogonality, while
a bounded function on the ellipse has degree \(k-1\)
Chebyshev truncation error at most \(C\rho^{-k}\) for some
fixed \(\rho>1\). For any compatible pair of spectra and
distances this yields
\[
 \|\Delta S\|_J\le C[k\epsilon+(1+2k)\rho^{-k}]
                  \le C e^{-aN}.
\]
The two-constants principle on the fixed connecting rectangle,
slit by a closed interior subinterval of \(J\), propagates
this to \(J_H\) with a fixed positive power, because the
slit harmonic measure has a positive minimum on \(J_H\).
Equivalently use the positive rectangle Green potential
averaged over the slit; its normalized maximum on the slit
is one, and its minimum on \(J_H\) is positive. There is no
complex-frequency data or extrapolated noisy pressure in this step.

On the high half-plane the Green potential of the slit \(J_H\)
is the average of
\(\log|(z+t-2H)/(z-t)|\) over \(t\in J_H\).
On the positive real ray above the slit, its normalized value
is at least \(c/(1+h)\), by writing the ratio as
\(1+2(t-H)/(h-t)\). The maximum principle therefore gives
\(|\Delta S(h)|\le C\exp[-a'N/(1+h)]\) there. This improvement
over a powered narrow sector is what yields the exponent
in (FS1). Set \(U=\sqrt N\). The true real thermal tail at \(U\)
allows subtracting the static term with error \(Ce^{-cU}\).
Truncate the exact M\"obius inversion (OT3) at \(mw\le U\);
inside use the propagated discrepancy, and outside bound the
\emph{true} tails from (OT2) by \(Ce^{-c mw}\).
It follows that (OT4) holds with this \(U\).
The rescaled analytic amplitude cutoff of Section 22 now
applies without weakening its exponent: on a fixed small
fraction of the \(U\)-band, the cavity tails and the omitted
radial amplitude are exponentially small, the cutoff
amplitude is uniformly separated from zero on the fixed
rescaled reciprocal-frequency disk, and value at its zero
is exactly \(-2d/c_{\rm light}\) after the logarithmic
transformation. This gives the distance estimate \(Ce^{-cU}\)
without fitting the slope of a leading asymptotic. Align the
two candidates thereupon at one distance and use the positive
derivative in the scalar dielectric on a \emph{fixed} real
frequency interval as in Section 22. The interval Stieltjes
argument of Section 20 gives \(W_1\le C/U\).
Taking one member of the nonempty joint feasible set gives (FS1).

\paragraph{An exact alias at any predetermined scalar tags.}
Fix the same allowed distance for both hypotheses.
Take \(K=m+2\) mutually separated small smooth unit-mass bumps
\(\psi_i\) inside the original oscillator band with minimum
gap \(c/K\). On the antipodal sphere
\(\{\sum v_i=0,\ \sum|v_i|=1\}\subset\mathbb R^K\), of
dimension \(m\), use
\[
 d\mu_v=\left[\frac{M}{2(b-a)}+
                    M\sum_i (v_i)_+\psi_i(x)\right]dx .
\]
Every spectrum is strictly positive and has mass \(M\).
The vector of \emph{actual} \(m\) pressures, including the
static term and both complete TE and TM factors, is a continuous
map from this sphere to \(\mathbb R^m\), by dominated convergence
in the radial and thermal sums on the fixed physical windows.
Borsuk--Ulam gives a pair \(v,-v\) with identical data.
Their signed excess positive and negative masses are each
\(M/2\) on disjoint groups of separated bump supports, so
a distance-to-negative-support test gives \(c/K\) separation
in \(W_1\). Centering and rescaling the test on the fixed band
gives the same order in bounded Lipschitz distance, and the
positive square-root change of variables preserves the order.
Both spectra share the same actual mass and true distance;
no surrogate dielectric constraints or linearized pressures
were used. This proves the scalar-data term of (FS2).
The \(c/L\) term follows from Section 20's true moment-matched
pair at equal distance, whose pressure discrepancy is uniformly
small even on the entire thermal rectangle. These are separate
obstructions, not an assertion of joint optimality. Positive
temperature-tag errors and temperature-dependent material response
remain outside this model.

\paragraph{Exact distance ambiguity for a fixed design.}
Assume the allowed distance interval has interior. Merge repeated tags
and choose an interior distance and a positive constant baseline
density. The derivative of the finite pressure map in smooth
mass-zero density directions is onto. If a row combination were
zero, the Stieltjes transform of
\(\sum_{j,n}c_j A_{jn}\delta_{(nh_j)^2}\) would be constant on
\((a,b)\). Here \(A_{jn}\) is the pressure derivative with respect
to the dielectric value at \(nh_j\), including the physical weights.
The real secant majorant gives finite total variation. Holomorphy
and decay make the constant zero, and Stieltjes uniqueness then
makes the measure zero. At the first positive frequency of the
least distinct tag, no larger tag contributes and
\(A_{j1}\ne0\) by the strict Fresnel derivative, forcing \(c_j=0\).
Peel off the tags in ascending order to obtain all \(c_j=0\).

Choose finitely many smooth mass-zero directions with invertible
pressure derivative. The same summable majorants ensure continuous
differentiability in their finite density parameters and distance
on a positive neighborhood. The implicit function theorem compensates
a sufficiently small distance change by changing those parameters,
keeping all exact tag pressures. Positivity follows from the
positive baseline and sufficiently small moves. Thus each fixed
finite design also has true-distance aliases, without a uniform
bound on the indistinguishable shift across different designs.
\section{Finite-budget adaptive scalar queries cannot remove distance risk}
\label{adaptive-scalar-gaps}
Here a scalar reading is the pressure at one selected temperature, at the
same unknown distance throughout. Keep the temperature-independent positive
oscillator class of Section 23, with known mass, nondegenerate compact
positive band, nontransparent positive oscillator reference, and compact
positive temperature and distance intervals of nonzero length. In this
section the readings are exact. The next tag may be any measurable function
of the preceding data and an independent private random seed.

\paragraph{Theorem.}
For every fixed \(m\ge1\) there are interior distances \(d_0,d_1\) with
\(\Delta=d_1-d_0>0\), one probability law on smooth strictly positive
equal-mass spectra, and \(\omega>0\), all independent of the strategy,
such that at these two distances the induced record laws (including the
seed) have a common submeasure of mass \(\omega\) for every strategy using
at most \(m\) readings. In particular the minimax expected absolute error
is at least \(\Delta\omega/2\), and the worst-case probability of error
at least \(\Delta/2\) is at least \(\omega/2\). Independently, for every
predetermined \(m\)-tuple a pair of legal spectra at the same two
fixed distances gives exactly the same readings. The latter pair can
depend on the tuple, and need not work for every seed. No rate in \(m\)
is asserted.

\paragraph{The physical derivative and confluent rank.}
Write \(h=2\pi k_BT/\hbar\) and \(S=-\pi P/(k_BT)\); known \(h>0\) makes
this rescaling invertible. Set \(d_0\) to the midpoint of the distance
interval and use the constant baseline \(f_*=M/(b-a)\) on the band.
At this baseline the derivative in a density direction has kernel
\[
 K(h,x)=A_0/x+\sum_{n\ge1}\frac{A_n(h)}{x+n^2h^2}.
\]
The static coefficient \(A_0\) is the dielectric derivative of the
static TM term; \(A_n\) is the integrated dielectric derivative of the
full \(n\)-th TE and TM summands. For a radial variable \(q\ge nh/c\),
put \(v=(nh/(cq))^2\), \(p=\sqrt{1+(X-1)v}\) at dielectric value \(X\).
Then \(r'_{\rm TE}=-2p'/(1+p)^2\) and
\(r'_{\rm TM}=2(p-Xp')/(X+p)^2\), with \(p'=v/(2p)\).
The two signs are negative and positive, respectively, since
\(Xp'/p\le 1/2\). The reference reflections have the same respective
signs, so the derivatives of the reflection products are positive.
The full multiple-reflection denominator enters squared and is
positive. This gives \(A_1(h)>0\).

For completeness, the physical pressure is holomorphic on one
complex collar of the compact positive \(h\)-interval, jointly with
a small complex disk in \(d\) and small finite-dimensional complex
density perturbations about \(f_*\). Parametrize the positive modes
by \(q=nh/c+u\), \(u\ge0\); on a sufficiently small collar
\(\operatorname{Re}(dh)>0\), \(\operatorname{Re}d>0\), and
\(|nh/(cq)|\le1\). Uniformly for large \(n\) the contrasts are
\(O(n^{-2})\), by \(|(nh)^2+x|\ge |nh|^2-b\) (and the analogous
reference bound). The Fresnel roots are then near one, the full
reflection denominators are bounded away from zero, and the
integrands are bounded by \(C(n+u)^2 e^{-c_1 n-c_2u}\).
The same majorant controls dielectric derivatives by a small
independent dielectric disk and Cauchy's estimate. For the finitely
many other modes, real positive root and denominator margins persist
in the complex collar on bounded \(u\); on the radial tail the
roots are near one and the exponential again gives domination.
The static term is analytic near its baseline (its polylogarithm
argument is strictly between zero and one). These estimates also
give exponentially summable \(h\)-derivatives of \(A_n\) on a smaller
collar. The complex representation agrees with the physical real
integral by the positive radial parametrization.

For any tag multiset, the Hermite derivatives of \(K\) at its
distinct centers, of orders below the respective multiplicities,
are independent modulo constants on the oscillator band. A
combination that is constant there extends meromorphically in
\(x\), so all its principal parts vanish. At the least remaining
tag \(\tau\), the pole at \(-\tau^2\) comes only from its \(n=1\)
term after earlier centers are removed. For the highest remaining
derivative order \(r\) at this center its highest pole coefficient
is \((-1)^r r!(2\tau)^r A_1(\tau)\ne0\). Removing orders and
centers successively proves the claim, regardless of harmonic
coincidences farther down the ladders.

\paragraph{A single local family and common record cube.}
For an ordered prefix \(t=(t_1,\ldots,t_k)\) use the \(k\) Newton
prefix functionals
\[
 L_j^t Q=\frac1{2\pi i}\oint \frac{Q(\zeta)}
             {\prod_{i=1}^j(\zeta-t_i)}\,d\zeta,\qquad 1\le j\le k,
\]
on a fixed contour inside the collar. They are continuous in
\(t\), including repetitions, and are an invertible linear
re-expression of Hermite data: the Newton basis reads off their
coefficients on the unique interpolating polynomial of degree
less than \(k\). Thus the \(k\) derivative rows are independent
on smooth mass-zero directions. For each \(t\) choose \(k\) such
directions of full rank; their rank persists on a neighborhood.
Finite subcovers of the compact ordered tuple spaces for every
\(1\le k\le m\) give one finite-dimensional space \(V\) with full
rank at all prefixes. Enlarge to dimension \(N>m\) and use Euclidean
coordinates \(z\) for a fixed basis of real smooth directions in \(V\).
In a small chart the densities \(f_z\) have the original mass and
are strictly positive.

Let \(F_t^s(z)\) have coordinates \(L_j^t(S(h;f_z,d_0+s)-S_*(h))\),
where \(S_*\) is the one fixed baseline \((f_*,d_0)\) for both
hypotheses. These maps are consistent under prefix extension.
Let \(A_t=D_z F_t^0(0)\), and choose orthonormal rows \(B_t\) spanning
\(\ker A_t\). Write \(H_t^s(z)=(F_t^s(z),B_tz)\).
Compactness gives a uniform lower singular value \(\sigma>0\),
with \(\sigma\le1\), for \((A_t;B_t)\). On one ball \(B_R\) for
all \(k,t\) and small \(|s|\), the derivative of \(H_t^s\) differs
from \((A_t;B_t)\) by at most \(\sigma/4\). The difference estimate
along line segments proves injectivity and a uniform lower Lipschitz
bound for \(H_t^s\); the inverse function theorem gives a diffeomorphism
onto its open image and upper and positive lower determinant bounds.
Moreover its image of \(B_{R/4}\) contains the ball of radius
\(\sigma R/8\) centered at \((F_t^s(0),0)\): the iteration with the
inverse of \((A_t;B_t)\) is a \(1/4\)-contraction mapping the
closed inner ball to its interior for such targets.
Thus sufficiently small fixed \(\Delta>0\) works at both \(s=0\)
and \(s=\Delta\), because \(F_t^0(0)=0\) and \(F_t^\Delta(0)\to0\)
uniformly. In particular \(F_t^\Delta(z)=0\) is attainable for the
same two distances for every frozen tuple. Identical Hermite data
in this construction impose equality of all actual scalar values;
derivatives are not observations.

Choose one smooth prior density \(\pi\) supported inside \(B_R\)
and bounded below on the closed \(B_{R/4}\). Define an unnormalized
fiber measure \(M_t^s(y,dz)\) by integrating over \(w\in\mathbb R^{N-k}\):
with \(z=(H_t^s)^{-1}(y,w)\) the integrand is the mass
\(\pi(z)|\det DH_t^s(z)|^{-1}\delta_z\); take it to be zero
off the image. Its mass \(p_t^s(y)\) is the pushforward density by
ordinary change of variables. For each \(k\) the fiber measures are
weakly continuous in \((t,s,y)\): use locally continuous orthonormal
kernel frames, continuity of the inverse, and the compact support of
the prior strictly inside the chart to extend the integrand by zero.
Dominated convergence applies since \(w\) is bounded on this support.
Orthogonal changes of frame in \(w\) leave the entire measure
unchanged. This gives jointly measurable kernels. Take the prior
itself at the empty prefix, with \(p=1\).
There are \(\epsilon,\ell>0\) such that \(p_t^s(y)\ge\ell\) for
\(s=0,\Delta\) and \(y\in[-\epsilon,\epsilon]^k\), uniformly over
\(k\le m\) and \(t\). Indeed, choose \(\Delta,\epsilon\) small enough
that every such \(y\) together with \(w\) in a fixed positive-radius
ball lies in the inner image just proved. Integrate the positive lower
bound from the prior and the determinant upper bound on that ball.

\paragraph{Pointwise compatibility and adaptive record laws.}
If \(t'=(t,h)\) and \(V_1(z)\) is the last coordinate of \(F_{t'}^s\),
prefix consistency implies the identity of measures at each fixed \(y\),
\[
 M_t^s(y,dz)\,\delta_{V_1(z)}(dv)
     = M_{t'}^s((y,v),dz)\,dv .
\]
To prove the everywhere assertion, test on products of bounded
continuous functions of \(z\) and \(v\) and integrate in \(y\) against
a continuous compactly supported test. Both expressions coincide by
change of variables from the same prior. The two integrated-in-\(v\)
expressions are continuous functions of \(y\) by the preceding
construction: the support in \(v\) is bounded on the compact prior
support, and uniform determinant bounds give domination. Equality
almost everywhere therefore implies equality for each \(y\); the
continuous product tests determine the two finite measures. This is
why we can substitute a measurable choice \(h=h(y)\) without choosing
an exceptional set after seeing the data.

Condition on a seed and first consider exactly \(m\) distinct queries.
The acquisition-order Newton coefficients are a reversible triangular
transformation of the observed scalars given the tags, since each new
coefficient multiplies \(\prod_{i<j}(t_j-t_i)\ne0\) in the Newton
formula. The policy, and thus all tags, can be reconstructed from the
seed and past transformed values. By the pointwise identity, whenever a
prefix has positive density its posterior is \(M_t^s/p_t^s\) and the
next coefficient has density \(p_{t'}^s(y,v)/p_t^s(y)\). The identity
also supplies the updated posterior, so this follows inductively
for every prefix on the common cube. Equivalently the induction
uses the measures restricted to histories that have not left the
cube. The conditional densities telescope to \(p_{t_m}^s(y)\)
there, with \(t_m\) the tuple chosen along the history. For both
distances this dominates \(\ell\,dy\) on the same cube. Integrate
against the common seed law and transform back to the raw tagged
record: the resulting common submeasure has mass
\(\omega=\ell(2\epsilon)^m>0\).

With exact data, repeated tags can be simulated by supplying the
stored value, preserving all originals in the reconstructed record.
After an original stop, fill unused slots with fresh tags from a
fixed countable sequence in the interval, choosing the first unused
one and ignoring its readings in the reconstruction. These are
measurable operations and the strengthened experiment uses exactly
\(m\) distinct queries. Pushing the common submeasure to the
original record proves the result also for repeated tags and
variable stopping. On this common measure the two absolute losses
sum to at least \(\Delta\), and at least one of the errors is
\(\ge\Delta/2\). The worst deterministic physical input is at
least as hard as the prior average; a sampled spectrum is fixed
throughout the experiment, independent of the seed. This yields
the stated minimax bounds. There is no adaptive upper bound, rate
in \(m\), derivative-data statement, or instrument extrapolation.
\section{Separated finite lines admit stable finite scalar designs}
\label{stable-finite-line-temperature}

The obstruction in Section~\ref{adaptive-scalar-gaps} uses the
unrestricted oscillator class. Retain the same physical pressure,
known positive reference, one unknown true distance, compact positive
temperature and distance windows, and known mass \(M\). Fix an integer
\(K\ge1\), a spacing floor \(\Delta>0\), and a weight floor \(w_0>0\).
Now assume that
\[
 \mu=\sum_{i=1}^K m_i\delta_{x_i},\qquad
 a\le x_1<\cdots <x_K\le b,\quad
 x_{i+1}-x_i\ge\Delta,\quad m_i\ge w_0,\quad\sum_i m_i=M .
\]
The spacing constraint is vacuous for \(K=1\). Use the coordinates
\[\theta=(x_1,\ldots,x_K,m_1,\ldots,m_{K-1},d),\]
of ambient dimension \(r=2K\), with \(m_K\) given by the mass constraint.
The legal nonempty set \(\Theta\) is compact and convex in these
coordinates. Its boundary, including any saturated constraints,
lies in the open parameter region of distinct positive positions,
positive weights, and positive distance.

\paragraph{Theorem.}
For Lebesgue-almost every predetermined \((4K+1)\)-tuple \(t\)
of temperature tags in the specified interval, the actual scalar
pressure vector \(Q_t\) is bi-Lipschitz on \(\Theta\):
\[
 c_t\|\theta-\theta'\|_2\le
 \|Q_t(\theta)-Q_t(\theta')\|_\infty
 \le C_t\|\theta-\theta'\|_2,\qquad \theta,\theta'\in\Theta,
 \qquad 0<c_t\le C_t<\infty .
\]
The good tags are distinct except on a null set. The rank of the
sampled Jacobian is \(r\) even at the legal boundary. Given additive
error bounded by \(\delta\) per actual scalar, a minimum-residual
estimate on \(\Theta\) has joint parameter error at most \(2\delta/c_t\).
This includes the distance and the full weight vector, the latter
up to the fixed norm-equivalence factor for the eliminated weight.
The count is sufficient, not asserted optimal; no uniform
conditioning across all good designs or as the floors vanish is
asserted.

\paragraph{Injectivity and full-sweep immersion.}
Section 22 gives full-sweep exact injectivity on the larger oscillator
class. To obtain linear stability we prove a separate immersion
property. Work with the normalized attraction \(S\) and exact
positive-mode integrals used above. These functions are jointly
analytic near any compact positive temperature range and near
\(\Theta\) in its ambient coordinates. Indeed the collar
argument of Section~\ref{adaptive-scalar-gaps} applies with
the holomorphic contrast \(\sum_i m_i/(w^2+x_i)\), including the
analytic substitution for the last weight. On a compact neighborhood
with positive margins, its denominators and the reference
denominators stay nonzero on the finitely many bounded modes,
and it is \(O(|w|^{-2})\) uniformly on the high modes. The same
radial parametrization \(q=w/c+u\) preserves the summable
exponential majorant and controls derivatives on smaller collars.
Thus the real analytic identity theorem holds along the entire
positive temperature axis for a directional derivative of \(S\).

Let \((\dot x,\dot m,\dot d)\) be an ambient tangent with
\(\sum_i\dot m_i=0\). Its spectral derivative is
\[
 R(z)=\sum_i\left(\frac{\dot m_i}{z+x_i}
                -\frac{m_i\dot x_i}{(z+x_i)^2}\right).
\]
For real \(w\) large, \(R(w^2)=O(\|\dot\theta\|w^{-4})\) by the
mass constraint, whereas \(E(w^2)-1\ge M/(w^2+b)\).
The exact Fresnel factorizations, at fixed \(v=(w/cq)^2\in(0,1]\)
and \(p_X=\sqrt{1+(X-1)v}\), are
\[
 r_{\rm TE}(X)=-\frac{(X-1)v}{(1+p_X)^2},\qquad
 r_{\rm TM}(X)=\frac{(X-1)(X+1-v)}{(X+p_X)^2}.
\]
For \(1<X\le2\) the logarithmic derivative in \(X\) of each magnitude
is \(1/(X-1)+O(1)\), uniformly in \(v\), by these factorizations
and \(p_X'=v/(2p_X)\). Both derivatives are positive: for TE take
the magnitude, and for TM use \(Xp_X'/p_X\le1/2\).
No positive lower bound on the magnitude of TE at grazing incidence
is needed. Therefore \(R(w^2)r_\alpha'(E)/r_\alpha(E)\)
is \(O(\|\dot\theta\|w^{-2})\) uniformly in the whole radial range.

In the exact derivative of the dynamic mode the integrand for
polarization \(\alpha\) is
\[
 q^2\frac{u_\alpha e^{-2dq}}{(1-u_\alpha e^{-2dq})^2}
       \left[R(w^2)\frac{r_\alpha'(E)}{r_\alpha(E)}
                             -2q\dot d\right],
 \qquad q\ge w/c .
\]
Here \(u_\alpha\) is the product with the fixed reference; all factors
outside the bracket are positive. The lower integration endpoint
is fixed in this parameter derivative. For large \(w\) the derivative
is bounded after integration by
\(C\|\dot\theta\|(1+w^3)e^{-2d_- w/c}\), by integrating the polynomial
radial bound against the exponential. Consequently the full sum of
dynamic derivatives at \(w=nh\) tends to zero as \(h\to\infty\).

If the full-sweep derivative vanishes on the observed interval,
analyticity makes it vanish for every \(h>0\). The high-temperature
limit then gives a zero derivative of the static term, so the dynamic
sum vanishes identically on its own. If \(\dot d\ne0\), for sufficiently
large \(h\) the distance derivative dominates the \(O(w^{-2})\)
relative spectral term at every \(w=nh\) and \(q\ge w/c\). Both
polarizations and all positive modes have the same strict sign,
contradicting that zero sum. If \(\dot d=0\) and \(R\not\equiv0\),
the real rational function \(R\) has a constant nonzero sign on
the sufficiently large positive axis. The same positive coefficient
then makes every mode have that sign, again a contradiction.
Thus \(R\equiv0\). Its double poles at the distinct \(-x_i\)
give \(m_i\dot x_i=0\), and its simple poles give \(\dot m_i=0\).
This proves immersion for all ambient directions at every legal
point. Neither limit calculation represents a measured high-temperature
or derivative datum.

\paragraph{A finite embedding by genuine scalar evaluations.}
The generic \(2r+1\) size for analytic identification has a general
precedent in Sontag
(\href{https://arxiv.org/abs/math/0111135}{J.\ Nonlinear Sci.\
\textbf{12}, 553--583 (2002)}).
Here both secants and tangents must be controlled. For either family,
write its scalar function as \(g(v,h)\), with \(v\) in a subset
of a smooth manifold of dimension \(p\) and with smooth dependence
on ambient parameters. Each eligible \(g(v,\cdot)\) is analytic
and nonzero as a function. If \(N>p\), tuples satisfying
\(g(v,h_j)=0\) for every \(j\) for some eligible \(v\) form a
null set: separate the incidence points by the countable vectors
of finite root multiplicities \(k_j\). On each such stratum the
equations \(\partial_h^{k_j-1}g(v,h_j)=0\) have invertible
diagonal tag derivative with entries \(\partial_h^{k_j}g(v,h_j)\).
Near a point of that stratum its tags therefore lie on a smooth
graph over the \(p\) parameters. Second countability gives a
countable cover for each stratum; the images of these graphs in
tag space are null since \(p<N\), by local Lipschitzness on compact
coordinate boxes. The graphs describe only their own multiplicity
strata, not all nearby roots.

Apply this argument to differences of full-sweep records at distinct
pairs, exhausting by coordinate separation at least \(1/j\).
The parameter dimension is \(2r\) and no eligible function is
identically zero by injectivity. Next apply it to the directional
derivative at a parameter with a unit direction, using ordinary
sphere charts; this parameter dimension is \(2r-1\) and immersion
ensures nonzero functions. Their ambient smoothness at boundary
parameters holds by the analytic neighborhood proved above. With
\(N=2r+1\), discarding the two null exceptional sets and the
repeated-tag hyperplanes gives one fixed tuple with both global
injectivity and full Jacobian rank everywhere. The known nonzero
normalization at each selected temperature preserves both statements
in actual pressure units.

For that tuple, compactness of \(\Theta\) and the unit sphere gives
a positive minimum for \(\|DQ_t(\theta)\xi\|_\infty\) over unit
\(\xi\). Uniform continuity of \(DQ_t\) gives a remainder in the
first-order secant formula bounded by half this minimum times
\(\|\theta'-\theta\|_2\) for all sufficiently close pairs.
For pairs separated by a fixed positive amount, compactness and
injectivity bound the secant quotient from below. Bounded
derivatives give the upper Lipschitz inequality. A minimum-residual
fit is within \(\delta\) of the observed data and hence within
\(2\delta\) of the true sample vector. This completes the linear
error statement. It concerns pressure noise at exact tags,
not unknown temperature errors, arbitrary spectra, or practical
conditioning for a specified instrument.
\section{Finite spectra without spacing or weight floors}
\label{sec:colliding-lines}
Keep the physical setting of Sections 22 and 25, but assume only
that the positive oscillator measure has at most \(K\) lines
in the same band \([a,b]\) and known total mass \(M>0\).
Lines may coalesce, vanish, or have arbitrarily small weight.
We measure spectral error in \(W_1\), not by ordering or
identifying labels at a collision. The true separation \(d\)
lies in the same compact positive interval.

\textbf{Theorem.}
For Lebesgue-almost every predetermined tuple of \(4K+1\)
actual scalar temperature tags in the prescribed interval,
bounded deterministic error \(\delta\) per pressure permits
\[
 |\widehat d-d|\le C\delta,\qquad
 W_1(\widehat\mu,\mu)\le C\delta^{1/(2K-1)}.
\]
The constants need no separation or positive weight floor.
The spectral rate is sharp on this entire class: for every
small \(\delta\), one common gap and two valid \(K\)-line
spectra differing by at least \(c\delta^{1/(2K-1)}\) in
\(W_1\) admit the same bounded-error pressure record on the
\emph{whole} allowed temperature interval. In particular
changing finite temperature tags, even adaptively, cannot
improve this spectral worst-case exponent under that
deterministic noise model. A separate same-spectrum
construction makes the linear gap rate sharp if its
allowed interval has positive length.
These claims do not give \(4K+1\) as a minimal number or
transfer our constants across all admissible tag designs.
The \(W_1\) scale in oscillator frequency is equivalent
because the squared-frequency band is separated from zero.

\subsection{Compactification of physical pressure secants}
Represent each spectrum using \(K\) slots with nonnegative
weights summing to \(M\) and positions in \([a,b]\). Empty
slots and repeated positions are allowed. Use the monic
polynomial and companion numerator
\[
 Q_i(z)=\prod_{\ell=1}^K(z+x_{i\ell}),\qquad
 P_i(z)=\sum_{\ell=1}^K m_{i\ell}
                       \prod_{j\ne\ell}(z+x_{ij}).
\]
Then \(E_i(z)-1=P_i(z)/Q_i(z)\), and for two states
\[
 E_1-E_0=\frac{N}{Q_0Q_1},\qquad N=P_1Q_0-P_0Q_1,
 \qquad \deg N\le2K-2.
\]
We do not cancel factors: the leading term of degree \(2K-1\)
cancels by the common mass, even for empty slots.
For physically distinct pairs set
\[
 \rho^2=\|\operatorname{coeff}N\|_2^2+(d_1-d_0)^2,\qquad
 R=\frac{N/\rho}{Q_0Q_1},\quad \dot d=(d_1-d_0)/\rho.
\]
Thus \(\rho>0\), with a fixed Euclidean norm on coefficient
vectors of degree at most \(2K-2\).
The graph of \((N/\rho,\dot d,\rho)\) over the pairs of
padded parameters is bounded and semialgebraic.
Each spectral parameter and gap has ambient dimension
\(2K\) after eliminating one weight. The closure
\(\mathcal C\) of this graph is compact and semialgebraic of
dimension at most \(4K\); taking the closure of a semialgebraic
graph does not increase its dimension. Use a finite smooth
semialgebraic stratification of \(\mathcal C\).
The compact set includes all collision or weight-loss directions,
without presuming they are ordinary derivatives in ordered
line coordinates. At \(\rho=0\) the polynomial numerator
and gap direction still have combined norm one.
The common physical base spectrum and gap are well defined
there; the padding representations themselves need not agree.

Let \(S(E,d;h)\) denote the normalized attraction (OT2).
At every graph point the normalized difference extends as
\[
 {\mathfrak D}(v,h)
 =\int_0^1 D S(E_0+\tau\rho R,d_0+\tau\rho\dot d;h)
                                      [R,\dot d]\,d\tau .
 \tag{NC1}
\]
On nonzero secants this is exactly
\((S(E_1,d_1;h)-S(E_0,d_0;h))/\rho\).
On the closure the integrated point is either a convex mixture
of the two physical spectra and an admissible intermediate gap,
or the common base point. Neither extension requires modifying
the experimental data.

For use in incidence arguments, \({\mathfrak D}\) is smooth
in ambient graph coordinates and jointly locally analytic with
\(h>0\). Here are details controlling the actual pressure:
near any compact positive interval of \(h\), use the physical
substitution \(q=nh/c_{\rm light}+u,\ u\ge0\) of (OT2).
Rational denominators in the spectral variables stay nonzero:
their pole factors are \(w^2+x_{i\ell}\) for either slot list,
and slots are bounded in a positive band. At large \(|w|\)
in the resulting small complex sector
\(E_0-1=O(|w|^{-2})\) and \(R(w^2)=O(|w|^{-4})\)
with uniform constants on a small ambient neighborhood.
Thus for large modes the Fresnel denominators use the same
holomorphic square-root branch near one, and the cavity
integrals have a summable exponential majorant, as in Section 22.
The unbounded \(u\) tails in the finitely many low modes
are uniform too: the square-root arguments tend to one and
the propagation exponent tends to zero exponentially.
On the remaining bounded low-mode region, the real physical
Fresnel and cavity denominators are uniformly separated
from zero over the compact \((v,\tau)\) set, which admits
a smaller ambient complex collar. The static term is the
corresponding analytic function of \(E(0)\) and \(d\);
the squared-frequency band is positive. These observations
also control derivatives by shrinking the collar before
differentiating, and the finite integration in \(\tau\) preserves
analyticity. In particular no pressure continuation is performed
on noisy data in (NC1).

\subsection{No normalized direction is invisible over a sweep}
Every \(\rho>0\) graph point describes two distinct physical
states, so \({\mathfrak D}(v,\cdot)\not\equiv0\) by the exact
full-sweep result of Section 22. At \(\rho=0\) the same
assertion requires a separate argument. If the analytic
directional record vanished on the observation interval,
it would vanish for all \(h>0\).
The nonzero Matsubara terms and their derivatives tend to
zero exponentially as \(h\to\infty\), so the static derivative
must vanish first; the dynamic derivative sum is then
identically zero.

For large positive \(w\) the relative reflection
derivatives of both magnitudes, over the entire radial
range, obey the estimate of Section 25:
\(r'_\alpha(E)/r_\alpha(E)=1/(E-1)+O(1)\) and are positive
for each nonzero reflection magnitude.
The base spectrum has \(E(w^2)-1\ge M/(w^2+b)>0\);
the possible spectral direction \(R(w^2)=O(w^{-4})\)
therefore contributes at most \(Cw^{-2}\) to the bracket
in that section's exact dynamic derivative formula.
If \(\dot d\ne0\), the contribution \(-2q\dot d\) with
\(q\ge w/c_{\rm light}\) dominates it and has the same
strict sign throughout both polarization integrals and
every positive Matsubara mode once \(h\) is large.
The known nontransparent reference makes the positive
weight nonzero in the physical integral. If \(\dot d=0\),
the normalized numerator is nonzero; the real rational
function \(R\) has an eventually fixed nonzero sign for
positive \(w^2\). The magnitude derivatives and their
positive prefactors again force a nonzero dynamic sum.
This contradicts invisibility in either case. Repeated
poles, canceled factors and unused padding play no role
in the argument.

\subsection{Generic scalar tags and sharp rates}
Apply the root-multiplicity incidence argument of
Section 25 (compare
\href{https://arxiv.org/abs/math/0111135}{Sontag})
separately on each stratum of \(\mathcal C\).
For any \(v\), analyticity and the preceding nonvanishing
result imply that each root has finite multiplicity.
For a fixed multiplicity vector, the equations for the
last vanishing derivatives in the temperature variables
have invertible diagonal tag Jacobian. Locally the
incidences of that multiplicity lie over a smooth graph
from the stratum parameters into the tag space.
Countably many charts and multiplicity vectors suffice;
since the stratum dimension is at most \(4K\), these
graphs have null image in \(4K+1\) tag dimensions.
Hence for almost every fixed tuple none of the
\emph{limiting as well as actual} normalized secants
vanishes at every tag. Compactness of \(\mathcal C\)
gives a strictly positive lower bound on its maximum
absolute response at the chosen tags. Continuity also
gives an upper bound there. Multiplying by the known
temperature prefactors changes constants only.
For \(P_{\bf h}(\mu,d)\) the actual pressure vector, we
have proved
\[
 c_{\bf h}\rho\le
    \|P_{\bf h}(\mu_1,d_1)-P_{\bf h}(\mu_0,d_0)\|_\infty
       \le C_{\bf h}\rho .
 \tag{NC2}
\]

Write \(\Delta m_j=\int x^j\,d(\mu_1-\mu_0)(x)\).
Expansion of \(N/(Q_0Q_1)\) at positive infinity gives
\(\sum_{j\ge1}(-1)^j\Delta m_j z^{-j-1}\). The equal
mass removes \(j=0\); comparing the first \(2K-1\)
terms with the monic denominator gives a triangular
linear change between \((\Delta m_j)_{1\le j\le2K-1}\)
and \(\operatorname{coeff}N\). Its diagonal consists
of signs and both directions have uniformly bounded
coefficients since \(x_{ij}\in[a,b]\).
Minimum-residual fitting on the compact measure-and-gap
class therefore bounds both gap error and these moment
errors by \(C\delta\).

For the conversion from moments to \(W_1\), compare the
moment inequalities of
\href{https://arxiv.org/abs/1807.07237}{Wu and Yang}.
Here a short interpolation argument suffices. Extend an
anchored 1-Lipschitz test on \([a,b]\) and mollify at
scale \(s\in(0,1)\) to get uniform error \(O(s)\).
Derivatives of order \(j\ge1\) of the mollified test
are \(O(s^{1-j})\). Interpolate its values on the
distinct support union, containing at most \(2K\) nodes,
with a Newton polynomial. Each divided difference
of order \(j\) is bounded by the supremum of the
\(j\)-th derivative divided by \(j!\), independently
of node spacings. The monomial coefficients of the
polynomial are \(O(s^{-(2K-2)})\) on the fixed band,
and its integral against the signed difference is
bounded by \(C\delta s^{-(2K-2)}\); the constant term
cancels. The original test differs on the support
only by \(O(s)\). Taking \(s\asymp\delta^{1/(2K-1)}\)
and then the Lipschitz supremum proves the upper bound.
This also covers \(K=1\).

For the lower bound let \(n=2K-1\) and fix an interior
band point \(x_\circ\). Put masses proportional to
\(\binom{n}{j}\) at \(x_\circ+jh\), with the even and
odd \(j\)'s assigned to the two spectra respectively.
The common weight factor \(M/2^{n-1}\) gives the
same total mass and exactly \(K\) positive atoms
per spectrum, for all sufficiently small \(h>0\).
Their moments through degree \(n-1\) agree. More
precisely the Stieltjes difference is, up to sign and
the common weight factor,
\[
  \sum_{j=0}^n\frac{(-1)^j\binom nj}{z+x_\circ+jh}
       =\frac{n!h^n}{\prod_{j=0}^n(z+x_\circ+jh)} .
\]
Thus for a common true gap \(\rho=O(h^n)\) uniformly,
and continuity of the upper bound in (NC1) on the whole
temperature interval gives pressure discrepancy \(O(h^n)\)
there. On the other hand the two supports are separated
by at least \(h\), giving \(W_1\ge Mh\); all points
also lie in an interval of length \(nh\).
A small fixed multiple of \(\delta^{1/n}\) lets the
pointwise pressure midpoint serve as the same admissible
noisy record for both spectra. Finally a same-spectrum
shift of an interior gap by \(c\delta\) likewise admits
a common midpoint record by the smooth, bounded gap
derivative. This proves both worst-case lower orders
without assuming hidden temperature or gap scans.
\section{When is one extra resonance detectable?}
\label{sec:weak-resonance}
The Wasserstein error of Section 26 does not decide whether
a weak line can be distinguished from a spectrum with fewer
lines. Keep exactly its TE/TM pressure, reference, one unknown
true distance in the same compact positive window, scalar
temperature readings on the same interval \(I\), and known
total oscillator mass. For \(K\ge2\), let \(\mathcal M_j\)
be positive measures of mass \(M\) on \([a,b]\) with at most
\(j\) atoms. For a true spectrum with \(K\) distinct lines
define
\[
 \mathcal E(\mu)=
  \min_{Q\ {\rm monic},\ \deg Q=K-1}\int Q(x)^2\,d\mu(x).
 \tag{RD1}
\]
This quantity is not the mass of the weakest line alone.
Writing \(\mu=\sum_{i=1}^K w_i\delta_{x_i}\), it has the
explicit formula
\[
 \mathcal E(\mu)=
  \left(\sum_{i=1}^K
        \frac{1}{w_i\prod_{j\ne i}(x_i-x_j)^2}\right)^{-1}.
 \tag{RD2}
\]
Close strong lines as well as a weak isolated one contribute
to the decision.

For almost every fixed tuple of \(4K-1\) scalar temperature
tags \(\mathbf h\) in \(I\), the sup-norm distance from the
data of any such \((\mu,d)\) to the entire lower-count null obeys
\[
 c_{\mathbf h}\mathcal E(\mu)
 \ \le\ \inf_{\nu\in\mathcal M_{K-1},\ d'}
   \|P_{\mathbf h}(\mu,d)-P_{\mathbf h}(\nu,d')\|_\infty
 \ \le\ C\mathcal E(\mu).
 \tag{RD3}
\]
The infimum allows a different admissible true distance in
the alternative. The upper bound is realized up to its
constant by one positive physical spectrum at the \emph{same}
true distance; it holds on the entire temperature interval
\(I\), not only at the chosen tags. Consequently the order
of uniform absolute pressure error at which a given
resonance count becomes indistinguishable cannot be improved
by taking more temperatures or adapting them, within this
deterministic model. This addresses number detection, not
the accuracy of every estimated frequency. For a distinct
data model with Fourier samples and its own resolution limits
see \href{https://arxiv.org/abs/2211.13541}{Liu, He and Ammari}.

\paragraph{The distance lower bound uses the actual pressure.}
For this decision problem restrict the secant construction of
Section 26 to one spectrum in \(\mathcal M_K\) and the other
in \(\mathcal M_{K-1}\), including an unknown distance on
each side. Pad the latter to \(K\) slots with a fixed zero
weight and fixed node \(a\), rather than counting a free slot.
The graph closure of the normalized polynomial and distance
directions then has dimension at most
\(2K+2(K-1)=4K-2\). Every limiting direction still has
nonzero response on a full temperature sweep by the same
normalized-direction proof: its rational asymptotics and
nonzero joint normalization have not changed. The
root-multiplicity argument and compactness now give NC2 for
these cross-class pairs at almost every \(4K-1\)-tuple.
This argument does not give joint parameter recovery within
\(\mathcal M_K\) using this smaller design.

Put \(m=K-1\). Given \(\nu\in\mathcal M_m\), choose a monic
polynomial \(B\) of degree \(m\) vanishing on its support,
padding its list of roots anywhere in \([a,b]\) if needed.
The coefficients of \(B^2\) are uniformly bounded with
\(m,a,b\) fixed. Since the mass difference is zero, the
NC2 secant estimate in Section 26 and its moment conversion
give
\[
 \mathcal E(\mu)\le\int B^2\,d\mu
   =\int B^2\,d(\mu-\nu)
   \le C_{\mathbf h}\|P_{\mathbf h}(\mu,d)
                           -P_{\mathbf h}(\nu,d')\|_\infty.
\]
This invokes the compactified secants with the unknown gap
and different line counts; no noisy moment oracle or positive
weight or spacing floor is used in that inequality.

Lagrange interpolation gives the leading coefficient of any
polynomial of degree at most \(m\) as
\(\sum_iQ(x_i)/\prod_{j\ne i}(x_i-x_j)\).
The interpolation values are otherwise unconstrained.
Minimizing their weighted squared norm subject to this one
linear equation being equal to one proves (RD2) by
Cauchy--Schwarz, with equality in the weighted parallel
direction. One can equivalently use the smallest eigenvalue
of the \(K\)-by-\(K\) moment matrix
\(\big(\int x^{i+j}d\mu\big)_{0\le i,j\le m}\), up to
fixed constants. In one direction, the coefficient norm of
the minimizing monic polynomial is at least one. In the
other, Lagrange interpolation of any polynomial of degree
at most \(m\) bounds its coefficient norm by
\[
 C\sum_i\frac{|Q(x_i)|}{|\prod_{j\ne i}(x_i-x_j)|}
 \le C\left(\int Q^2,d\mu\right)^{1/2}\mathcal E(\mu)^{-1/2}.
\]
This gives a matrix diagnostic when the broader joint-fit
design of Section 26 is used. For the smaller cross-class
design the residual to the lower-count null suffices.

\paragraph{A physical lower-count alias via positive quadrature.}
The minimizer \(Q\) of (RD1) is orthogonal to polynomials
of degree below \(m\). Its \(m\) roots \(\xi_1,\ldots,\xi_m\)
are simple and inside the convex hull of the support.
For completeness, multiplying the linear factors at its
interior sign changes gives a polynomial of degree below
\(m\) if there are too few such changes, and its product
with \(Q\) has fixed sign on the support and is nonzero
at some atom. This contradicts orthogonality (there are
\(m+1\) distinct atoms). The Gaussian quadrature measure
\(\nu_Q\) on these roots matches all polynomial integrals
through degree \(2m-1\): divide the polynomial by \(Q\),
use orthogonality for the quotient term, and interpolate
the remainder on the roots. Its weight at a root is the
integral of the corresponding squared Lagrange basis
polynomial by exactness, hence strictly positive. Mass
is exactly preserved. These are the standard quadrature
identities, also described in
\href{https://dlmf.nist.gov/3.5#v}{NIST DLMF, Section 3.5}.

Here the full Stieltjes difference is especially simple.
For any \(s\ge0\), the quotient
\([1-Q(x)^2/Q(-s)^2]/(x+s)\) is a polynomial of degree
at most \(2m-1\) and coincides with \(1/(x+s)\) at
the quadrature nodes. Therefore the differences in the
actual dielectric arguments, including the static one, are
\[
 E_\mu(s)-E_{\nu_Q}(s)
 =\frac{1}{Q(-s)^2}\int\frac{Q(x)^2}{x+s}\,d\mu(x),
 \qquad
 \frac{\mathcal E(\mu)}{(b+s)^{2m+1}}
 \le E_\mu(s)-E_{\nu_Q}(s)
 \le\frac{\mathcal E(\mu)}{(a+s)^{2m+1}} .
 \tag{RD4}
\]
In particular the first nonzero moment difference, at
order \(2m\), is \(\mathcal E(\mu)\). The next one is
\(\int xQ(x)^2\,d\mu+2\mathcal E(\mu)\sum_j\xi_j\)
and has absolute value at most \((2m+1)b\mathcal E(\mu)\),
by expanding (RD4) at infinity. The uniform coefficient
conversion of Section 26 consequently bounds the
normalized-secant scale \(\rho\) by \(C\mathcal E(\mu)\)
at the same gap. The uniform upper bound of the exact
physical secant (NC1), now on the compact emph{whole}
temperature interval, gives the pressure upper bound
in (RD3). Equivalently the explicit bounds in (RD4)
control the static and all positive Matsubara arguments;
no finite truncation or independent thermal-mode errors
enter the construction.

\paragraph{Sharp uniform weak-line scale.}
For \(K\) lines with every weight at least \(w>0\)
and pairwise squared-frequency spacing at least \(\Delta>0\),
(RD2) gives \(\mathcal E\ge w\Delta^{2K-2}/K\).
Conversely, for small \(\Delta\) choose \(K\) equally spaced
nodes in the band, take one weight \(w\le M/(2K)\), and
divide the remaining mass equally among the other nodes.
Testing the monic polynomial that vanishes on the \(K-1\)
heavier nodes shows
\(\mathcal E\le C_K w\Delta^{2K-2}\).
The positive quadrature alias matches the model in all
other respects including the same actual separation.
Thus the worst-case pressure-noise threshold is of order
\(w\Delta^{2K-2}\), with constants independent of small
\(w,\Delta\). Below a sufficiently small constant multiple,
the residual distances to the two compact classes separate
the hypotheses with the fixed generic design. Above a
sufficiently large constant multiple, the two allowed
pressure curves have a single common midpoint record within
the respective deterministic allowances at every tag.
Returning that value at every queried tag makes both
histories identical, even for an adaptive or privately
randomized tag policy. The threshold does not assert that
\(4K-1\) is minimal, nor does it apply to arbitrary continuous
spectra, temperature-dependent materials, or statistical
shot-noise models.

\section{An unknown common linewidth: a sharp calibration boundary}
\label{sec:uniform-width}
The preceding count test treats each line as an atom. To
isolate linewidth uncertainty from pressure noise, now let
\(\mu\) be the positive measure of line \emph{centers}, of known
mass \(M\) and at most \(K\ge2\) atoms in a fixed compact
center band. The actual oscillator measure in the physical
TE/TM formula is
\[
 \mu^{[\sigma]}=\mu*U_\sigma,\qquad
 U_\sigma(dx)=\frac{\mathbf 1_{[-\sigma,\sigma]}(x)}{2\sigma}\,dx .
\]
The variable \(x\) is squared frequency, and all lines in a
sample share the same unknown halfwidth
\(0<\sigma_-\le\sigma\le\sigma_+\).
The center band and width interval are chosen so that the
broadened spectrum has support in a fixed compact positive
band. The reference, unknown true gap and scalar temperature
data are unchanged. Uniform broadening is a specified compact
line shape; it is not a Lorentzian or a general model of
material damping.

\paragraph{Calibration threshold.}
If
\[
                           \sigma_+/\sigma_-<K/(K-1),                 \tag{LW1}
\]
an exact complete temperature sweep at one unknown separation
determines the gap, linewidth and center measure jointly. Below
the same strict threshold, for almost every fixed design
of \(4K+3\) scalar temperature tags, gap, linewidth and the
first \(2K-1\) center moments are determined with error
\(O(\delta)\) under deterministic absolute pressure error
\(\delta\); the center Wasserstein error is
\(O(\delta^{1/(2K-1)})\). For count testing alone,
\(4K+1\) generic tags suffice and the instance-specific margin
\(\mathcal E(\mu)\) of Section 27, and hence the worst-case
\(w\Delta^{2K-2}\) scale, are unchanged up to fixed constants.
These constants are for a fixed strictly subcritical width
interval, not uniform as its ratio approaches the boundary.

At or above \(K/(K-1)\) there is an exact \(K\)-versus-\(K-1\)
alias provided the support allows the tiling specified below.
The two worlds have identical \emph{broadened} measures at
the same true gap. Even the complete pressure sweep cannot
break that alias. No minimal tag count is asserted.

\paragraph{A Fourier test of nonlinear uniqueness.}
The full-sweep result of Section 22 first identifies the true
gap and the broadened positive oscillator measure.
If two broadened measures agree, their Fourier transforms
satisfy \(\widehat\mu(t)\operatorname{sinc}(\sigma t)
=\widehat\nu(t)\operatorname{sinc}(\sigma' t)\), with
\(\operatorname{sinc}(z)=\sin(z)/z\) and its continuous value at
zero. For equal widths, division near zero and analyticity
identify the compactly supported center measure.

For different widths, call the larger \(\beta\) and smaller
\(\alpha\), and denote the smaller-width centers by \(\mu\).
At \(t=n\pi/\beta\), \(n\in\mathbb Z\setminus\{0\}\), the
larger sinc vanishes. If \(\beta/\alpha\) is irrational, this
would make every nonzero Fourier coefficient of the
pushforward of \(\mu\) to the circle of circumference
\(2\beta\) vanish. Fourier uniqueness of finite measures on a
circle would make that measure uniform, which is impossible
for positive mass supported on finitely many points.
If \(\beta/\alpha=p/q>1\) in lowest terms, these coefficients
must vanish unless \(p\) divides \(n\). Thus the circle
measure is invariant under rotation by \(2\beta/p\):
multiplication of its \(n\)-th coefficient by the
translation phase is the identity for each remaining \(n\).
Each atom belongs to a full orbit of \(p\) points, so the
narrower representation needs at least \(p\) centers.
The larger representation similarly needs at least \(q\).
Since \(p\le K\), any ambiguity requires
\(p/q\ge p/(p-1)\ge K/(K-1)\).

To realize equality take \(\alpha=\sigma_-\) and
\(\beta=K\alpha/(K-1)\), and a single interval of length
\(2K\alpha\) in the allowed positive band. Use \(K\)
consecutive intervals of length \(2\alpha\) with weights
\(M/K\) on one side, or \(K-1\) consecutive intervals of
length \(2\beta\) with weights \(M/(K-1)\) on the other.
The two tilings give exactly the same uniform measure
on the long interval. It suffices that the center band
contain an interval of length \(2(K-1)\alpha\) for their
centers, with both broadened spectra in the allowed band.
Use one common gap. This gives equality of the physical
data at all temperatures, not an approximate cancellation
of selected modes. If the allowed support is too small for
this construction, the necessity of the width ratio remains;
we do not assert sufficiency for every center-band geometry.

\paragraph{No invisible direction below the boundary.}
The proof of stability must also address coalescing centers
and infinitesimal changes of linewidth. Use the center
rational secants of Section 26. Retain the common-mass
normalization and augment its Euclidean scale \(\rho\) by
\((\sigma_1-\sigma_0)^2\) inside its squared norm. Denote
the normalized center rational part by \(R\), the normalized
width direction by \(\dot\sigma\), and the gap direction by
\(\dot d\). The compact semialgebraic graph of the padded
parameters and normalized directions now has dimension at
most \(4K+2\) for two at-most-\(K\) states, or \(4K\) in a
\(K\)-versus-\((K-1)\) comparison. In the latter, any unused
padding slot is fixed as in Section 27. With
\(\mu_\tau=(1-\tau)\mu_0+\tau\mu_1\) and linear interpolants
\(\sigma_\tau,d_\tau\), the actual broadened dielectric
direction in the exact secant integral is
\[
 \mathcal R_\tau(z)=
 \tfrac12\int_{-1}^1\!
 \left[R(z+\sigma_\tau v)
       +\dot\sigma\,v\,E_{\mu_\tau}'(z+\sigma_\tau v)\right]dv .
 \tag{LW2}
\]
This is the chain rule on a physical positive path. Repeated
poles and unused slots do not alter it.

The exact pressure secant extends continuously to the
compactified graph as in (NC1). Its local analyticity in the
temperature and smooth ambient dependence follow by the
same radial substitution and bounds: \(x+\sigma_\tau v\)
stays in a compact positive band, the broadened base
susceptibility is \(O(|z|^{-1})\) at infinity, and (LW2) is
uniformly \(O(|z|^{-2})\) in the relevant small complex
sector. Thus the high-mode and radial exponential majorants
and the finite-mode holomorphic collar from Section 26 still
apply, with differentiation after a uniform collar reduction.
A nonzero normalized secant cannot vanish identically in
temperature, by full-sweep uniqueness below (LW1).

For a limiting secant \(\rho=0\), consider the common base
\(\mu,\sigma,d\). If \(\dot d=0\), an identically zero
broadened dielectric direction would be the zero Stieltjes
transform of
\[
                         U_\sigma*\mathcal T+
                         \dot\sigma\,(\partial_\sigma U_\sigma)*\mu,
\]
where \(\mathcal T\) is the compactly supported center
distribution of finite order represented by \(R\).
Indeed partial fractions express \(R\) as Stieltjes
transforms of derivatives of point masses at the center
nodes; the uniform compact support gives a convergent
Laurent series at infinity. A zero Stieltjes transform
forces all moments of this distribution to vanish, hence
its entire Fourier transform to vanish. At any nonzero
\(t=n\pi/\sigma\) the first term has zero Fourier coefficient
and the second is
\[
                   \dot\sigma\,\frac{(-1)^n}{\sigma}\,\widehat\mu(t).
\]
One of these coefficients for \(1\le n\le K\) has modulus
at least \(M/K\): otherwise the \((K+1)\)-by-\((K+1)\)
circle Toeplitz Gram matrix, with diagonal \(M\), would be
strictly diagonally dominant despite having rank at most \(K\).
This forces \(\dot\sigma=0\). Multiplying by the remaining
sinc cannot annihilate a nonzero entire transform, so
\(\mathcal T=0\) and \(R=0\). This contradicts normalized
nonzero direction when also \(\dot d=0\).

To see that this is enough for the pressure response,
suppose a limiting tangent pressure sweep vanishes. Its
static derivative vanishes first by taking large positive
temperature, since the remaining terms are exponentially
small. For a nonzero gap direction its factor \(-2q\dot d\)
dominates each real high-frequency dynamic integrand, as in
Section 26: the dielectric direction (LW2) is \(O(w^{-4})\)
at imaginary frequency \(w\), while the physical base
susceptibility is bounded below by a positive constant times
\(w^{-2}\). If instead the gap direction is zero, a nonzero
broadened dielectric direction has an eventually fixed
strict sign on the positive axis by its convergent
nonzero Laurent series. The physical Fresnel derivatives
are positive in magnitude at those frequencies, and the
nontransparent reference gives a nonvanishing positive
weight. The full dynamic derivative therefore cannot
vanish in either case. This step uses the true two
polarizations and all reflections, not direct optical data.

\paragraph{Finite tags and count stability.}
The same root-multiplicity argument of Section 26 and
compactness now bound the pressure-vector distance above
and below by constants times \(\rho\), for generic tuples
of size \(4K+3\), or \(4K+1\) for the cross-class pairs.
The full-class bounds give the stated gap, width and moment
rates by minimum residual fitting and the unchanged
triangular center moment conversion. The Wasserstein upper
bound then follows from the same interpolation of
Lipschitz tests as before; no assignment of labels at a
collision is required.

For the cross-class lower bound integrate the squared
monic polynomial annihilating the fewer centers, as in
Section 27, and apply the center-moment comparison even
when both the gap and width change. For the upper bound
choose the same-width and same-gap positive quadrature
alias of the true \emph{center} spectrum.
The continuous upper pressure-secant bound from (LW2)
and the moment estimates of Section 27 give discrepancy at
most \(C\mathcal E(\mu)\) over all of \(I\).
Thus the adaptive lower bound under deterministic
pressure errors and the matching generic-design upper
bound for count detection are valid below the calibration
boundary. With a known positive width the dimension count
drops back to that of Section 27 and the same proof works
without a ratio condition. Nothing here identifies a
generic unknown line shape or claims practical conditioning
for a particular apparatus.

\section{What remains stable at linewidth ambiguity}
\label{sec:linewidth-clearance}
Section 28 gives an exact calibration boundary but no
pressure scale as that boundary is approached. Here the
effective, broadened oscillator spectrum is recovered
without choosing among equivalent center decompositions.
This provides a sharp pressure scale for distinguishing
line counts as the calibration interval approaches the
first exact ambiguity.

Keep the same physical setting and write \(f\) for the
density of the effective spectrum \(\mu*U_\sigma\).
All allowable widths are in a fixed compact interval with
a positive lower bound; its ratio is no longer restricted
by (LW1). For almost every fixed \(4K+3\)-tuple of scalar
temperature tags in \(I\), deterministic pressure error
\(\delta\) allows estimation of the actual gap with error
\(O(\delta)\), of \(\int\psi f\) with error \(O_\psi(\delta)\)
for fixed smooth tests, and of \(f(x)\,dx\) with Wasserstein
error \(O(\delta^{2/(4K-1)})\).
No claim of sharpness is made for this last exponent.
The functional constants are uniform for Fourier tests
with frequency in a fixed compact interval. These
conclusions hold even at distinct parameterizations of
one broadened density. For comparison of at most \(K\)
and at most \(K-1\) centers, the corresponding secant
bounds hold at almost every fixed \(4K+1\)-tuple.
We use a jump representation, as used for direct moment
problems in \href{https://arxiv.org/abs/0901.4665}{Batenkov};
here the data remain the physical thermal pressures.

\paragraph{Secants on effective spectra rather than center labels.}
The distributional derivative \(\gamma_f=D_x f\) is a
signed measure on at most \(2K\) endpoints. Its mass is
zero, and \(\int x\,d\gamma_f=-M\). If
\(\Delta\gamma=\gamma_{f_1}-\gamma_{f_0}\), its first two
moments both vanish. For a pair with endpoint slot count
\(P\) (\(P=4K\) for full recovery and \(P=4K-2\) across
the two count classes), let \(Q(z)\) be the monic product
over the endpoint slots, retaining cancellations and
padding unused slots by fixed endpoints if needed. Write
\[
 H(z)=\int\frac{d\Delta\gamma(x)}{z+x}=\frac{N(z)}{Q(z)},
 \qquad \deg N\le P-3 .
\]
Indeed \(H(z)=-\Delta E'(z)\), with sign by integration
by parts; its first potentially nonzero term is \(z^{-3}\).
Put
\[
 \rho^2=\|\operatorname{coeff}N\|_2^2+(d_1-d_0)^2,\quad
 R=H/\rho,\quad
 J(z)=\int_0^\infty R(z+v)\,dv,\quad \dot d=(d_1-d_0)/\rho .
\]
For nonzero \(\rho\), \(\Delta E=\rho J\). Zero scale means
the actual density and gap coincide, even if their center
representations differ.

Take the closure of the graph of the normalized numerator,
slots, gaps and scale, retaining the physical parameter
pairs. This is compact and semialgebraic: endpoint
functions and their signed weights are rational or
polynomial in the bounded center, width and weight
parameters, and the widths are bounded away from zero.
Its dimension is at most \(4K+2\) for the full class and
\(4K\) across the two count classes. The exact pressure
difference divided by \(\rho\) extends as
\[
 \int_0^1 D S(E_0+\tau\rho J,d_0+\tau\rho\dot d;h)
                                   [J,\dot d]\,d\tau ,
 \tag{EA1}
\]
with the known factor converting normalized attraction to
actual pressure unchanged. Interpolating here uses convex
mixtures of \emph{effective} spectra, which stay positive
with the same mass and support, not interpolated width
labels. The integral defining \(J\) is uniformly
holomorphic near the positive axis and \(O(|z|^{-2})\)
at large \(z\) in a small sector by the endpoint pole
locations. Thus (EA1) has the same analytic real
temperature dependence and local smooth collar as (NC1),
with dominated integration in \(v\), \(\tau\) and the
physical radial variables. More explicitly,
\(|R(z+v)|\le C(1+|z|+v)^{-3}\) in that sector, and the
Fresnel and cavity denominators, branches and high-mode
exponential majorants are covered by the support bounds
and the same argument of Section 26.

Every nonzero effective secant has a nonzero exact sweep
by Section 22, including above the calibration boundary.
At a limit of zero scale, \(\dot d\) and the normalized
numerator cannot both vanish. A nonzero \(R\) gives
nonzero \(J\) since \(J'=-R\). If a limiting pressure
direction vanished identically, its static derivative would
vanish by taking high temperature. In the remaining
dynamic sum, a nonzero \(\dot d\) has an eventually
strict sign from its leading \(-2q\dot d\) term, dominating
\(J(w^2)=O(w^{-4})\) relative to the physical
\(O(w^{-2})\) susceptibility. If \(\dot d=0\), the
nonzero \(J(w^2)\) has an eventually fixed strict sign,
by its convergent Laurent expansion at infinity.
The positive physical magnitude derivatives and the
nontransparent reference then prevent cancellation of the
true TE/TM sum. This argument does not need to distinguish
two labels for the same density even at the base point.

The root-multiplicity argument of Section 26 applied to
this compact graph proves
\[
 c_{\mathbf h}\rho
 \le \|P_{\mathbf h}(f_1,d_1)-P_{\mathbf h}(f_0,d_0)\|_\infty
 \le C_{\mathbf h}\rho                                                   \tag{EA2}
\]
for the generic tag numbers asserted above. All constants
can be held fixed on a width interval containing the
calibration boundary.

\paragraph{Stable functionals, including bounded Fourier frequencies.}
The Laurent expansion of \(N/Q\) gives, by the same
triangular coefficient conversion, the endpoint moment
differences up to order \(P-1\) bounded by \(C\rho\),
the first two already being zero. For a \(C^{P-2}\) test
\(\psi\) on the physical band, integrate by parts using a
primitive \(\Psi'=\psi\). Interpolate \(\Psi\) at the
distinct actual endpoints in the union. There are at most
\(P\) nodes, and its interpolating polynomial coefficients
are bounded by a constant times the \(C^{P-1}\) norm of
\(\Psi\), uniformly when nodes coalesce, by divided
differences on a bounded interval. Thus
\[
 \left|\int\psi(x)(f_1-f_0)(x)\,dx\right|
 =\left|\int\Psi\,d\Delta\gamma\right|
 \le C_\psi \rho .
\]
In particular \(C_\psi\) is uniformly bounded for
\(\psi(x)=e^{itx}\) and \(|t|\le T_*\) with any fixed
\(T_*<\infty\). This gives a stable inference from the
pressure data, not an additional Fourier measurement.

For an anchored Lipschitz test, extend its primitive with
Lipschitz first derivative to a neighborhood and smooth by
an even kernel of scale \(s\). The primitive incurs uniform
\(O(s^2)\) error because the first kernel moment is zero.
Its smooth derivatives of orders \(j\ge2\) are bounded by
\(C_j s^{2-j}\), using the bounded second derivative of
the primitive in the weak sense. Since the endpoints have
uniformly bounded total variation (\(\sigma_->0\)),
interpolating the smoothed primitive gives a net error
\(C(s^2+\rho s^{-(P-3)})\). Choose
\(s=\rho^{1/(P-1)}\). With \(P=4K\) and minimum residual
fitting over the compact effective class, (EA2) gives the
stated Wasserstein rate. Existence of a fit does not imply
a unique center decomposition.

\paragraph{Sharp loss as linewidth clearance vanishes.}
Fix \(\alpha_0>0\), let \(r_*=K/(K-1)\), and consider
the allowed interval
\[
                    [\,\alpha_0,\ \alpha_0(r_*-\varepsilon)\,],
 \qquad \varepsilon\downarrow0 .
\]
In the higher-count class require exactly \(K\) centers,
with fixed positive weight and spacing floors \(w,\Delta\).
The lower-count class permits at most \(K-1\) centers.
Assume the band and floors admit the equality tiling of
Section 28, for instance \(w\le M/K\) and
\(\Delta\le2\alpha_0\) with room for its centers.
For almost every fixed \(4K+1\) design, the minimum
pressure-vector distance across these two classes is
\[
                                \Theta(\varepsilon).
 \tag{EA3}
\]
In particular shrinking the clearance by a factor of two
shrinks the guaranteed worst-case pressure tolerance at
the same rate. The weight and spacing floors are fixed
here, not taken to zero simultaneously with \(\varepsilon\).

For the lower bound, all parameter pairs remain in the
compact classes for the closed calibration interval at
\(\varepsilon=0\). Every zero effective secant between the
count classes at that boundary uses narrower halfwidth
\(\alpha=\alpha_0\) for the \(K\)-center side and wider
halfwidth \(\beta=r_*\alpha_0\) for the \(K-1\)-center
side: the rational ratio and support bounds of Section 28
force equality in \(p\le K\), \(q\le p-1\).
The wider centers, pushed to the circle of circumference
\(2\alpha\), form exactly one orbit of size \(K-1\).
Indeed rotation invariance and positivity give at least
\(K-1\) distinct projected atoms, and no more than that
many are available. At
\(t=(K-1)\pi/\alpha\) their phases therefore agree, so
their center transform has modulus \(M\).

In a fixed neighborhood of the compact zero-secant set,
the width labeling remains the same and the wider-center
transform at this (variable but bounded) frequency has
modulus at least \(M/2\), by continuity. The narrower sinc
is exactly zero. The wider sinc is bounded below in
modulus by \(c|r_*-\beta/\alpha|\) there, by the simple
sine zero at \(K\pi\). In the smaller calibration interval
\(r_*-\beta/\alpha\ge\varepsilon\).
The effective Fourier difference is therefore at least
\(c\varepsilon\). The uniform functional estimate and
(EA2) give the same lower order for the actual pressure
distance, even with different fitted gaps. Outside that
neighborhood, compactness and (EA2) give a fixed positive
gap in pressure distance since there are no zero effective
secants there.

For the upper bound start with the exact two tilings at the
boundary at a common true gap. Keep their centers and
weights and narrow just the wider halfwidth to
\(\alpha_0(r_*-\varepsilon)\).
The broadened dielectric arguments vary uniformly
smoothly in that width on the positive band, by the
integral formula of Section 28; the same pressure majorants
give \(O(\varepsilon)\) error over the whole allowed
temperature window. This is a pair of physical spectra in
the two classes. Its common midpoint data exclude any
better error order even with adaptive temperature tags.
If there is no supported alias at the boundary, compactness
instead gives a positive separation there for these fixed
floors. These results are for uniform broadening and
deterministic pressure errors, not an estimate for a
general unknown lineshape.

\section{Independently calibrated linewidths: a three-versus-two boundary}
\label{sec:independent-widths}
The sharp boundary for a common linewidth need not survive when
different lines in one material have different widths. We keep
exactly the uniform line shape in squared frequency, the known
total oscillator mass, the same reference, and the scalar temperature
sweep at one fixed unknown true separation. Now each line can have
a separate halfwidth in \([\sigma_-,\sigma_+]\), where
\(w=\sigma_+-\sigma_->0\) and \(\sigma_->0\) are fixed.
The centers are in one known compact interval of length \(B\)
with \(w\le B<2\sigma_-\); all broadened supports are in the
same fixed positive physical band. Every model considered has
distinct centers of spacing at least \(\Delta>0\) and positive
weights. We compare exactly three lines with one or two lines.

\paragraph{Calibration boundary.}
The exact full pressure sweep distinguishes the two count
classes if \(\Delta>w/3\). For \(\Delta\le w/3\) there is
an exact three-versus-two alias at a common true gap; even
the entire temperature sweep is then identical.
For the quantitative statement below assume \(B>w\), and
impose a fixed positive weight floor small enough to include
the explicit pair below with strict weight slack. As
\(g=\Delta-w/3\downarrow0\) from above, the smallest pressure
discrepancy has order \(g^2\), both over the entire fixed
temperature interval and at almost every fixed choice of
16 scalar temperature tags. Thus bounded deterministic pressure
error of smaller order than \(g^2\) permits testing by a fixed
finite design, whereas at a large enough constant times \(g^2\)
an adaptive scalar design cannot guarantee the count. The number
16 is sufficient, not claimed minimal.

\paragraph{Endpoint transport and exact aliases.}
A line with support interval \([s,t]\) and height \(a>0\)
contributes \(a(\delta_s-\delta_t)\) to the density derivative.
Its oscillator weight is \(a(t-s)\). The common center band
assumption makes every possible start smaller than every
possible end, including across models: there is a gap of at
least \(2\sigma_--B>0\). Thus equality of effective densities
is equivalent to equality of the positive start marginals
and of the positive end marginals separately. The known
full-sweep identification theorem of Section 22 identifies
exactly the effective density and true gap, not its label
decomposition. It is therefore enough and necessary to analyze
these physical interval marginals.

If the lower-count model has one interval or two sharing either
endpoint, the two marginals permit at most two distinct
intervals. Otherwise two starts and two ends give a \(2\times2\)
table. The two-line model uses a matching, the three-line
model three distinct edges, all with positive heights. The
three-edge support cannot contain both matching edges:
the one added edge would unbalance its unmatched row and
column, since the other row or column is pinned by its unique
edge. Consequently the union contains all four edges.
If the starts differ by \(p>0\) and the ends by \(q>0\),
the extreme lengths among the four differ by \(p+q\);
thus \(p+q\le2w\). Up to translation the centers are
\(0,p/2,q/2,(p+q)/2\). Jointly the two models impose
\[
 2\Delta\ \le\ \min\{p,q,|p-q|\}.
\]
Indeed, if the matching is the two extreme centers, the
three-edge model contains both middle centers and one extreme.
If it is the two middle centers, their distance is constrained
by the matching, and the three-edge model contains both
extremes and one middle. In either case the stated three
inequalities follow. For instance \(p\le q\) then forces
\(p\ge2\Delta\) and \(q\ge p+2\Delta\), hence
\(p+q\ge6\Delta\). This proves necessity.

For attainment put \(p=2w/3,q=4w/3\), \(s_2=s_1+p\),
\(t_1=s_2+2\sigma_-\), \(t_2=t_1+q\).
The two-line model has heights \(a,2a\) on edges \(11,22\).
The three-line model has height \(a\) on each of \(12,21,22\).
The two marginals match at every endpoint, and all four
lengths are allowed, from \(2\sigma_-\) to \(2\sigma_+\).
All centers fit in a translated interval of length \(w\),
so fit in the stipulated band. Normalize the common density
mass to \(M\) by choosing \(a>0\); all weights are positive.
The combined minimum within-model center spacing is \(w/3\).
This constructs an exact physical alias with no fitted
pressure offsets or changes of true gap.

\paragraph{Finite physical designs for independent widths.}
The effective-spectrum secant argument of Section 29 applies
without a common width. For clarity, comparing \(k_1\le3\)
and \(k_0\le2\) lines uses at most ten endpoint slots.
Each endpoint is \(x_i\pm\sigma_i\) and its height is
\(m_i/(2\sigma_i)\). These are uniformly bounded algebraic
data on compact semialgebraic parameter sets; including the
gap and fixed mass, each class has dimension at most \(3k_j\).
The closure of the normalized secant graph therefore has
dimension at most \(15\). Work on the fixed parent classes
with spacing at least \(w/3\), not on a moving design for each
\(g\). With the notation of (EA1), interpolate the actual
positive broadened densities, not the widths in a chosen
decomposition. The first two signed endpoint moments vanish
for every secant; the pole locations, large-argument bounds,
pressure derivative and smooth temperature dependence in (EA1)
are unchanged. Nonzero secants and zero-scale normalized
limits are nonvanishing as sweeps by the full-sweep uniqueness
and high-temperature sign arguments of Section 29, respectively.
These arguments depend only on the normalized rational function
and true-gap direction, not on which widths are shared.
The root-multiplicity incidence argument hence gives (EA2)
for almost every fixed 16-tuple. Write \(\rho\) for its
endpoint-numerator-and-gap distance as in that section.
For smooth test functions of the endpoints with uniformly
bounded derivatives through order nine, endpoint moment
conversion and interpolation on at most ten distinct nodes
give \(\left|\int\varphi\,d\Delta\gamma\right|\le C_\varphi\rho\).
In particular one can insert fixed smooth cutoffs separating
the possible starts from the possible ends. This bound is
derived from actual pressure secants, not a direct measurement
of the moments. The pressure upper bound in (EA1) is uniform
on the full prescribed compact positive temperature window.

\paragraph{Quadratic lower separation near the boundary.}
If the cross-class effective secant scale is not small there
is already a fixed pressure gap. For sufficiently small
\(\rho\), compactness of the fixed parent classes with the
weight floor makes the pairs close to exact aliases in
parameter space. Indeed, a sequence with \(\rho\to0\) has
a convergent subsequence, and the rational formula and
the gap term force the same effective spectrum and true gap
in the limit. The classification above gives two separated
starts, two separated ends and the stated matching/three-edge
patterns at every such limit. In particular the baseline
two-line start and end separations are bounded below by a
constant depending on \(w>0\). Small enough neighborhoods
therefore retain those endpoint labels and the three
occupied rounded edges, with the matching and rounded edges
together occupying all four.

For a quantitative bound take the baseline starts \(s_1,s_2\)
and test the start marginal with
\(\varphi(x)=(x-s_1)^2(x-s_2)^2\).
Its baseline value vanishes and its mutant value is
nonnegative. The endpoint estimate bounds the sum by \(C\rho\)
with a uniform constant, since the starts lie in a fixed
compact band and the separating cutoff is fixed.
Every mutant height has a positive uniform lower bound
by its oscillator weight floor and the width cap. Since one
factor is uniformly bounded away from zero, each start lies
within \(C\sqrt{\rho}\) of one baseline start.
Apply the same argument at the ends. Hence rounding each
mutant endpoint to its baseline label moves lengths and
centers by at most \(C\sqrt{\rho}\).
All four rounded lengths are within \(C\sqrt{\rho}\) of the
allowed width interval, and the two rounded graphs have
within-model center spacing at least \(\Delta-C\sqrt{\rho}\).
The exact geometric inequalities for these rounded coordinates
now give
\[
 6(\Delta-C\sqrt{\rho})\le p+q\le 2w+C'\sqrt{\rho}.
\]
Thus \(\rho\ge c g^2\) uniformly near the boundary; (EA2)
gives the same lower order for a generic fixed design, and
therefore for the full window.

\newpage
\paragraph{Matching quadratic upper and why linear clearance fails.}
Use the displayed exact pair at its common true gap, fitting
its centers strictly inside the band using \(B>w\).
In the three-line model translate interval \(21\) left by \(g\),
translate \(22\) right by \(g\), and leave \(12\) fixed.
Keep their lengths and all heights unchanged.
The successive three centers now both have separation
\(w/3+g\). The two starts near \(s_2\) have barycenter \(s_2\);
the two ends near \(t_2\) have barycenter \(t_2+g/2\).
In the two-line model keep starts \(s_1,s_2\) and move its
ends to \(t_1-g,t_2+g/2\), keeping heights \(a,2a\).
Its widths are initially interior and remain admissible,
and its center spacing remains strictly larger than
\(w/3+g\) for small \(g\). The total mass does not change:
the two length increments with their heights cancel, while
the three lengths were preserved. The assumed floor is
maintained by the positive slack.

The signed endpoint differences now cancel to first order
against every fixed smooth test: the split double jumps
are compared to their barycenters with the same total
height. In particular their Stieltjes transform is \(O(g^2)\)
at eight predetermined positive arguments, by Taylor's
inequality for \((z+x)^{-1}\). With ten endpoint slots the
numerator has degree at most seven and the denominator is
uniformly bounded at these arguments. Polynomial interpolation
therefore gives \(\rho=O(g^2)\) at the common gap. The actual
pressure upper bound in (EA1) applies to the entire window.
The midpoint of these two physical pressure curves is an
allowed common record at this error level, even if the
temperature is chosen adaptively. This quadratic behavior
is different from the linear common-width clearance of
Section 29. Neither statement applies to arbitrary line
shapes or to clusters where positive and negative endpoint
jumps can overlap.

\paragraph{AI assistance.}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}